\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.26in,textheight=8.97in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks,bookmarksnumbered,pdfencoding=auto]{hyperref}

\hypersetup{
  pdftitle={Prevalent Quantum Unique Ergodicity: Sharp C² Regularity Threshold and Stretched-Exponential Decay},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Individual Laplace eigenfunctions and quasimodes in negative curvature},
  pdfkeywords={quantum unique ergodicity, negative curvature, prevalence, quasimodes, geodesic flow}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\Riem}{\operatorname{Rm}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\aux}{\mathrm{aux}}
\newcommand{\R}{\mathbb R}
\setlist{leftmargin=1.8em,itemsep=3pt,topsep=4pt,parsep=0pt}
\title{Prevalent Quantum Unique Ergodicity:\\
Sharp \(C^2\) Regularity Threshold and\\
Stretched-Exponential Decay}

\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}
\begin{document}
\maketitle

\begin{abstract}
We prove a quantitative form of quantum unique ergodicity on any closed connected
manifold of dimension at least two admitting negative sectional curvature. For a
prevalent set of negatively curved metrics the discrepancy of a Laplace eigenfunction
from normalized Liouville measure is \(O_{g,a}((\log\lambda)^{-1/20})\) at frequency
\(\lambda\), uniformly on the unit sphere of each eigenspace and simultaneously
for all smooth compactly supported observables on phase space. This holds in
every integer \(C^k\) topology from \(k=2\) onwards, in \(C^{2,\alpha}\) for
\(0<\alpha\le1\), and in \(C^\infty\). Two derivatives are the sharp integer threshold
for strict negativity of classical sectional curvature to define a nonempty open
set. For normalized quasimodes with \(r_h=\|(-h^2\Delta_g-1)u\|_2
=o(h/\log(1/h))\)
the additional error is \(O_{g,a}((r_h\log(1/h)/h)^{1/3})\).

In the smooth topology the eigenfunction bound improves to
\(O_{g,a}(\exp(-\tfrac13\sqrt{\log\lambda}))\). For both estimates we average
a tilted propagator over the metric before choosing the eigenfunction. The
square of the radial transport factor cancels the polar density at the final
point. At two derivatives, cancellation along short geodesic arcs allows us
to transfer the state between metrics. At the longer time used for smooth
metrics, returns of the tangent control the weight of repeated arcs, while joint
differentiation in the intermediate points controls the transport series.
\end{abstract}

\section{Introduction}\label{sec:intro}

On a closed negatively curved manifold, quantum ergodicity gives equidistribution
of Laplace eigenfunctions along a subsequence of density one. The quantum unique
ergodicity (QUE) conjecture of Rudnick and Sarnak~\cite{RS} asserts that every
sequence of eigenfunctions equidistributes in the high-energy limit. Even for a smooth
cutoff supported in a ball, a bound on the variance may leave a sparse subsequence
uncontrolled. Here we allow the metric to vary and estimate, as a function of
frequency, the largest discrepancy on the unit sphere of each eigenspace.

This monograph brings together and extends two companion preprints
first released on January 1, 2027. The stretched-exponential
bound for smooth metrics first appeared in \cite{Smooth},
\doi{10.5281/zenodo.25858146}{10.5281/zenodo.25858146}, and the logarithmic
and quasimode estimates, including the sharp \(C^2\) endpoint, in
\cite{Endpoint}, \doi{10.5281/zenodo.25857534}{10.5281/zenodo.25857534}.
We give a common proof of the reduction to polar coordinates and
construct a single exceptional set and a single witnessing law for both
estimates in the smooth topology. The Rudnick--Sarnak conjecture for
an arbitrary prescribed negatively curved metric remains open.

\subsection{Metrics and observables}
Throughout, \(M\) is a closed connected smooth manifold of dimension \(d\ge2\).
In a space \(\mathcal X\) of real symmetric covariant two-tensors on \(M\)
we denote by \(\mathcal G\) the open set of Riemannian metrics of strictly
negative sectional curvature. We assume that \(\mathcal G\ne\varnothing\).
A property is \emph{prevalent} in \(\mathcal G\) if it holds outside
a Borel set \(E\subset\mathcal G\) for which there exists a compactly
supported probability measure \(\pi\) on \(\mathcal X\) satisfying
\[
        \pi\{F:g_0+F\in E\}=0\qquad(g_0\in\mathcal X).
\]
In the separable spaces considered here such a set \(E\) is called
Haar-null~\cite{HSY}. We use the same definition of prevalence in
the full H\"older spaces. In fact the law we construct satisfies
\(\Prob(g_0+cF\in E)=0\) for every fixed \(g_0\in\mathcal X\) and every
fixed \(c>0\). The null event may depend on both \(g_0\) and \(c\).

We write \(H_g=-h^2\Delta_g\), where
\(\Delta_g=\operatorname{div}_g\operatorname{grad}_g\). We denote
the unit-speed geodesic flow by \(G_g^t\), the unit cosphere
bundle by \(S_g^*M\) and its normalized Liouville measure
by \(m_g\). For an invariant probability measure \(\mu\) we
put \(D_\mu=\int\log|\det(dG_g^1|_{E^u})|\,d\mu\), using any
continuous volume on the unstable bundle. Entropy is always
taken with respect to the time-one map. We identify \(L^2(dv_g)\)
with half-densities by multiplication by \(dv_g^{1/2}\) and use
the fixed local semiclassical midpoint quantization \(A_h\) of
Section~\ref{sec:quantization}. For \(u\in H^2(M)\) of unit norm we set
\[
  j=\lfloor\log(1/h)\rfloor,\qquad r_h=\|(H_g-1)u\|_2,\qquad
  E_h(a,u)=|\langle A_h(a)u,u\rangle-m_g(a)|.
\]

We take inner products to be linear in the first argument and write
\(m_g(a)=\int_{S_g^*M}a\,dm_g\) for the mean of the restriction of a
phase-space observable to the unit shell. Since the polar integrals
also involve nearby speeds, we fix \(0<\delta_0<1/2\) and put
\[
 \mathcal U_g=\{(x,\xi)\in T^*M:1-\delta_0\le|\xi|_g\le1+\delta_0\}.
\]
We compute Lipschitz constants on this set with respect to
a fixed smooth auxiliary metric on \(T^*M\). When \(g\)
is smooth, we fix a smooth compactly supported extension
of each smooth observable on \(S_g^*M\) in order to define
\(A_h(a)\). The constants may depend on the extension, although
the rate and the mean are independent of it, as we show in
Section~\ref{sec:individual}. All logarithms are natural.

\begin{theorem}[Individual logarithmic rate]\label{main}
Take \(\mathcal X=C^\infty\), \(C^k\) for any integer \(k\ge2\),
or \(C^{2,\alpha}\) for any fixed \(0<\alpha\le1\).
In each of these spaces there is one exceptional set \(E\) as above.
For \(g\in\mathcal G\setminus E\), simultaneously for every
\(a\in C_c^\infty(T^*M)\) and every normalized eigenfunction
\(H_g u=u\),
\[
      E_h(a,u)\le C_{g,a}(\log(1/h))^{-1/20}. \tag{1}\label{eq:1}
\]
The estimate holds for all sufficiently small \(h\), uniformly on
the unit sphere of each eigenspace. Here \(C_{g,a}\) depends on the
phase-space symbol, including the chosen extension if \(g\) is
smooth and the test was given on the shell. For general normalized states,
\[
      E_h(a,u)\le C_{g,a}\big(j^{-1/20}+j^{11/10}r_h/h\big). \tag{2}\label{eq:2}
\]
If \(\sigma_j=j r_h/h\to0\), the latter bound improves to
\(C_{g,a}(j^{-1/20}+\sigma_j^{1/3})\).
In particular every semiclassical measure in this residual class
is \(m_g\) and satisfies \(h_{\mathrm{KS}}(m_g)=D_{m_g}\).
\end{theorem}

For an eigenfunction, \(h^{-1}=\lambda\) is the frequency,
i.e.\ the square root of the eigenvalue of \(-\Delta_g\). The
constant and the frequency threshold may both depend on \(g\)
and \(a\). By the localization argument in Sections~\ref{sec:initial}
and~\ref{sec:transfer} we may also treat classical symbols of
order zero by cutting them off near the energy shell.

Here \(C^{2,1}\) denotes the space of tensors with Lipschitz second
derivatives. The theorem also holds in the little H\"older spaces,
obtained by taking the closure of the smooth tensors in \(C^{2,\alpha}\)
for \(0<\alpha<1\). As we show in Section~\ref{sec:threshold}, \(C^2\) is
the least integer regularity at which strict negativity of classical
sectional curvature defines a nonempty open set of metrics. Sharpness
in this sense concerns the topology in which we vary the metric and
has no bearing on the regularity required for a given metric to satisfy
QUE. We make no claim of optimality for the logarithmic exponent.

For the stronger estimate we equip
\(\mathcal X_\infty=C^\infty(M;\operatorname{Sym}^2T^*M)\)
with its real Fr\'echet topology and denote the open set
of negatively curved metrics by \(\mathcal G_\infty\).

\begin{theorem}[Stretched-exponential rate]\label{thm:main}
There are a Borel set \(E_{\mathrm{sm}}\subset\mathcal G_\infty\) and a compactly
supported probability \(\pi_{\mathrm{sm}}\) on \(\mathcal X_\infty\) such that
\[
  \pi_{\mathrm{sm}}\{F:g_0+\kappa F\in E_{\mathrm{sm}}\}=0
       \qquad (g_0\in\mathcal X_\infty,\ \kappa>0).
\]
For each \(g\in\mathcal G_\infty\setminus E_{\mathrm{sm}}\) and every
\(a\in C^\infty(S_g^*M)\) there is a constant \(C_{g,a}\), allowed
to depend on the fixed smooth compactly supported extension of \(a\),
such that every \(u\) with \(-\Delta_g u=\lambda^2u\) and
\(\|u\|_{L^2(dv_g)}=1\) satisfies
\[
 \left|\langle A_{1/\lambda}(a)u,u\rangle-m_g(a)\right|
 \le C_{g,a}\exp\!\left(-\tfrac13\sqrt{\log\lambda}\right),
 \qquad \lambda\ge2 .
\tag{S}\label{eq:smooth}
\]
\end{theorem}

For \(m_g(a)=0\) the estimate bounds the matrix
element itself. In particular the only semiclassical
measure is \(m_g\). For every fixed \(A>0\) the
discrepancy is \(O_{g,a,A}((\log\lambda)^{-A})\), since
\(\log\log\lambda=o(\sqrt{\log\lambda})\). All these
conclusions hold on the same set of metrics. As above, the
null set of samples may depend on the fixed center and scale.

Connectedness is necessary for the global mean in \eqref{eq:smooth}.
On a disjoint union the indicator of one component minus its global
mean is a smooth test whose discrepancy stays bounded away from zero
on eigenfunctions supported in that component. Taking the product of
the finitely many laws gives the result on each component.

\begin{corollary}[A common law in the smooth topology]\label{cor:both}
In \(\mathcal X_\infty\) both theorems hold outside one Borel set
annihilated by every translate and positive rescaling of a single
compactly supported law.
In particular, for any \(\omega_h=o(h/\log(1/h))\), the bound
\[
 E_h(a,u)\le C_{g,a}\left(j^{-1/20}+(j\omega_h/h)^{1/3}\right)
\]
holds on the unit sphere of the spectral subspace
\(\one_{[1-\omega_h,1+\omega_h]}(H_g)L^2\), for
\(a\in C_c^\infty(T^*M)\) and \(\omega_h\ge0\). On the central
eigenspace one has \eqref{eq:smooth}.
\end{corollary}

\begin{proof}
Since both null assertions hold for every translate, the convolution of
the two laws suffices. For the union of the exceptional sets in the smooth
topology we use the law of \(F_1+F_2\), with independent summands drawn from
the respective laws. Addition maps the product of their compact supports to
a compact set. Conditional on \(F_2\), the first null assertion applies with
center \(g_0+cF_2\). Conditioning on \(F_1\) gives the second. The spectral
theorem gives \(r_h\le\omega_h\) on the indicated unit sphere.
\end{proof}

\subsection{Relation to earlier work}

By averaging over eigenstates, Zelditch~\cite{Zel}
and Schubert~\cite{Sch} obtained logarithmic upper
bounds in quantum ergodicity. For arithmetic surfaces
\(M=\Gamma\backslash\mathbb H\) with \(\Gamma\) a congruence
lattice over \(\mathbb Q\), Lindenstrauss~\cite[Theorem~1.4]{Lin}
proved equidistribution of Hecke eigenstates in the compact
case and identified the possible limits up to escape of mass
in the noncompact case. Soundararajan~\cite{Sou} ruled out
escape of mass for Hecke--Maass cusp forms on the modular
surface \(\mathrm{SL}_2(\mathbb Z)\backslash\mathbb H\).

Several preprints of December 2026 give quantitative results for
individual eigenstates in this setting. The Axiom Math project led by
Thorner~\cite[Theorem~1.1]{Thorner}, Huang~\cite[Theorem~1.1]{Huang}
and Zenz~\cite[Theorem~1.1]{Zenz} report logarithmic savings
for the mass of Hecke--Maass cusp forms tested against
smooth compactly supported functions on the modular surface.
Goel~\cite[Theorems~1.1--1.2]{Goel} also treats direction-dependent
observables on its unit tangent bundle, obtaining an operator
norm estimate for multiplication compressed to each level-one
Hecke--Maass cuspidal representation of spectral parameter \(t\ge3\)
and a bound for Wigner distributions. In Theorems~\ref{main}
and~\ref{thm:main} we vary the metric on a closed manifold. For
each metric outside the exceptional set the estimates hold on
the full Laplace eigenspaces without any Hecke condition.

One can also vary the operator. Chatterjee and Galkowski~\cite{ChG}
constructed arbitrarily small operator perturbations of Dirichlet
Laplacians on Euclidean domains for which QUE holds. In negative
curvature, Ingremeau and Vogel~\cite[Theorem~2.8]{IV} obtained
polynomial improvements in sup norm bounds for eigenfunctions with
overwhelming probability under small random pseudodifferential
perturbations depending on \(h\). Here a single draw of the metric
determines the Laplace--Beltrami operator at all frequencies.

Local perturbations of the metric also arise in the study of closed geodesics. Among
negatively curved metrics, Schenck~\cite{Schenck} proved \(C^k\)-density, \(k\ge2\),
of metrics for which distinct closed geodesic lengths are exponentially separated.
Canzani and Galkowski~\cite{CaG} introduced the notion of predominance for metrics
and obtained bounds on the number of closed geodesics and logarithmic improvements
in the Weyl remainder under their respective regularity hypotheses. Drach and
Kaloshin~\cite{DK} prove prevalence of exponential length gaps for \(C^k\) metrics,
\(k\ge3\), in a \(C^3\) neighborhood of each smooth negatively curved metric.

The phases in our argument come from open rays joining prescribed
lifts. A gap between closed geodesic lengths gives no bound on the
weighted sum over pairs of such rays. We estimate pairs with nearby
traces by their polar mass in \eqref{eq:58}--\eqref{eq:60} and average
over the metric for the remaining pairs to obtain \eqref{eq:62}.

The little-\(o\) hypothesis in Theorem~\ref{main} is essential for
equidistribution even on smooth negatively curved surfaces. Eswarathasan
and Nonnenmacher~\cite[Theorem~1.4]{EN} construct quasimodes
with positive limiting mass on a hyperbolic closed orbit at width
\(\varepsilon h/|\log h|\) for arbitrarily small fixed \(\varepsilon>0\).
For the Laplacian, if their central energies \(\mathcal E_h\) tend
to one, replacing \(h\) by \(h/\sqrt{\mathcal E_h}\) divides the
residual by \(\mathcal E_h\) and brings the central energy to one.
Since the ratio of the two parameters tends to one, the induced
fiber dilations tend to the identity on compactly supported symbols,
leaving the limiting mass unchanged. This obstruction concerns the
width and is independent of the power in the error term.

For prevalent smooth metrics we proved qualitative
equidistribution of quasimodes with residual \(o(h/\log(1/h))\)
in \cite[Sections~2--7 and 10]{PW}. We retain from that proof
the propagation between fixed lifts, the coding of nearby
projected traces and the separation of the remaining pairs
by local perturbations of the metric. We also use the second
moment estimate uniform in frequency and the finite-time
strip argument of \cite{PW}. In our work on the Steklov
problem~\cite[Sections~4--8, especially (40)--(41)]{PWS} we
used the cancellation in polar coordinates described below
and a centered exponential moment. There we could fix the tilt
once the desired accuracy was given. A rate requires control
of the moment as the tilt tends to zero and the frequency tends
to infinity. At the endpoint we must also allow an arbitrary
\(C^2\) tensor as the center of the perturbation. We give the
proofs without appealing to results from these preprints.
\subsection{Time, tilt and the frequency supremum}

For a real observable \(a\), free propagation leaves the matrix element
of an eigenfunction unchanged. We express its time average as the
derivative of a family of propagators depending on a complex parameter
\(\zeta\). At both time scales we add \(\zeta\theta A_h(a)\) to the
free generator. The evolution is unitary on the imaginary axis.
This gives equality at zero in the strip bound, so its right derivative
controls the signed average \eqref{eq:34} directly. Differentiating the
evolution inserts the observable once at every possible time.
We estimate the opposite edge \(\Re\zeta=1\) first. Since eigenfrequencies vary with
the metric, we bound its norm uniformly on a whole frequency interval before
choosing the state. In the final comparison the error in approximating the state
by a wave for a smoothed metric enters only through free propagation.

The form of the estimate can be seen by squaring the modulus of
the propagated kernel. On the universal cover each pair of lifted
endpoints determines a single ray. In the diagonal terms the square
of the transport factor cancels the polar Jacobian at the far
endpoint, so that integration in the endpoints leaves an exponential
moment of an orbit integral with respect to Liouville measure. For
a fixed flow, centering eliminates the linear term in the pressure.
We thus obtain an upper bound \(O_g(\theta^2 R+\log(2+R))\) for
the logarithm of the centered moment in \eqref{eq:8}, uniformly for
small tilts and for observables in a bounded H\"older ball.

The supremum over the whole frequency interval and the
semiclassical normalization of the kernel together cost
\(O(j)\) in the logarithm. After division by \(\theta R\)
the two contributions to the error satisfy
\[
             \theta+\frac{j}{R\theta}\ \ge\ 2\sqrt{j/R},
\]
with equality at \(\theta=\sqrt{j/R}\). A bound of order
\(j^{-A}\) by this argument thus requires \(R\gtrsim j^{1+2A}\).
In particular, \(K=R/j\) must grow with \(j\). Even a bound of
\(1/K\) beyond an unspecified threshold for each fixed \(K\) would
be consistent with a discrepancy of order \(1/\log(j+2)\).

The difficulty with the off-diagonal terms is that the number of rays
can grow exponentially in \(R\). We average over perturbations of
the metric supported in small balls. Whenever one ray meets the inner
part of a ball and the other misses the entire ball, the variation of
the metric there separates their phases, giving decay by integration
by parts in the corresponding parameter. The remaining pairs have
close projected traces. At time \(R\asymp j^{11/10}\) we show in
Section~\ref{sec:short} that each ray has only \(e^{o(j)}\) such neighbors,
so the diagonal estimate suffices to bound their contribution.

\subsection{Propagation with finitely many metric derivatives}

For \(R\asymp j^{11/10}\) the preceding balance gives
\(\theta\asymp j^{-1/20}\). Since no fixed power of \(h\)
compensates for the exponential growth in the number of
lifts, we need both the wave expansion and the integrations
by parts to orders comparable to \(R/j\asymp j^{1/10}\).
By differentiating with the lifted endpoints fixed we avoid
the exponential growth of derivatives of the forward flow.
The inverse Hessian in Lemma~\ref{lem:ray} controls all the vertices
of a broken geodesic at once. Proposition~\ref{jets} saves a further
derivative on the scalar phase by first variation. After removing
the explicit smoothing powers, Proposition~\ref{prop:wave} costs
\(O((m+q+1)\log R)=o(j)\) in the logarithm at this scale.

Sections~\ref{sec:prevalence} and~\ref{sec:strip} pass from the second moment
to individual states. For a quasimode, propagation introduces
an additional error of order \(Rr_h/h\). Balancing this error
against \((j/R)^{1/2}\), subject to the same upper bound on the
propagation time, gives the cube root in Section~\ref{sec:times}.

At two derivatives there is a further difficulty. Smoothing a \(C^{2,\alpha}\)
metric at scale \(h^\delta\) introduces an error \(O(h^{(2+\alpha)\delta-1})\)
in the residual divided by \(h\), while each order of the wave expansion gains
\(h^{1-2\delta}\). When \(\alpha=0\) the two exponents cannot both be positive. We
therefore propagate at the coarser scale \(\epsilon\asymp h^{0.499}\) and compare
the result with a finer smoothing at scale \(\epsilon_1\asymp h^{0.501}\).

The pointwise bound on the difference of the two smoothings is too
large for this comparison. For each fixed \(C^2\) center, a second,
independent perturbation gives almost sure cancellation along
short geodesic arcs at all sufficiently fine scales whenever the
perturbed metric belongs to \(\mathcal G\) (Proposition~\ref{arcs}).
In Section~\ref{sec:arcgeometry} we use this cancellation to control the
integrated curvature in the Jacobi equation and hence the regularity
of the flow derivative. It also makes the short-time average of the
principal symbol error small. The difference between the error and
its average is a Poisson bracket, and the corresponding commutator
allows us to correct the state (Proposition~\ref{transfer}). In
Proposition~\ref{endpoint-law} we combine the two averages over metrics.

\subsection{The two choices of parameters}\label{sec:parameters}

Throughout, \(j\) is large and the initial time \(t_0\) is a
sufficiently small fixed element of \(\{2^{-l}:l=1,2,\ldots\}\).
Either frequency interval may be used at a common endpoint.
Theorem~\ref{main} uses the following longest time on
\(H=e^j\le\lambda=h^{-1}\le eH\).
\[
 \nu=1/10,\quad \theta=j^{-\nu/2},\quad D=1/j,\quad
 N=\lfloor j^{2+\nu}\rfloor,\quad R=ND,\quad \tau=t_0+R,
 \quad w=j^{-1}. \tag{3}\label{eq:3}
\]
We also use the full grid
\[
 j^2\le N\le\lfloor j^{2+\nu}\rfloor,\quad N\in\mathbb Z,\qquad
 R=N/j,\quad \tau=t_0+R,\qquad \theta=\sqrt{j/R}.
\]
For the largest \(N\) we include both tilts, which are asymptotic.
Here \(D\) is the time mesh. The observable is integrated continuously.
We take \(m=\lceil A_1 j^\nu\rceil,\ q=\lceil A_2 j^\nu\rceil\)
with fixed positive integers on the whole grid. The initial band
\(\big||\xi|_{g'}-1\big|\le w\) refers to the smoothed metric.
In both regimes \(2w<\delta_0\) for large \(j\), and \(\theta^2R\asymp j\).
For a positive H\"older exponent we smooth with parameters
\[
 \delta=\tfrac12\big((2+\alpha)^{-1}+1/2\big),\qquad
 L=e^{\delta j},\qquad \epsilon=L^{-1}.
 \tag{4}\label{eq:4}
\]
With this choice \((2+\alpha)\delta-1=\alpha/4\) and
\(1-2\delta=\alpha/(4+2\alpha)\), so both gains are positive for each
fixed \(\alpha>0\). Constants may depend on fixed bounds for ellipticity,
negative curvature pinching and the \(C^{2,\alpha}\) norm, as well as on
the atlas, \(t_0\) and the fixed symbol box. In statements for a single
metric they may also depend on that metric. An error \(o(j)\) in an
exponent is uniform on the bounded families specified in the estimate,
in particular for orders \(m,q\le A j^\nu+1\) with any fixed \(A\).

For Theorem~\ref{thm:main} we propagate up to a time
growing faster than every fixed power of \(j\). The parameters are
\[
\begin{gathered}
 H=e^j,\quad R=e^{\sqrt j},\quad \tau=t_0+R,\quad
 \theta=\sqrt{j/R},\quad w=R^{-1},\quad m=q=\lceil R\rceil,\\
 L=H^{1/8},\qquad \epsilon=L^{-1},\qquad
 S=j^{2/3},\qquad r_j=e^{-S},\qquad \eta_j=e^{-j^{5/6}} .
\end{gathered}
\tag{4a}\label{eq:4a}
\]
Here \(m\) denotes the order of the wave expansion, \(q\)
the number of integrations by parts, \(r_j\) the radius of a
perturbation and \(\eta_j\) its size. We will use the relations
\(\log R=o(S)\), \(S=o(\log(1/\eta_j))\) and \(\log(1/\eta_j)=o(j)\).

With the exception of the upper moment bound at the final
metric, the smooth estimates are uniform on compact subsets of
\(\mathcal G_\infty\) and for the small perturbations specified
below. On these families we have uniform ellipticity, a positive lower
bound on the injectivity radius, bounds on every fixed smooth norm
and curvature pinching \(-b_0^2\le\operatorname{sec}_g\le-a_0^2<0\).
The same local bounds hold in lifted charts. Constants \(C,c>0\)
may depend on the family, \(t_0\), the box and the fixed
auxiliary choices and may change from line to line. We allow
the order to grow up to any fixed multiple \(K>0\) of \(R+1\).
For \(1\le k\le K(R+1)\) we have \((Ck)^{Ck}\le R^{C'k}\), with
constants depending on \(K\) but uniform in \(k,j\).

At \(R=e^{\sqrt j}\) the \(e^{CR}\) possible lifts require at least
order \(R/j\) even with a fixed power gain in \(h\) per order.
Bounding each of \(m\) pullbacks in an order-\(m\) norm could cost
\(R^{Cm^2}\). We differentiate jointly in the intermediate positions.
At zero displacement each block below the diagonal of the inverse
Jacobian in Section~\ref{sec:displacements} is a single ray differential.

A second difficulty arises when two geodesics have nearly the same
image, since a local variation may then fail to separate their phases.
Recording a match every \(b\asymp S\) units of arclength would add
\(O((R/b)\log R)\) to the logarithm of the bound, a term which need
not tend to zero even after division by \(\theta R\). Away from the
endpoints, however, a change of match forces the tangent to return
close to itself up to sign. Such a return determines a whole block of
the ray from another portion of it. In Proposition~\ref{prop:incidence}
we use this observation to prove that the squared weight decays
exponentially in the total length of these blocks.

Sections~\ref{sec:geometry}--\ref{sec:strip} reduce both theorems to estimates
for neighboring rays and comparisons of metrics and states.
Sections~\ref{sec:short}--\ref{sec:times} treat the logarithmic times with
a positive H\"older exponent, Sections~\ref{sec:arcs}--\ref{sec:threshold} the
endpoint and its sharpness, and Sections~\ref{sec:repetitions}--\ref{sec:individual}
the longer smooth evolution. Section~\ref{sec:sample} records the
corresponding expansion for sampled observables.

\begingroup
\small
\tableofcontents
\endgroup

\section{Geodesic geometry and the classical moment}\label{sec:geometry}

Two measures of transverse expansion enter the diagonal estimate.
The transport equation involves the area density of a geodesic
sphere, while the pressure estimate uses the unstable Jacobian
of the flow. We compare these quantities on the universal cover
and then reduce the diagonal integral, in polar coordinates,
to an exponential moment on the energy shell.

\subsection{Spheres and transverse expansion}\label{sec:spheres}

We refer to~\cite{Pat} for background on geodesic flows. We write the curvature
bounds as \(-b_0^2\le\sec_g\le-a_0^2<0\). For a family with common ellipticity
and pinching constants, all lengths are uniformly comparable to those of a
fixed smooth reference metric. The injectivity radius is consequently bounded
below by a positive constant. Indeed, the universal cover is complete and
has no cut locus, and comparison with the reference metric gives a uniform
lower bound on the lengths of noncontractible loops on the base.

\begin{lemma}[Radial geometry]\label{radial}
For a \(C^2\) metric as above let \(r\) denote distance to a pole on
the cover. Away from the pole, \(Y=\nabla r\) is the outward unit
tangent and \(S=\nabla^2r\) satisfies \(SY=0\). In parallel normal
frames along a unit ray, let \(A\) be the Jacobi matrix with
\(A(0)=0,\ A'(0)=I\). Then
\[
 S_\perp(s)=A'(s)A(s)^{-1},\qquad
 a_0\coth(a_0s)I\le S_\perp(s)\le b_0\coth(b_0s)I .
\]
The polar volume is \(\det A(s)\,ds\,d\omega\), with \(d\omega\)
the Euclidean sphere measure in the tangent metric at the pole.
For any endpoint \(p\), at most \(C e^{CT}\) lifts of \(p\) are
within distance \(T\) of a fixed lift of a second point.
\end{lemma}

\begin{proof}
Convexity of the norm of a normal Jacobi field gives global polar
coordinates with only two derivatives of the metric. The geodesic equation
defines a \(C^1\) flow, and in a parallel frame the Jacobi equation takes
the form \(A''=\mathcal K A\), where \(\mathcal K=-\Riem(\,\cdot\,,Y)Y\)
lies between \(a_0^2 I\) and \(b_0^2 I\) on the normal space. A normal
Jacobi field \(J\) vanishing at the pole satisfies \((|J|)''\ge0\)
wherever it is nonzero, so that \(|J(s)|\ge s|J'(0)|\). In particular
the exponential map is a local diffeomorphism. By Gauss' lemma the radial
and angular directions are orthogonal. The same inequality therefore
bounds the differential of the local inverse by one in radial Euclidean
coordinates. Every path of finite length lifts by continuation, so
the exponential map is a covering and hence, by simple connectivity,
invertible. First variation identifies \(dr\) with the terminal unit
covector, which shows that \(r\) is \(C^2\) away from the pole.

Differentiation in the angular variables gives the columns of \(A\)
and hence the polar volume formula. Commuting the radial and angular
variation fields gives \(S_\perp A=A'\). For a terminal vector
\(v\) the quadratic form of \(S_\perp(s)\) is the minimum of
\[
 \int_0^s \big(|J'|^2+\langle\mathcal K J,J\rangle\big)\,du,
 \qquad J(0)=0,\quad J(s)=v .
\]
Indeed, after subtraction of the Jacobi field with these
boundary values the cross term vanishes by integration by
parts. Replacing \(\mathcal K\) by \(q^2 I\) gives the minimizer
\(\sinh(qu)v/\sinh(qs)\) and minimum \(q\coth(qs)|v|^2\), proving
both comparisons. Integration of \((\log\det A)'=\tr S_\perp\)
from the pole, with \(A(s)/s\to I\), now bounds the radial
density below and above by the corresponding model densities
\((\sinh(qs)/q)^{d-1}\) for \(q=a_0,b_0\), respectively. Since the
lifts of \(p\) are uniformly separated, disjoint balls of a fixed
small radius about the lifts in question lie in a ball of radius
\(T+O(1)\). The two volume bounds give the asserted count.
\end{proof}

\begin{lemma}[Unstable volume]\label{unstable}
The geodesic flow is Anosov. Use base projection to measure volume
on \(E^u\) and write \(\mathcal J_t(x)\) for its log Jacobian.
For \(v\ge u\ge u_0>0\) along a unit ray with covector \(x_u\)
at distance \(u\),
\[
 \left|\log\frac{\det A(v)}{\det A(u)}-\mathcal J_{v-u}(x_u)\right|
 \le C(u_0).
\]
\end{lemma}

\begin{proof}
We obtain the unstable graph by comparing spheres whose
poles recede along the geodesic. If \(S_1,S_2\) are
their normal shape operators, with both poles behind
the observation point, then for \(Z=S_1-S_2\) the
Riccati equations \(S_i'=\mathcal K-S_i^2\) give
\[
 Z'=-S_1Z-ZS_2,\qquad
 \tfrac12(\|Z\|_{\HS}^2)'=
 -\tr(Z^*S_1Z)-\tr(Z^*ZS_2)\le-2a_0\|Z\|_{\HS}^2.
\]
By Lemma~\ref{radial} both shape operators are uniformly bounded at distance
one past the nearer pole. The contraction thus gives a uniform limit \(S^u\)
of continuous matrices as the poles recede, and \(a_0 I\le S^u\le b_0 I\).
Since the Jacobi equation carries each sphere graph to the next one,
the limiting graph \((J,S^u J)\) is invariant. Its base field satisfies
\(J'=S^u J\), so the graph contracts backwards at least as fast as
\(C e^{-a_0 t}\). Time reversal gives a forward contracting graph of
negative definite slope. The two graphs are complementary in the contact
plane, which in Jacobi coordinates consists of pairs of normal vectors.
Together with the flow direction they give the Anosov splitting.

In these coordinates \(\mathcal J_t(x)=\int_0^t\tr S^u(G_g^s x)\,ds\).
Applying the same contraction estimate to \(S_\perp-S^u\) from time
\(u\) onwards and integrating the difference of the traces gives the
comparison, since the initial bound depends only on the pinching and
\(u_0\). Uniform convergence of the finite spheres also gives continuity
with respect to the \(C^2\) metric after radial identification.
\end{proof}

\subsection{An exponential moment on the energy shell}\label{sec:polar}

We now integrate the square of the transport factor with the weight
accumulated along each ray. For local lifts \(z,x\) of the input and
output points, each element \(\gamma\) of the deck group determines a
unique ray from \(z\) to \(\gamma x\). We denote its length, its speed
for travel time \(\tau\) and its phase at a variable output by
\[
 r=d_g(z,\gamma x),\quad \rho=r/\tau,\quad
 \phi(t,x)=d_g(z,x)^2/(2t)+t/2 .
\]
On this ray \(x_t\) denotes the point at distance \(\rho t\) from \(z\), and
we put \(\xi_t=\rho\,d_x d_g(z,x_t)\). We also use \(x_t\) for its projection.
More generally, \(P_{s,t}(x)\) denotes the position at time \(0\le s\le t\)
on the constant-speed ray from \(z\) arriving at \(x\) at time \(t\).
In particular \(x_s=P_{s,\tau}(\gamma x)\) and \(\xi_s=d_x\phi(s,x_s)\)
for \(s>0\). With \(J(u)=\det A(u)\) as in Lemma~\ref{radial}, we
define the radial transport factor for positive speeds by
\[
 W(t,x_t)^2=\frac{t_0J(\rho t_0)}{tJ(\rho t)},\qquad
 W_\gamma=W(\tau,\gamma x),\qquad W>0 .
 \tag{5}\label{eq:5}
\]
With \(Z=\nabla_x\phi\) and \(\mathcal D=\partial_t+\nabla_Z\) the eikonal and transport equations are
\[
 \partial_t\phi+(|d_x\phi|^2-1)/2=0,\qquad
 \mathcal D\log W=-\tfrac12\operatorname{div}Z .
\]
The first equation follows from \(|d_x d_g(z,x)|=1\). In speed and angle
coordinates the density \(tJ(\rho t)\) has logarithmic time derivative
\(1/t+\rho\,\tr S_\perp(\rho t)=\operatorname{div} Z\), which proves
the second equation and gives \(0<W\le1\) for \(t\ge t_0\).

For a real observable pulled back to the cover we put
\[
 B(t,x_t)=\theta\int_{t_0}^t a(x_s,\xi_s)\,ds,\qquad
 B_\gamma=B(\tau,\gamma x),\qquad \mathcal D B=\theta a(x,d\phi).
\]
In polar integrals we reserve
\(p\in\{2,4\}\) for the power of the exponential. For \(1\le c\le2\) set
\[
 I_c^{(p)}(g)=\int_{M^2}\sum_{|\rho_\gamma-1|\le cw}
       W_\gamma^2 e^{p B_\gamma}\,dv_g(x)\,dv_g(z).
 \tag{6}\label{eq:6}
\]
Here \(g\) determines the rays and both weights. Changing lifts reindexes
the sum. In Section~\ref{sec:fourth} Cauchy--Schwarz at fixed repetition
count doubles the exponent of the tilt while keeping \(W_\gamma^2\).

\begin{proposition}[Polar moment estimate]\label{moment}
At the logarithmic times fix \(g\in\mathcal G\) of class
\(C^{2,\alpha}\), \(0<\alpha\le1\). The same conclusion
holds for a \(C^2\) metric satisfying \eqref{eq:40} at every sufficiently small
dyadic scale, as shown in Section~\ref{sec:conjugation}.
Fix \(0<\delta_0<1/2\) and \(0<A_*<\infty\). Suppose the real tests satisfy
\[
 \|a\|_{L^\infty(\mathcal U_g)}+\operatorname{Lip}_{\mathcal U_g}(a)\le A_*,
 \qquad \mathcal U_g=\{1-\delta_0\le|\xi|_g\le1+\delta_0\}.
\]
For \(2w<\delta_0\) and sufficiently small \(\theta\ge0\), uniformly
over this family and \(1\le c\le2\), we have
\[
 c_g w e^{-C\theta R}\le I_c^{(2)}(g)
 \le C_g w(1+R)\exp\{2\theta R m_g(a)
                      +C_g\theta^2R+C_g\theta R w\}. \tag{7}\label{eq:7}
\]
The constants and the smallness threshold may depend on the fixed
band and \(A_*\). The lower bound holds for every \(\theta\ge0\)
and is uniform on bounded, uniformly elliptic pinched \(C^2\)
families with \(t_0\) fixed.
For the left sums \(B_\gamma^D=\theta D\sum_{0\le k<N}
a(x_{t_0+kD},\xi_{t_0+kD})\) the same bounds hold with \(w+D\)
in place of \(w\) in the last exponent.
\end{proposition}

\begin{lemma}[Fourth polar moment]\label{lem:moment}
For each fixed \(g\in\mathcal G_\infty\) and the continuous
weights of \eqref{eq:4a} with \(2w<\delta_0\), uniformly in the
tests \eqref{eq:8a} of one box and \(1\le c\le2\),
\[
 c_0 w e^{-C\theta R}\le I_c^{(4)}(g)
 \le C_g w(1+R)\exp\{4\theta R m_g(a)+
                    C_g\theta^2R+C_g\theta R w\}.
 \tag{7a}\label{eq:7a}
\]
The constants in the lower bound are uniform on compact families.
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{moment} and Lemma~\ref{lem:moment}]
The squared transport factor in \eqref{eq:5} cancels the
polar density at the far endpoint of each ray. Indeed,
unfolding the \(x\)-integral over the cover gives the volume
element \(\tau\det A(\rho\tau)\,d\rho\,d\omega_z\) in polar
coordinates, and at the terminal time \eqref{eq:5} reads
\[
             \tau J(\rho\tau)W_\gamma^2=t_0J(\rho t_0).
\]
Thus after multiplication by \(W_\gamma^2\) the density
is exactly \(t_0\det A(\rho t_0)\,d\rho\,d\omega_z\).
Volume comparison is needed only on a fixed short
interval, where the density factor is bounded above
and below on the band. The lower bound follows since
\(|B_\gamma|\le C\theta R\) and the band has length \(2cw\).

For the upper bound we use \(A_*\) also as a common bound for the fourth-moment
tests on \(\mathcal U_g\). The measure \(dv_g(z)\,d\omega_z\) is a constant
multiple of Liouville probability on unit covectors. At fixed speed,
shifting the initial point along the geodesic by \(\rho t_0\) preserves
this measure. For the shifted unit covector \(x\) we write \(\rho x\)
for the result of multiplying its fiber coordinate by \(\rho\). Since
\(|\rho-1|\le2w<\delta_0\), both arguments of the observable in the estimate
\[
 |a(\rho G_g^s x)-a(G_g^s x)|\le C_g A_*|\rho-1|
\]
belong to \(\mathcal U_g\). We obtain
\[
 B_\gamma=\frac{\theta}{\rho}\int_0^{\rho R} a(G_g^s x)\,ds+
                   O(\theta R w).
\]
The radial substitution compares covectors over the same point of a
single ray. For \(B_\gamma^D\) the extra error is \(O(\theta RD)\),
by the uniform Lipschitz bound along each time interval of length \(D\).

It remains to estimate the exponential moment of
the centered orbit integral on the unit shell. For a
transitive \(C^{1+\alpha}\) Anosov geodesic flow and
a bounded family of H\"older observables \(f\) of a
common positive exponent, we have, for \(S\ge1\) and
\(|u|\le u_0\) with \(u_0>0\) sufficiently small,
\[
 \int \exp\!\left(u\int_0^S(f-m_g(f))\circ G_g^t\,dt\right)dm_g
       \le C(1+S)e^{C u^2 S}. \tag{8}\label{eq:8}
\]
The constants may depend on the fixed flow and the
H\"older ball. The uniformity in \(f\) is important
here since the number of tests grows with \(j\).

After radial identification with a smooth reference unit
bundle, the flow is \(C^{1+\alpha}\), possibly with a smaller
exponent. Lemma~\ref{unstable} gives the Anosov splitting.
The invariant volume has full support, so the nonwandering
set is the whole connected bundle and spectral decomposition
gives transitivity~\cite{KH}. We denote by \(\varphi^u\) the
geometric potential, i.e.\ the negative infinitesimal unstable
log Jacobian. Hyperbolicity and H\"older regularity of the
derivative imply that this potential is H\"older. With the base
volume of Lemma~\ref{unstable} it is \(-\tr S^u\). Passing to
an equivalent smooth reference norm on the tangent space changes
the integrated potential by a coboundary. For each invariant
probability \(\mu\), Ruelle's inequality~\cite{Ru} gives
\(h_\mu(G_g^1)+\int\varphi^u\,d\mu\le0\), with equality for \(m_g\)
by the entropy formula~\cite{BP}. By the variational principle the
pressure is therefore zero and \(m_g\) is an equilibrium state.

To pass to the pressure of a shift, we code the flow by a
transitive subshift of finite type \((\Sigma,\sigma)\) with
a H\"older roof \(q\) bounded above and bounded away from
zero~\cite{Bowen,BR}. The coding map \(\pi\) is H\"older in the
basic suspension charts. For \(z\in\Sigma\) we integrate the
potential and the centered observable over one roof, obtaining
\[
 P(z)=\int_0^{q(z)}\varphi^u(\pi(z,t))\,dt,\qquad
 F(z)=\int_0^{q(z)}(f-m_g(f))(\pi(z,t))\,dt.
\]
The shift pressure of \(P\) is zero, and the normalized
suspension of its Gibbs probability \(\beta\) projects to
\(m_g\). Indeed, every invariant probability for the flow
admits an invariant lift. Surjectivity allows us to lift
finite atomic approximations, and compactness gives a lift
by passage to a weak limit. Any weak limit of time averages
of this lift on the suspension is an invariant lift.

Since the coding is finite-to-one, it preserves entropy. By
the suspension entropy formula, the entropy of the flow and the
integral of its potential are obtained by dividing the corresponding
quantities for the shift by the mean roof. The equilibrium
identity above and uniqueness for the shift give the assertion.
In particular \(\int F\,d\beta=0\), and \(F\) has uniformly
bounded H\"older norm for some fixed positive exponent.

Centering removes the first variation of the pressure. We write
\(S_n F=\sum_{l=0}^{n-1}F\circ\sigma^l\) and denote shift pressure by
\(\mathcal P\). Summing over cylinders of length \(n\), denoted by \(C'\), and
using the Gibbs bound and bounded variation of the H\"older sums, we obtain
\[
 \begin{aligned}
  \int e^{u S_n F}\,d\beta
   &\le C\sum_{C'}\exp\left(\sup_{C'}S_n(P+uF)-n\mathcal P(P)\right)\\
   &\le C\exp\big(n(\mathcal P(P+uF)-\mathcal P(P))\big)
     \le C e^{C n u^2}.
 \end{aligned}
\]
In the second inequality the constants in the partition
sum estimate are locally uniform in the H\"older norm by
the finite-state transfer operator theorem~\cite{RT}. For
the last inequality, pressure is analytic near \(P\) and
its derivative \(F\mapsto\int F\,d\beta\) vanishes on our
tests. Its second derivative is bounded on a sufficiently
small ball about \(P\). For a shift of period \(d_0\), apply this
argument on each cyclic class to \(\sigma^{d_0}\) with test \(S_{d_0}F\).
Cyclic permutation gives class mean \(d_0\int F\,d\beta=0\), and
fewer than \(d_0\) remaining terms cost a bounded factor.

For another proof, replace the past at each initial symbol by a fixed
compatible past \(x^*\). Subtracting \(b-b\circ\sigma\), with
\(b(x)=\sum_{k\ge0}[F(\sigma^k x)-F(\sigma^k x^*)]\), leaves a one-sided
function by cancellation. The tails decay geometrically. Splitting at
half the length of agreement bounds the H\"older norm uniformly with
a reduced exponent. Do this also for \(P\). The normalized Ruelle
operator \(\mathcal L\) preserves constants and the projected Gibbs
integral, with \(\mathcal L((v\circ\sigma)u)=v\mathcal L u\).
On centered functions \(I-\mathcal L\) has bounded inverse by
\cite{BowenBook,RT}, using the mixing return on each cyclic class and
cyclic permutation on class constants. Thus \(v=(I-\mathcal L)^{-1}_0
\mathcal L F\) is uniformly bounded and \(D_F=F+v-v\circ\sigma\)
satisfies \(\mathcal L D_F=0\). Taylor's formula and positivity give
\(\mathcal L(e^{uD_F})\le e^{Cu^2}\). Iterating the product identity
and integrating gives \(\int e^{uS_n D_F}\,d\beta\le e^{Cnu^2}\).
The coboundaries telescope at bounded cost.

To pass from either symbolic estimate to
the flow we group the suspension integral according to the number
of complete roofs. The two partial roofs contribute a bounded
factor, and for each possible count we may drop its indicator by
positivity. Shift invariance and the upper bound on the initial
roof then reduce the integral to the symbolic one. There are at
most \(C_g(1+S)\) possible counts, proving \eqref{eq:8}.

We now substitute \(S=\rho R\) and \(u=p\theta/\rho\) in
\eqref{eq:8}. The speed cancels in the mean term, leaving exactly
\(p\theta R m_g(a)\), and the radial interval contributes a factor
\(O(w)\). This gives \eqref{eq:7} and \eqref{eq:7a} without any
uniformity assumption on the pressure constants as the metric varies.
\end{proof}

The power of the moment matters even for a constant
observable. In both arguments we bound the \emph{squared}
kernel norm by a loss times \((I_c^{(p)})^{2/p}\).
On taking the square root we see that the
contribution of the mean to the logarithm is
\[
       \frac{1}{p}\big(p\theta R m_g(a)\big)=\theta R m_g(a).
\]
The scalar exponential in the strip argument cancels precisely
this term. Thus the fourth moment in \eqref{eq:7a} must occur
through its square root in the bound for the squared norm.
\section{Quantization, smoothing and fixed endpoints}\label{sec:quantization}

Proposition~\ref{moment} and Lemma~\ref{lem:moment} estimate the moment
for the original metric \(g\), but the wave expansion requires a smooth
metric \(g'\). We must therefore compare the states for these metrics
as well as the weights in \eqref{eq:6}. For the weights we join the
same lifted endpoints in both metrics. The losses in this boundary
value problem grow only polynomially with the length of the ray.

\subsection{A countable family of tests}\label{sec:tests}

We fix a compatible real analytic structure~\cite{Whitney}, a
finite relatively compact analytic atlas and a positive auxiliary
metric \(g_*\) smooth in this structure. The analytic atlas serves
only to control repeated differentiation of cutoffs and coordinate
changes. Neither the metric nor the observable need be analytic.
We use Gevrey-2 cutoffs supported compactly inside slightly
larger charts. Products, rescalings and normalization of the flat
function \(\exp(-1/t)\) for \(t>0\) give such cutoffs and square
partitions~\cite{Rodino}. Their derivatives of order \(s\) are bounded
by \(C^{s+1}(s!)^2\), and analytic changes of coordinates on compact
overlaps preserve this bound after an increase of \(C\).

We use real Gevrey cutoffs \(\chi_i\) satisfying \(\sum_i\chi_i^2=1\) on
the base. With \(a_i\) denoting the expression of \(a\) in chart \(i\), we
define \(A_h(a)\) on half-densities as the sum of the local kernels
\[
 \frac{\chi_i(x)\chi_i(x')\kappa_i(x,x')}{(2\pi h)^d}
 \int_{\mathbb R^d}e^{i(x-x')\cdot\xi/h}
       a_i\big((x+x')/2,\xi\big)\,d\xi ,
\]
where \(\kappa_i\) is a symmetric Gevrey cutoff supported in a small
neighborhood of the diagonal and equal to one near it. The cutoffs
ensure that the midpoint lies in the chart. Thus \(A_h(1)=I\), and
\(A_h(a)\) is self-adjoint for real compactly supported symbols.

To obtain a common exceptional set for all observables, we first
reduce to a countable family of tests. We cover \(T^*M\) by the
interiors of smaller boxes nested in countably many coordinate boxes,
each with a Gevrey cutoff supported in the chart and equal to one on
the smaller box. Any compactly supported symbol is then a finite sum
of smooth pieces supported in smaller boxes. On a larger coordinate
torus with rescaled coordinates \(X\) we use the real tests
\[
 \pm\chi_{\mathrm{box}}\frac{\cos(\ell\cdot X)}{1+|\ell|},\qquad
 \pm\chi_{\mathrm{box}}\frac{\sin(\ell\cdot X)}{1+|\ell|},
 \quad \ell\in\mathbb Z^{2d},\quad |\ell|\le M_j .
 \tag{8a}\label{eq:8a}
\]
Here \(\chi_{\mathrm{box}}\) is the outer cutoff, and we take
\(M_j=j\) in \eqref{eq:3} and \(M_j=R\) in \eqref{eq:4a}.
Including the constant mode with cutoff, there are \(O(M_j^{2d})\)
tests in each fixed box. The normalization gives a common
bound for the supremum and Lipschitz norms of their zero
extensions on all of \(T^*M\), depending only on the box and the
auxiliary choices. In particular both bounds hold throughout
the thick shell \(\mathcal U_g\) of Proposition~\ref{moment},
including in the radial directions. The derivatives of order
\(s\) are bounded by \((CM_j)^{s+1}((s+1)!)^C\).

The tests in a box satisfy \(\|A_h(a)\|\le C\) uniformly. If \(M_0\) bounds
their suprema, this follows from sharp G{\aa}rding applied to \(M_0^2-a^2\)
and the composition formula for \(A_h(a)^2\)~\cite{Zw}. Both errors are
\(O(hM_j^C)\) since they involve only finitely many symbol seminorms.

As \(M_j\to\infty\), every smooth piece supported inside the box
has a Fourier expansion in these modes. Normalization multiplies
the Fourier coefficients by at most \(1+|\ell|\), preserving
rapid decay. The coefficients may be complex and are absolutely
summable. The tail beyond \(M_j\) is \(O_{a,n}(M_j^{-n})\) in any
prescribed finite set of symbol seminorms for each fixed \(n\),
hence also in operator norm and in the Liouville mean.

\subsection{Smoothing and transfer}\label{sec:smoothing}
For logarithmic times at the scale of \eqref{eq:4} we write
\(g'=P_\epsilon g\), where \(P_\epsilon\) is a fixed linear
smoothing operator. We localize the coordinate components by a
partition summing to one, extend them by zero in the larger charts,
convolve and reassemble the tensor. We use a compactly supported
Gevrey-2 kernel of mass one with vanishing first and second
moments, rescaled to length \(\epsilon\). A linear combination of
two dilations of a single radial kernel suffices. We use a radial
kernel also at the \(C^2\) endpoint. For a bounded \(C^{2,\alpha}\)
family with \(\alpha>0\) the moment conditions give
\[
 \|g'-g\|_{C^i}\le C\epsilon^{2+\alpha-i}\quad(0\le i\le 2),
 \qquad \|g'\|_{C^{2,\alpha}}\le C . \tag{9}\label{eq:9}
\]
Moreover, for all \(s\ge0\) we have in the fixed charts
\[
 |\partial_x^s g'|\le C^{s+1}((s+1)!)^C L^{(s-2)_+}. \tag{10}\label{eq:10}
\]
The estimate \eqref{eq:9} follows from Taylor's formula with H\"older
remainder. For \eqref{eq:10} we differentiate the localized tensor at
most twice, placing the remaining derivatives on the scaled kernel.
The coordinate changes and partitions satisfy the derivative bounds
above. By linearity, \eqref{eq:10} also holds for the first derivative
with respect to any affine metric parameter whose direction is bounded
in \(C^2\), and higher parameter derivatives vanish. The
smoothing is fixed throughout each frequency interval. We use the
eigenfunction equation only for the original metric of the state.
The longer evolution in \eqref{eq:4a} requires greater
accuracy. Smoothness alone gives no control on the growth of
the derivatives with the order. We retain the localization and
the notation \(P_\epsilon\) but modify the kernel to cancel more
moments. Starting with a compactly supported Gevrey-2 kernel
\(K\) of mass one on \(\R^d\), we choose distinct positive numbers
\(a_1,\ldots,a_{24}\) and impose the 24 moment conditions
\[
  \sum_{\nu=1}^{24}c_\nu a_\nu^k=\one_{k=0}\quad(0\le k\le23),
  \qquad K_0(x)=\sum_{\nu=1}^{24}c_\nu a_\nu^{-d}K(x/a_\nu).
\]
Invertibility of the Vandermonde system gives \(K_0\) of mass
one with all moments of total degrees 1 through 23 equal to zero.
We localize the tensor components with the Gevrey partition and
convolve in each chart with \(\epsilon^{-d}K_0(\cdot/\epsilon)\).
Summing with larger cutoffs equal to one on the enlarged supports
gives a fixed linear smoothing \(g'=P_\epsilon g\) satisfying
\[
 \|g'-g\|_{C^3}\le C L^{-24}=C H^{-3},\qquad
 |\partial^k g'|\le R^{C(k+1)} L^{(k-3)_+}.
\tag{10a}\label{eq:10a}
\]
The first bound follows from a uniform \(C^{27}\) estimate by Taylor
expansion through degree 23 of the jets of order at most three.
Although \(K_0\) may change sign, ellipticity and pinching persist for
large \(j\). For the second bound we leave up to three derivatives
on the tensor and let the remaining derivatives act on the scaled
kernel, using the chain rule for cutoffs and coordinate changes. At
fixed order we may leave all derivatives on the tensor. For an affine
parameter \(v\) with uniformly bounded smooth direction we count the
parameter derivatives in \(k\). The second parameter derivative of
the metric vanishes. At each fixed order the same Taylor argument
gives convergence in \(C^\infty\), uniformly on compact families.
We may thus adjoin the approximants for large \(j\) while preserving
relative compactness among negatively curved metrics.

In \eqref{eq:10a} the range is \(0\le k\le K(R+1)\) for any fixed
\(K>0\). At the endpoint we return to the radial smoothing of
\eqref{eq:10} with a change of length in Section~\ref{sec:arcgeometry}.

For a positive H\"older exponent the choice of scale in
\eqref{eq:4} allows a direct comparison of the residuals. We
regard \(u\) as the same half-density for \(g\) and \(g'\),
which on functions amounts to applying the volume-ratio unitary.
In proving \eqref{eq:2} we may assume that \(r_h=\|(H_g-1)u\|\)
satisfies \(r_h\le h\), since otherwise boundedness of the
observable gives the estimate. Uniform ellipticity, the
ordinary local elliptic estimate and interpolation then bound
the semiclassical Sobolev norm of order two of \(u\). For
the Laplacian on half-densities the coefficients of order
two depend on the metric, those of order one on its first
jet and those of order zero on its second jet. Subtracting
the two expressions and using \eqref{eq:9}, we obtain
\[
 \|(H_{g'}-1)u\|
 \le r_h+C(\epsilon^{2+\alpha}+h\epsilon^{1+\alpha}
                       +h^2\epsilon^\alpha)
 \le r_h+C h e^{-c j} \tag{11}\label{eq:11}
\]
for some \(c>0\). It is the first error term that requires the
lower bound \((2+\alpha)\delta>1\) on the smoothing exponent.

\subsection{Stability with endpoints fixed}\label{sec:stability}

\begin{lemma}[Variation with prescribed lifts]\label{variation}
Let \(g_v\) be a differentiable path of \(C^2\) metrics in the
pinched family, with \(\dot g_v=k\). For distinct fixed endpoints
upstairs let \(r_v\) be their distance and \(c_v\) their unit-speed
geodesic. Then
\[
       \partial_v r_v=\frac12\int_0^{r_v}
                  k_{c_v(s)}(\dot c_v(s),\dot c_v(s))\,ds .
\]
On the common time interval \([0,\tau]\) the phase at the output
has derivative \((r_v/\tau)\partial_v r_v\). Along a metric segment,
the change in length, position, velocity and aligned parallel frames
on bounded speed bands is at most \(C(1+R)^C\) times the \(C^1\)
difference of the metrics.
\end{lemma}

\begin{proof}
Fixing the endpoints eliminates the path variation from
the first variation of energy and gives homogeneous
boundary conditions for the variation field. The initial
velocity depends differentiably on \(v\) by invertibility
of the endpoint map in Lemma~\ref{radial}. With
\(x_v(t)=c_v(r_v t/\tau)\) we differentiate the identity
\(\frac12\int_0^\tau|\dot x_v|_{g_v}^2\,dt=r_v^2/(2\tau)\). The
boundary term vanishes because both endpoints are fixed, and
the interior path term vanishes by the geodesic equation. The
remaining term is \(\frac12\int_0^\tau k(\dot x_v,\dot x_v)\,dt\),
proving both derivative formulas.

For the uniform estimate we denote by \(\eta\) a bound on the
difference of the metrics in \(C^1\). We interpolate linearly
in the pinched neighborhood, parametrizing each connecting
geodesic on \([0,\tau]\). In parallel frames the variation
field \(J\) has zero boundary values and satisfies
\[
 J''-\mathcal K(t)J=f,\quad
 \mathcal K=-\Riem(\,\cdot\,,\dot x)\dot x\ge0,\quad
 |f|\le C\eta .
\]
Here \(f\) comes from varying the connection applied to the
two velocities. The geodesic equation and invertibility of
the endpoint map give existence and differentiability along
the entire segment. Since \((|J|)''\ge-|f|\), comparison with
\(C\eta t(\tau-t)/2\) gives a quadratic bound on \(|J|\), with a
regularization at the zeros. The equation then bounds \(J''\),
and difference quotients on unit subintervals give a polynomial
bound on \(J'\). Near an endpoint one-sided quotients suffice.
The length estimate follows from the first variation formula.

For parallel normal frames with aligned initial data the difference
is again bounded by \(C(1+R)^C\eta\). Commuting the variation through
parallel transport produces forcing terms involving the curvature
applied to \(J,\dot x\) and the variation of the connection, while
the homogeneous transport is isometric. Short parallel identifications
in bounded geometry suffice for all these comparisons.
\end{proof}

\begin{lemma}[Stability of the weights]\label{stability}
For the tests of one box in \eqref{eq:8a} and \(0\le\theta\le1\),
on a uniformly elliptic and pinched bounded \(C^{2,\alpha}\) family,
let the metrics differ by \(\eta\le1\) in \(C^2\) and let the joining
segment remain pinched. On the same lifted endpoints, with speeds
in \([1/4,4]\) and with small path displacement, the changes of
\(\log W_\gamma\) and \(B_\gamma\) are bounded respectively by
\(C(1+R)^C\eta^\alpha\) and \(C(1+R)^C\eta\).
\end{lemma}
\begin{proof}
Use the aligned frames of Lemma~\ref{variation} and common time, with
Jacobi matrices \(A(\rho t)/\rho\) of initial derivative \(I\). The
constant factor cancels in \eqref{eq:5}. Write \(\mathcal K_i\) for
the coefficients in common time, so \(J_i''=\mathcal K_i J_i\), and put
\(P(t)=\int_0^t(\mathcal K_1-\mathcal K_2)\,ds\). Up to \(t_0\) the
difference of fundamental matrices is \(O(\|P\|_\infty)\). Indeed,
integrate Duhamel's formula by parts against \(P\) in the lower left
block. The two fundamental factors and their time derivatives are
bounded. Uniform invertibility at \(t_0\) gives this bound for the
difference \(Z\) of the shapes. Subsequently
\[
 Z'=-S_1 Z-ZS_2+\mathcal K_1-\mathcal K_2 .
\]
The left and right factors of the homogeneous propagator are contractions
by positivity. Their derivatives in the integration time are bounded
since the shapes are bounded away from the pole. Integration by parts
therefore gives \(\|Z\|_\infty\le C(1+R)\|P\|_\infty\). Integrating
the trace controls the difference of log weights by
\(C(1+R)^2\|P\|_\infty\). This argument requires only two metric derivatives.

Here the pointwise forcing is \(O((1+R)^C\eta^\alpha)\) by the path
estimate and the H\"older bound on curvature. For \(B_\gamma\) the
Lipschitz test bound and the position and momentum estimates alone give
\(O((1+R)^C\eta)\), also for the sampled sums.
\end{proof}
\section{A short initial operator}\label{sec:initial}

We propagate with the metric \(g'\). At both scales the
kernels act on functions with input measure \(dv_{g'}(z)\)
after the half-density identification. We write
\(U(t)=\exp(-it(H_{g'}-1)/(2h))\). For any approximation \(v\)
to a unit state \(u\), the spectral theorem and unitarity give
\[
 \sup_{0\le t\le R}\|U(t)v-u\|
 \le \|v-u\|+\frac{R}{2h}\|(H_{g'}-1)u\|.
\]
This follows from \(|e^{-it(s-1)/(2h)}-1|\le t|s-1|/(2h)\).
The residual will be controlled by \eqref{eq:11}, \eqref{eq:51}
for a corrected state, or \eqref{eq:13a}. We construct \(v\) by
inverting a short-time operator on the energy shell.

We fix a cutoff \(0\le\chi\le1\) of Gevrey class two, supported
in \([-1,1]\) and equal to one on \([-1/2,1/2]\). We put
\[
 T_h(x,z)=h^{-d/2}\sum_\gamma e^{i\lambda\phi(t_0,\gamma x)}
               \chi\big((d_{g'}(z,\gamma x)/t_0-1)/w\big).
 \tag{12}\label{eq:12}
\]

\begin{lemma}[Access to the energy shell]\label{initial}
With the parameters \eqref{eq:3}--\eqref{eq:4} and \(t_0\) sufficiently small on the bounded family, \(T_h\) is
uniformly bounded on \(L^2\). If \(\|u\|=1\) and
\(\|(H_{g'}-1)u\|\le C h\), there is a unit vector \(v=T_h f_h\) with
\[
 \|f_h\|\le C,\qquad \|u-v\|\le C e^{-c'j}. \tag{13}\label{eq:13}
\]
Here and later the positive constant \(c'\) may decrease.
\end{lemma}

\begin{lemma}[Initial states at the smooth scale]\label{lem:initial}
Use \eqref{eq:4a} and \eqref{eq:10a}. For \(t_0\) sufficiently
small, fixed independently of \(j\), every unit eigenstate \(u\)
of the original metric \(g\in\mathcal G_\infty\) at frequency
\(\lambda=1/h\) admits an input \(\psi_h\) such that
\[
 \begin{gathered}
 \|(H_{g'}-1)u\|\le C H^{-3},\qquad
 v_h=T_h\psi_h,\qquad \|v_h\|=1,\\
 \|\psi_h\|\le R^C,\qquad \|v_h-u\|\le C h R^C .
 \end{gathered}
 \tag{13a}\label{eq:13a}
\]
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{initial} and~\ref{lem:initial}]
At short times we can use the final covector in place of the initial point to construct a parametrix
on the energy shell. If \(t_0\) is less than a fixed fraction of the injectivity radius, the
short lift on the support of \eqref{eq:12} is unique. For both widths \(w\) we make the same
change of variables in the kernel of \(T_hT_h^*\) near \(x=x'\), replacing \(z\) by
\[
 \xi=\int_0^1 \partial_x\phi(t_0,x'+s(x-x'),z)\,ds ,
\]
where we have indicated the pole in the last argument.
On the diagonal the Jacobian matrix is the mixed Hessian,
which is uniformly invertible on the annulus. Indeed,
for fixed output \(x\) the map from the pole to the final
covector is \(z\mapsto-(\exp_x^{-1}z)^\flat/t_0\). The
short-time Jacobi equation and Lemma~\ref{radial} bound its
differential and the inverse differential. In the resulting
inverse charts the phase becomes \((x-x')\cdot\xi/h\). Off
a fixed neighborhood of the diagonal, the difference of the
input gradients is bounded away from zero on the support.
These gradients are, up to sign, the initial covectors of
two geodesics from \(z\), and the short-time endpoint map
is uniformly Lipschitz on the common speed band.

On the diagonal the amplitude is the square of the cutoff at speed
\(|\xi|_{g'}\) times a positive factor bounded above and below, coming
from the Jacobian, densities and Fourier normalization. We denote this
amplitude by \(s_h\). It is elliptic on \(\big||\xi|_{g'}-1\big|\le w/3\),
since there the pole at time \(-t_0\) is unique and the cutoff equals
one. We fix \(\chi_w\) equal to one within \(w/8\) of unit speed and zero
outside the \(w/4\) band. Quantizing \(\chi_w/s_h\) there gives \(Q_h\),
while quantizing \((1-\chi_w)/(|\xi|_{g'}^2-1)\) gives an operator \(D_h\)
of order \(-2\). We will estimate the remainder in the identity
\[
 T_hT_h^*Q_h+D_h(H_{g'}-1)=I+\mathcal R_h.
\]
For the logarithmic times the fixed-order distance bounds on this
annulus are \(O_s(L^{(s-2)_+})\) at positive total order \(s\),
including derivatives in any fixed number of affine directions.
Indeed the one-segment argument for \eqref{eq:15} below uses
a bounded inverse and bounded time here. At fixed order all the
factors counting derivatives are constants. We apply the fixed-order
semiclassical calculus~\cite{Zw}.
For any \(\delta<\delta'<1/2\), the powers of \(j\) arising
from the shell cutoff can be absorbed at each fixed positive
derivative order in \(h^{-\delta' s}\). The mixed matrices
are uniformly H\"older for \(\alpha>0\) by \eqref{eq:9} and the bounded-time
flow equation. At the endpoint use the common continuity modulus of
Section~\ref{sec:arcgeometry}. In either case a fixed finite partition into inverse
charts suffices. By the inverse function rule the new amplitudes belong
to \(S_{\delta'}^0\), with a loss of at most \(h^{-\delta'}\)
per derivative. Off the diagonal each integration by parts gains
\(O(h^{1-\delta'})\) before the fixed kernel prefactor.

The usual \(S_{\delta'}\) composition and amplitude reduction formulas have
leading-order \(L^2\) error \(O(h^{1-2\delta'})\). It follows that \(T_h T_h^*\)
and hence \(T_h\) are uniformly bounded. The symbol of \(Q_h\) is bounded in
\(S^0_{\delta'}\). Division in the definition of \(D_h\) costs a polynomial
in \(j\), and the derivatives satisfy the same exotic bounds, with a slightly
larger \(\delta'<1/2\) if necessary. Composition with \(H_{g'}-1\) gives
\(\|\mathcal R_h\|\le Cj^C h^{1-2\delta'}\) by \eqref{eq:10} and the bounds
on the two lower-order coefficients of the differential expression.

Since \(\|D_h\|\le Cj^C\) and \(\|(H_{g'}-1)u\|\le Ch\), the
localization error is \(O(j^C(h+h^{1-2\delta'}))=O(e^{-c'j})\).
Thus \(v_0=T_hT_h^*Q_hu\) differs from \(u\) by \(O(e^{-c'j})\).
Taking \(f_h=T_h^*Q_hu/\|v_0\|\) proves \eqref{eq:13}. The same
localization cuts off any fixed order-zero observable outside a
compact shell with exponentially small error in \(j\).

At the smooth scale elliptic regularity bounds the semiclassical
Sobolev norm of order two of \(u\). Since the coefficients of the
Laplacian on half-densities involve at most two derivatives of the
metric, \eqref{eq:10a} gives the residual in \eqref{eq:13a}. On
the short annulus every fixed derivative of the phase is uniformly
bounded, while derivatives of the cutoff of fixed order are
\(R^{O(1)}\). Again finitely many inverse charts suffice. Off the
diagonal, integration by parts gains any fixed power of \(h\) up
to a factor \(R^{O(1)}\). Amplitude reduction, composition and the
operator norm estimates involve only finitely many seminorms, so
\[
 \|T_hT_h^*\|+\|Q_h\|+\|D_h\|\le R^C,\qquad
 \|\mathcal R_h\|\le ChR^C .
\]
It follows that \(v_0=T_hT_h^*Q_hu=u+O_{L^2}(hR^C)\).
With \(\psi_h=T_h^*Q_hu/\|v_0\|\) the product bound gives
\(\|\psi_h\|\le R^C\), and the normalized image \(v_h\)
satisfies \eqref{eq:13a}. All these inputs and images
are independent of the observable and of \(\zeta\).
\end{proof}

\section{High derivatives with both endpoints fixed}\label{sec:vertices}

We work with \(g'=P_\epsilon g\) at either scale, including the
dyadic rounding of Section~\ref{sec:arcgeometry}. We need uniform ellipticity,
pinching and two-jet bounds, and \eqref{eq:10} for the metric and
the smoothed direction of an affine coordinate \(v\). These hold
also under \eqref{eq:10a}. All times of evaluation are fixed when
differentiating. On both grids \(M_j=w^{-1}\le R\), and for
\(k\le K(R+1)\) all factors \(C^{k+1}((k+1)!)^C\) are at most
\(R^{C'(k+1)}\) for each fixed \(K\). The estimates are local in
lifted charts and uniform on compact speed bands in \((0,\infty)\).

\subsection{Implicit differentiation}\label{sec:implicit}

We estimate entries of jets in systems of dimension \(R^{O(1)}\).
We may enlarge the fixed \(K\) to cover a fixed number of extra orders.
\begin{lemma}[Implicit differentiation]\label{lem:implicit}
For any fixed \(K>0\), consider the bounds on a map \(Y\)
\[
             |\partial^sY|\le R^{Cs}L^{s-1}\qquad(1\le s\le K(R+1)). \tag{14}\label{eq:14}
\]
The constants may depend on \(K\) and are uniform in \(s,j\).
The bounds \eqref{eq:14} persist under a fixed number of compositions.
They also hold for solutions of smooth implicit equations
whose defining map satisfies \eqref{eq:14} at the solution and whose partial
Jacobian in the unknowns has inverse bounded by \(R^C\). The same
conclusion holds for a bounded-time ODE with bounded first variation
propagator and vector field satisfying \eqref{eq:14}, including constant
parameters among the variables. An outer function with derivatives
bounded by \(R^{C(s+b+1)}L^{s+b}\), \(0\le s\le K(R+1),\ b\ge0\), retains this
bound on composition with such a map, with an enlarged constant.
\end{lemma}

\begin{proof}
The chain rule preserves the power of the smoothing scale at each
order. Indeed, a partition into \(k\) blocks of sizes \(s_i\)
summing to \(s\) gives the power \(k-1+\sum(s_i-1)=s-1\), or
\(k+b+\sum(s_i-1)=s+b\) for the outer function in the last
assertion.

In the implicit equation we isolate the term linear in the highest
derivative and apply the inverse Jacobian. This bounds the first
derivative by \(R^C\). At higher orders, viewing inputs and unknowns
as a single map, we find at least two factors of positive order in
each remaining term. Variation of constants in the linearized
differential equation gives the same recursion. Each tree in the
expansion has \(s\) leaves and at most \(s-1\) internal vertices.
Their arities sum to at most \(2s-2\) and their excesses over one
sum to \(s-1\).

There are at most \((Cs)^{Cs}\) such labeled trees. Indeed, it
suffices to count ordered trees on at most \(2s\) vertices and
assign the input labels to the leaves. Coordinate sums, inverse
matrices and bounded time integrals contribute at most
\(R^{C(1+k)}\) at a vertex of arity \(k\). The resulting constant is
independent of the depth. In the differential equation we include
the initial data among the variables and work on a fixed number of
bounded chart pieces.
\end{proof}

\subsection{Rays with prescribed endpoints}\label{sec:rays}

Prescribing both endpoints replaces growth under forward evolution
by the cost of inverting the second variation with Dirichlet data.

\begin{lemma}[Endpoint estimates]\label{lem:ray}
Use \(g'\), with endpoints in lifted charts and speed in a fixed
compact subinterval of \((0,\infty)\), for \(t_0\le t\le \tau\).
The following bounds are joint in endpoint coordinates and the one
affine parameter. The points \(P_{s,t}\), velocities and momenta at
any stipulated time \(0\le s\le t\) satisfy \eqref{eq:14}, as do \(\rho\)
and the phase \(\phi\). Here and below positions are measured in
local charts about their real values. The maps into such charts need
only be defined locally.
\end{lemma}

\begin{proof}
We recover the whole ray as a critical point of the action on broken
geodesics. We divide the time into \(n\le CR\) equal intervals of small
duration \(\Delta\) bounded away from zero, using a single interval for
short times. Each segment lies in a uniform normal neighborhood. On the
bounded velocity set the geodesic vector field satisfies \eqref{eq:14}.
Indeed a connection derivative of order \(s\ge1\) uses at most \(s+1\)
metric derivatives. Differentiating the inverse by the product rule
costs at most \(L^{s-1}\) in total by \eqref{eq:10}, since the sum of
\((k_i-2)_+\) over factors of total order at most \(s+1\) is at most
\(s-1\). Derivatives in \(v\) use the same bounds by linearity. The
first variation on each short interval is uniformly bounded by the
two-jet bound. Its velocity-to-endpoint block is invertible with
bounded inverse by Jacobi comparison and the lower bound on \(\Delta\).
Lemma~\ref{lem:implicit} thus applies to the flow and its short boundary
problem. The signed endpoint momenta are the gradients of the short
action \(d^2/(2\Delta)\) by first variation and satisfy \eqref{eq:14}.

Stationarity of the sum of the short actions in the \(n-1\)
interior vertices says precisely that the incoming and outgoing
momenta agree. The Jacobian of these equations in the vertices is
the Hessian of the action. On vectors \(V_i\) with \(V_0=V_n=0\)
its quadratic form is the index form of the piecewise Jacobi
interpolant \(V\), since the corner acceleration terms cancel at
stationarity. Nonpositive curvature and Cauchy--Schwarz give the
lower bound
\[
 \int_0^t |\nabla_s V|^2\,ds\ \ge\,
 \sum_{i=1}^n |V_i-\mathcal P_i V_{i-1}|^2/\Delta
 \ \ge\ c n^{-2}\sum_{i=1}^{n-1}|V_i|^2 ,
\]
where \(\mathcal P_i\) denotes parallel transport. The last inequality
follows by telescoping in a parallel frame, and passage to coordinate
norms changes the bounds by fixed factors. Thus the inverse Hessian
grows at most polynomially in \(R\). A single application of implicit
differentiation now treats all the vertices. Interpolating on the
short segments gives \eqref{eq:14} at arbitrary times, hence also for
the speed and \(\phi=t(\rho^2+1)/2\). Both endpoints may vary. In
particular, \(d_x\phi\) satisfies \eqref{eq:14} directly, being a
momentum.
\end{proof}

\begin{proposition}[Derivatives along a ray]\label{jets}
Under the hypotheses of Lemma~\ref{lem:ray}, put \(r=d_{g'}(z,x)\),
\(Y=\operatorname{grad}r\), \(Z=(r/t)Y\). Then
\[
\begin{aligned}
 |\partial^s r|+|\partial^s\phi|&\le R^{C(s+1)}L^{(s-2)_+},\\
 |\partial^s Y|+|\partial^s Z|&\le R^{C(s+1)}L^{(s-1)_+},\\
 |\partial^s\log W|&\le R^{C(s+1)}L^s .
\end{aligned} \tag{15}\label{eq:15}
\]
Here \(0\le s\le K(R+1)\) counts both endpoints and \(v\), and
\(x_+=\max(x,0)\). The bounds for \(r,Y\) hold on any annulus
\(r_0\le r\le C(1+R)\), \(r_0>0\) fixed. For arbitrary orders
at logarithmic times one can replace \(R^{C(s+1)}\) throughout by
\(\mathcal C_{s+2}\), where
\(\mathcal C_n=\exp\{C(n+1)^8\log(2+j+n)\}\).
In particular \(\log\mathcal C_{A j^{1/10}+O(1)}=o(j)\) since \(8/10<1\).
For $B$ take a signed test of~\eqref{eq:8a} in one fixed box, with the cutoff for the chosen grid; for the transported weights,
\[
 |\partial^k\log W|+|\partial^k B|\le R^{C(k+1)}L^k,\quad 0\le k\le K(R+1). \tag{16}\label{eq:16}
\]
\end{proposition}

\begin{proof}
At order zero the phase and length are \(O(1+R)\). To save one more
power of \(L\) than in \eqref{eq:14} for the phase, first take an
endpoint derivative whenever possible. It gives a signed momentum,
so \(s-1\) more derivatives cost at most \(L^{(s-2)_+}\). For pure
parameter derivatives start instead with Lemma~\ref{variation},
\[
 \partial_v\phi=\tfrac12\int_0^t
       (\partial_v g')_{x_u}(\dot x_u,\dot x_u)\,du .
\]
For \(s=1\) the integrand is bounded. For \(s\ge2\), if \(k\)
derivatives of the direction are spatial, they require \(k\)
positive-order position factors. With \(b\) positive-order velocity
factors the cost is at most
\(L^{(k-2)_++s-1-k-b}\) by \eqref{eq:10} and \eqref{eq:14}.
Here \(k+b\ge1\) since the direction is constant in \(v\), giving
at most \(L^{s-2}\). Product counts and the time integral cost
\(R^{C(s+1)}\). This works for several affine parameters as well.

On a positive speed band recover \(r=t(2\phi/t-1)^{1/2}\). In a
product of positive phase jets of total order \(s\), the sum of
the losses is at most \((s-2)_+\). The definitions of \(Y,Z\)
and differentiation of the inverse metric now give the second line.
For the annulus choose the unvaried distance as a fixed travel time
at each point, using the subdivision with lower time bound \(r_0\)
and upper bound \(C(1+R)\). For unrestricted \(s\) repeat the proof
with \(R\) in the polynomial majorants replaced by \(R+s+2\)
and \(K\) fixed. At logarithmic times the resulting constant is
\((2+j+s)^{C(s+1)}\le\mathcal C_{s+2}\).

Finally \(\log W=-\tfrac12\int_{t_0}^t(\operatorname{div} Z)(s,x_s)\,ds\).
The extra velocity derivative in the divergence costs exactly \(L^k\)
at order \(k\) by \eqref{eq:14}, and the density term uses at most
\(k+1\) metric derivatives. Lemma~\ref{lem:implicit} preserves this loss
along \(x_s\). For \(B\) use the same composition rule on the tests
\eqref{eq:8a} along the ray in phase space, with \(M_j\le R\).
Integration costs at most \(O(R)\), proving \eqref{eq:16}.
\end{proof}

\paragraph{Spatial contraction.}
The sign behind the spatial estimate can also be seen along a single ray.
For \(S=\nabla^2r\), let \(S[k]\) sum insertions of \(S^\sharp\) in \(k\) slots.
In a frame parallel at the point, for any covariant tensor \(T\),
\((\nabla_Y\nabla T)(v,\cdot)=\nabla_v(\nabla_Y T)-\nabla_{S^\sharp v}T+
\Riem(Y,v)\cdot T\).
Thus differentiating \(\nabla_Y S=-S^2-\Riem_Y\) \(k\ge1\) times leaves
\((\nabla_Y+S[k+2])\nabla^k S\) equal to terms of lower order in \(S\).
The square supplies the original two slots and each commutation adds one.
Curvature acts algebraically and \(\nabla Y=S^\sharp\).
The homogeneous evolution is contractive since \(S\ge0\), as is the
corresponding transport with \(\nabla Z=(dr\otimes dr+rS)^\sharp/t\ge0\).

\paragraph{Fixed orders on smooth families.}
For a bounded smooth family take any fixed number of smooth parameter
directions with bounded seminorms. Each fixed mixed derivative
\(\nabla_x^k\partial_v^\gamma r\) of positive order for \(r\ge r_0\)
is polynomially bounded in \(1+r\). Indeed one can leave the finitely
many derivatives on the tensors, use \(L=1\) in the preceding proof
with size parameter \(2+r\), and convert to covariant derivatives by
the connection formula. Each first variation is linear in the
direction, so normalization gives a bound linear in its required
seminorms.

Along a smooth pinched interpolation the first variations of
positions, velocities at fixed fractions of the ray, speed, length,
\(\log W\) and \(B\) cost at most \(CR^C\) times the \(C^3\)-norm of
the direction. The flow uses one metric derivative, its differential
uses two and evaluation at moving points uses at most three.
For \(B\) the common Lipschitz bound suffices.

For lengths \(\ge l_*>0\) and at most \(CR\) the same polynomial bound
holds for the first endpoint derivatives of \(\log J\). Indeed, in
\eqref{eq:5} we can fix an initial time less than \(l_*/2\) and use the
original length as reference total time. Allowing times up to \(CR\)
changes only the constant in \(n\le C'R\). The corresponding comparisons
follow by integration of the first variations in uniform charts or by
estimating the length of the variation path.
\subsection{A system with intermediate displacements}\label{sec:displacements}

Estimating \(k\) successive pullbacks separately at order \(s\)
could cost \(R^{Cks}\). We introduce all \(k\) displacements at once.

\begin{lemma}[Intermediate points]\label{lem:displacements}
Under the hypotheses of Lemma~\ref{lem:ray}, fix
\(\tau\ge t\ge s_1\ge\cdots\ge s_k\ge t_0\),
\(1\le k\le m+1\). Set
\[
 X_1=P_{s_1,t}(x),\qquad
 X_{i+1}=P_{s_{i+1},s_i}(X_i+u_i)\quad(1\le i<k). \tag{17}\label{eq:17}
\]
Here addition is in a chosen local chart at the corresponding vertex.
The variables \(u_i\) will be set to zero after differentiation.
All \(X_i\) and \(X_i+u_i\) satisfy \eqref{eq:14} at zero displacements, jointly
in \(x,v\) and all the \(u_i\), with one uniform constant.
\end{lemma}

\begin{proof}
At zero displacement all the points lie on one ray, which will simplify
the inverse Jacobian. Each equation in \eqref{eq:17} satisfies
\eqref{eq:14} in its inputs and unknowns. The Jacobian in the \(X_i\)
is unit lower bidiagonal in blocks. Writing \(D_i\) for the spatial
differential of \(P_{s_{i+1},s_i}\) at \(X_i\) for \(u=0\), we have for
\(b>a\)
\[
 (I-\mathcal N)^{-1}_{ba}
     =D_{b-1}\cdots D_a
     =dP_{s_b,s_a}(X_a),\qquad
       \mathcal N_{i+1,i}=D_i ,
\]
where all other blocks of \(\mathcal N\) vanish. Indeed,
\(P_{s_b,s_c}\circ P_{s_c,s_a}=P_{s_b,s_a}\) for \(s_b\le s_c\le s_a\),
and the intermediate changes of coordinates cancel by the chain rule.
The product thus reduces to a single differential, which
Lemma~\ref{lem:ray} bounds by \(R^C\). Even after summing over the
blocks we have a bound of \(R^C\) on the inverse, so the implicit
differentiation lemma applies. Since we use the identity only at zero
displacement, we need no common chart radius for the family of
displaced points.
\end{proof}
\section{Continuous tilting and the wave expansion}\label{sec:continuous}

On \(L^2(dv_{g'})\) with the half-density identification and the
free group \(U\) of Section~\ref{sec:initial}, define the tilted evolution by
\[
 V_\zeta(t)=\exp\!\left[t\left(-\frac{i(H_{g'}-1)}{2h}
                                      +\zeta\theta A_h(a)\right)\right]. \tag{18}\label{eq:18}
\]
For fixed \(t\ge0\) the bounded perturbation series about \(U\) is
entire in \(\zeta\). For the real tests of \eqref{eq:8a} with
\(M_j\le R\), Section~\ref{sec:tests} gives \(\|A_h(a)\|\le C\) with
calculus errors \(O(hR^C)\). Differentiating the squared norm of a
solution gives
\[
 \|V_\zeta(t)\|\le \exp(C|\operatorname{Re}\zeta|\theta t),
 \qquad V_{iy}(t)\ \text{unitary}. \tag{19}\label{eq:19}
\]
Here we have used the self-adjointness of both \(H_{g'}\) and
\(A_h(a)\).

The initial operator determines the phase of each term on the
cover. For \(t_0\le t\le\tau\) we factor out the leading amplitude
\(C_\zeta=W e^{\zeta B}\) and seek a solution of the form
\[
 e^{i\phi/h} C_\zeta\sum_{\ell=0}^m h^\ell f_\ell,\qquad
 f_0=\chi((\rho-1)/w).
\]
We impose zero initial data on \(f_\ell\) for \(\ell\ge1\) at \(t_0\).
We write \(\mathcal A_i\) for the coefficient of \(h^i\) in the action
of \(e^{-i\phi/h} A_h(a)e^{i\phi/h}\) on a local amplitude. In
particular \(\mathcal A_0=a(x,d\phi)\) acts by multiplication. For
\(i\ge1\) the transport operators and the equations for the successive
coefficients are
\[
\begin{aligned}
 \mathcal S_i F &=
 C_\zeta^{-1}\left(\one_{i=1}\tfrac{\ii}{2}\Delta_{g'}(C_\zeta F)
               +\zeta\theta \mathcal A_i(C_\zeta F)\right),\\
 \mathcal D f_\ell&=\sum_{i=1}^{\ell}\mathcal S_i f_{\ell-i},
          \qquad 1\le\ell\le m .
\end{aligned} \tag{20}\label{eq:20}
\]
Here \(\ii=\sqrt{-1}\). To verify the equations, we first use the
eikonal equation to obtain
\[
 e^{-\ii\phi/h}\left(\partial_t+\frac{\ii(H_{g'}-1)}{2h}\right)
             e^{\ii\phi/h}F
   =\mathcal D F+\tfrac12(\operatorname{div}Z)F
                    -\tfrac{\ii h}{2}\Delta_{g'} F .
\]
By the two transport identities of Section~\ref{sec:polar} the derivative
of \(C_\zeta\) along the ray cancels the divergence and the leading
observable term. Equating powers of \(h\) gives \eqref{eq:20}. Since the
speed is constant along the ray and the operators in the recursion are
differential, all terms are supported on \(|\rho-1|\le w\) and extend
smoothly by zero.

Omitting \(h^{-d/2}\) gives the final kernel
\[
 K_m(\lambda,\zeta;x,z)=
 \sum_\gamma e^{i\lambda\phi(\tau,\gamma x)}
       C_\zeta(\tau,\gamma x)\sum_{\ell=0}^m\lambda^{-\ell}
                   f_\ell(\tau,\gamma x,\zeta). \tag{21}\label{eq:21}
\]
\begin{proposition}[Transport and remainder]\label{prop:wave}
In the first bound below take \(|\zeta|\le3R\), \(0\le\ell\le m\)
and any mixed derivatives of order \(s\le q+2m+2d+10\) in the spatial
endpoint and one affine metric parameter as in Section~\ref{sec:vertices}.
It holds for \(t_0\le t\le\tau\). In the second bound take \(\zeta=1+iy\)
with \(|y|\le R\) and use input measure \(dv_{g'}\). At both scales
\[
\begin{aligned}
 |\partial^s f_\ell|&\le R^{C(\ell+s+1)} L^{2\ell+s},\\
 \|V_\zeta(R)T_h-h^{-d/2}K_m\|
   &\le h^{-d/2}e^{CR} R^{C(m+1)}(hL^2)^{m+1}.
\end{aligned} \tag{22}\label{eq:22}
\]
The remainder is \(\le e^{-cjR}\) in \eqref{eq:4a}. On the full
logarithmic grid it is \(\le e^{-C_*j^{1+\nu}}\) for any fixed \(C_*>0\)
once \(A_1\) is sufficiently large. The coefficient estimate holds for
every fixed \(A_1,A_2\).
\end{proposition}

We retain the actual order \(\ell\) throughout the proof. Using
\(m\) even for \(f_0\) would introduce \(R^{Cm}\) in the leading term.

\subsection{A local Taylor calculation}\label{sec:local}
Write \(x+hu\) for the input and put
\(k_a(x,u)=(2\pi)^{-d}\int e^{-iu\cdot\xi}a(x,\xi)\,d\xi\).
After removal of the output phase the local action on \(F\)
is the integral in \(du\) of
\[
 k_a(x+h u/2,u)\,c(x,x+h u)\,F(x+h u)
 \exp\!\left(i\int_0^1 d\phi(x+s h u)\cdot u\,ds\right). \tag{23}\label{eq:23}
\]
Writing \(dv_{g'}=\mathfrak d(x)\,dx\) in chart \(i\), we have
\[
 c(x,x')=\kappa_i(x,x')\chi_i(x)\chi_i(x')
                 \big(\mathfrak d(x')/\mathfrak d(x)\big)^{1/2}.
\]
Lift the input separately in each output chart. For long chords
use the original phase difference in the kernel, even if the chord
passes through the pole. For short chords meeting the active band
the chart margins and \(t\ge t_0\) allow the displayed gradient formula.
Expand at zero in the displacement parameter \(h\), holding \(F\)
fixed. Fourier inversion and \(\sum\chi_i^2=1\) give exactly
\(\mathcal A_0\) after summation. The coefficient \(\mathcal A_i\)
is differential of order at most \(i\) in the input.

For the orders \(a_1,a_2\) used below,
\[
 \int(1+|u|)^{a_1}\sup_x|\partial_x^{a_2} k_a(x,u)|\,du
                 \le R^{C(a_1+a_2+1)} .
\]
Indeed, integration by parts to order \(a_1+d+2\) on the compact
momentum support gives this bound by \eqref{eq:8a} and analyticity of
the changes of coordinates on compact overlaps. The bound persists
under a fixed number of additional derivatives. In \eqref{eq:23} each
displacement derivative introduces a factor of \(u\) and possibly a
second factor of \(u\) from the phase exponential. A mixed derivative
of order \(s\) in \(x,v\) adds at most \(s\) such factors. The phase
gradients satisfy \eqref{eq:14}, the density factors satisfy the weaker
bound \(L^k R^{C(k+1)}\) at order \(k\), and the phase exponential has
modulus one for real arguments.

In each chart \(\mathcal S_i\) is a sum of terms
\(a_{i,\sigma}\partial^\sigma F\) with \(|\sigma|\le2i\), where \(\sigma\)
is a spatial multi-index. We claim that
\[
 |\partial^s a_{i,\sigma}|\le
                 R^{C(i+s)} L^{2i-|\sigma|+s}. \tag{24}\label{eq:24}
\]
In the observable term, \(|\sigma|\) of the \(i\) derivatives fall on the
input, leaving at most \(i-|\sigma|\) for the other factors. For the input
\(C_\zeta F\) we divide by \(C_\zeta\) at the point where the coefficient
is evaluated. When \(l>0\) the quotients \(C_\zeta^{-1}\partial^l C_\zeta\)
are sums of products of positive-order derivatives of \(\log W+\zeta B\).
Each product has total order \(l\), and the sum of the coefficients is
bounded by \((Cl)^{Cl}\). For \(l=0\) the quotient is one. Thus by
\eqref{eq:16} we may distribute \(s\) further derivatives at a total cost
at most \(L^{l+s}R^{C(l+s+1)}\). In particular no exponential factor
remains.

For \(\Delta_{g'}\) the second-order coefficients use only the
inverse metric and the first-order ones use one metric derivative.
By \eqref{eq:10} their order-\(s\) costs are bounded by
\(R^{C(s+1)}L^s\). In differentiating \(C_\zeta F\) at most
\(2-|\sigma|\) derivatives remain on \(C_\zeta\), proving
\eqref{eq:24} also for this term with \(i=1\). Fixed partitions,
factorials and multi-index counts fit in \(R^{C(i+s)}\).
\subsection{Derivatives of the iterated transports}\label{sec:iteration}

We keep track of the derivatives by introducing the displacements before
applying the product rule. Iterating the integral form of \eqref{eq:20}
along the ray gives for each ordered decomposition \(i_1+\cdots+i_k=\ell\),
\(i_a\ge1\), an integral over \(t\ge s_1\ge\cdots\ge s_k\ge t_0\). For a
choice of chart and multi-index \(\sigma_a\) in \eqref{eq:24} at each
insertion, the integrand is
\[
 \left.
 \left(\prod_{a=1}^k\partial_{u_a}^{\sigma_a}\right)
 \left[\left(\prod_{a=1}^k a_{i_a,\sigma_a}(s_a,X_a)\right)
                f_0(s_k,X_k+u_k)\right]\right|_{u=0}, \tag{25}\label{eq:25}
\]
where \(X_a\) is given by \eqref{eq:17}. For example, with two insertions
the expression before differentiation is
\[
  a_{i_1,\sigma_1}(s_1,X_1)\,
  a_{i_2,\sigma_2}(s_2,P_{s_2,s_1}(X_1+u_1))\,
  f_0(s_2,P_{s_2,s_1}(X_1+u_1)+u_2).
\]
Thus the \(u_1\)-derivatives act on the second coefficient and
its input, while the \(u_2\)-derivatives act only on the input.
In general we express each spatial derivative of the remaining
input by differentiating its value at a displaced point. Since
\(X_a\) depends only on earlier displacements, each derivative
acts on all factors to its right and leaves its own coefficient
unchanged.

The local terms extend by zero with a margin at the chart boundary.
Each undisplaced point belongs to at most one lift of each base
chart, and all jets vanish outside the support. Hence at fixed
times only boundedly many charts contribute at each insertion. The
time simplices are independent of the spatial and metric variables.
For fixed \(j\) the sums of the integrands over charts are smooth
on these compact simplices, so we may differentiate under the
integral.

By Lemma~\ref{lem:displacements}, \eqref{eq:24} and the composition
rule, a derivative of order \(h_a\) of the \(a\)-th coefficient in
\eqref{eq:25} is bounded by \(R^{C(i_a+h_a)} L^{2i_a-|\sigma_a|+h_a}\).
For \(f_0\) the bound is \(R^{C(h_0+1)} L^{h_0}\), including the
derivatives of the cutoff of width \(w\). After \(s\) external
differentiations we have \(\sum_{a=0}^k h_a=s+\sum_{a=1}^k|\sigma_a|\).
The displacement derivatives thus restore precisely the orders
subtracted from the coefficient bounds. The exponent of \(L\) is
consequently at most
\[
 \sum_{a=1}^k(2i_a-|\sigma_a|)+\sum_{a=0}^k h_a
       = 2\ell+s .
\]
The product rule gives at most \((k+1)^{s+2\ell}\) terms. There are at
most \(2^\ell\) ordered decompositions and at most \(R^{C\ell}\) choices
of charts and derivatives, and the simplex has volume at most \(R^k\).
When \(\ell=0\) we use the bound on \(f_0\) directly. Even for the
largest external order in Proposition~\ref{prop:wave} we distribute at
most \(q+4m+2d+10\) derivatives among the factors. The local Taylor
calculation requires at most \(O_d(m+1)\) additional derivatives. Thus a
single fixed \(K\) in Lemma~\ref{lem:implicit} suffices for the first
bound in \eqref{eq:22}.

\subsection{From the formal expansion to an operator estimate}\label{sec:residual}

We estimate the residual for each lift before summing over the cover.
For the term \(h^\ell C_\zeta f_\ell\) we expand \eqref{eq:23} through
degree \(m-\ell\), leaving a remainder of order \(k=m-\ell+1\). Since
\(t\ge t_0\), a chord meeting the support stays in a slightly wider
speed band away from the pole provided its length is below a fixed small
radius. A chord missing the support contributes zero. At intermediate
points of the chord we have \(W\le1,\ |\exp(\zeta B)|\le e^{C\theta R}\)
on the right boundary of the strip. The Fourier moment estimate of
Section~\ref{sec:local} and the transport bound of
Section~\ref{sec:iteration} therefore bound the remainder, including
\(h^\ell\), by
\[
      h^{m+1} R^{C(m+1)} L^{2\ell+k} e^{C\theta R}.
\]
For \(|hu|\) at least as large as the fixed radius \(a_*>0\) we
estimate the original integral separately from the tails of the Taylor
coefficients. At degree \(i\le m-\ell\) we use
\[
   \one_{|hu|\ge a_*} h^{\ell+i}
     \le h^{m+1}(|u|/a_*)^{m+1-\ell-i}.
\]
For the original integral we take \(i=0\). The same bound follows
even if only the input point lies in the support. Here we use only
the modulus of the input phase, so no differentiation along a chord
through the pole is needed. All Fourier moments in this argument have
order \(O_d(m+1)\).

Since \(2\ell+k\le2m+2\), we lose at most \(L^{2m+2}\). Up to a constant
and the phase, the remaining free term is \(h^{m+1}\Delta(C_\zeta f_m)\)
and satisfies the same bound with \(L^{2m+2}\). These are errors for the
time generator in \eqref{eq:18}, in which the division by \(h\) has
already been made.

At each time the contributing input lifts are at distance \(\le CR\)
even after allowing for the chart diameter, so their number is
\(\le e^{CR}\). In \eqref{eq:23} we lift the input locally in each
output chart. Restoring \(h^{-d/2}\), we bound the operator norm of the
residual by the \(L^2\) norm of its kernel on the compact product of
endpoint spaces. For the periodized ansatz \(\mathcal K(t)\) with the
factor \(h^{-d/2}\) included and the generator \(\mathcal G_\zeta\) of
\eqref{eq:18} we have \(\mathcal K(t_0)=T_h\) and
\[
 \sup_{t_0\le t\le\tau}
 \|(\partial_t-\mathcal G_\zeta)\mathcal K(t)\|
 \le h^{-d/2}e^{CR}R^{C(m+1)}(hL^2)^{m+1}.
\]
For each fixed \(j\) the finite sums are locally smooth in space and
time. By \eqref{eq:19} the use of Duhamel's formula costs at most a
factor \(R e^{C\theta R}\), which we absorb by increasing \(C\). The
logarithm at the smooth scale is at most
\[
 \tfrac d2(j+1)+CR+C(m+1)\sqrt j-\tfrac34j(m+1)
                  \le -cjR .
\]
At logarithmic times it is bounded by
\[
 \tfrac d2(j+1)+C_0(1+R)+C(m+1)\log R
          -(1-2\delta)(m+1)j+O(m+1).
\]
Here \(C_0\) comes from lift counts and evolution at bounded real tilt,
independently of the orders. The last term allows dyadic rounding.
Since \(R\le j^{1+\nu}\) and \((m+1)\log R=o(j)\), choosing
\[
 m=\lceil A_1j^\nu\rceil,\qquad (1-2\delta)A_1>C_0+2
 \tag{25a}\label{eq:25a}
\]
gives an error \(\le e^{-R}\). Increasing \(A_1\) gives the prescribed
\(C_*\), even for \(1-2\delta=0.002\).
This proves Proposition~\ref{prop:wave}.\hfill\(\square\)

\subsection{Derivatives of the final amplitudes}\label{sec:amplitudes}

For \(|y|\le R\) set \(\phi_\gamma=\phi(\tau,\gamma x)\).
Write each term of \(\mathscr P K_m(\lambda,1+iy)\) as
\(e^{i\lambda\phi_\gamma}A_\gamma^{\mathscr P}\), where
\(\mathscr P\in\{1,\partial_\lambda,\partial_y,\partial_\lambda\partial_y\}\).
For \(0\le s\le q\) we have
\[
 |\partial_v^s A_\gamma^{\mathscr P}|
 \le R^{C(s+1)} L^s W_\gamma e^{B_\gamma}
                      \one_{|\rho-1|\le w}. \tag{26}\label{eq:26}
\]
On a fixed frequency interval \(\lambda\) occurs in \eqref{eq:21}
only in the exponential and in \(\lambda^{-\ell}\). Differentiation
multiplies these factors by \(i\phi\) and \(-\ell/\lambda\),
respectively. By \eqref{eq:14}, \eqref{eq:16}, \eqref{eq:22} and the
product rule, the resulting sum has a geometric majorant with ratio
\(R^C hL^2=o(1)\). Indeed, each term of order \(h^\ell\) carries an
extra factor \((R^C hL^2)^\ell\) relative to the right hand side of
\eqref{eq:26}.

To estimate \(\partial_y\) we use the fact that, after removal of the
phase, the coefficients are entire in \(\zeta\). The same bound holds on
the circle of radius \(1/R\) about \(1+iy\) since \(|B|/R\le C\theta\).
Cauchy's estimate thus costs a factor \(R\) and no further power of
\(L\). These estimates hold pointwise throughout the real interval of
the metric parameter.
In particular the prefactor \(R^{C(s+1)}\) is \(e^{o(j)}\) for
\(s\le q=\lceil A_2j^\nu\rceil\) on the logarithmic grid, also for
the mixed derivative and at \(s=0\).

\section{Local variations and pairs of rays}\label{sec:pairs}

\subsection{The probe and the trace graph}\label{sec:probe}
At logarithmic times put \(r_j=e^{-j^{1/3}}\), \(\eta_j=e^{-j^{2/3}}\).
At the smooth time take \(r_j,\eta_j\) from \eqref{eq:4a}.
Choose an \(r_j/4\)-net for \(g_*\) of at most \(Cr_j^{-d}\) centers.
Take smooth \(0\le\psi_{ji}\le1\) equal to one on the corresponding
\(r_j\)-balls, zero outside the \(2r_j\)-balls, with derivatives
bounded by \(C_k r_j^{-k}\) at each fixed order. With independent
\(\omega_{ji}\) of density \(\varpi\) extended by zero, set
\[
 \varpi(v)=c_0 e^{-1/(1-v^2)}\quad (|v|<1),\qquad
 F=\sum_{j\ge j_0}\eta_j\sum_i\omega_{ji}\psi_{ji}g_* . \tag{27}\label{eq:27}
\]
The density is normalized by \(c_0\) and \(j_0\) is fixed and large.
At logarithmic times any Gevrey-2 probability density compactly supported
in \((-1,1)\) also suffices, by \eqref{eq:29a} below.
The \(C^k\) norm of a row is bounded by \(C_k\eta_j r_j^{-d-k}\),
summable for every fixed \(k\) in either regime. Hence the closed
product cube has compact image in \(C^\infty\). The two laws use
different radii and sizes and are independent of the translate.

Fix a center and scale \(c>0\), and write \(g=g_0+cF\), allowing an
additional independent translation at the endpoint. Condition on
that translation and all rows except \(j\). Denote expectation in the
remaining row by \(\E_j\). We work on cubes lying entirely in a fixed
compact family of negative metrics in the topology at hand.
The graph metric \(g^\circ\) is obtained by setting row \(j\) to zero.
The metric of propagation is \(g'=P_\epsilon g\).

For fixed endpoints take the graph of lifts of \(g^\circ\)-lengths
in \([\tau/4,4\tau]\). Neighbors have projected traces at Hausdorff
distance at most \(10r_j\) in \(g_*\), irrespective of orientation
and order of visits. By uniform length comparison this list contains
all active lifts for large \(j\) on the entire cube.

\begin{lemma}[Signed tangent match]\label{chords}
For either time scale each tangent of a neighboring ray \(D\)
matches a signed tangent of \(A\) to within \(C(1+R)r_j\), allowing
a bounded continuation at either end of \(A\).
\end{lemma}
\begin{proof}
Divide \(A\) into \(n=O(1+R)\) pieces of length at most \(l_0\),
fixed well below the injectivity radius. From a given point of \(D\)
sample \(n+1\) equally spaced times on a unit-speed interval of
length \(l_0\), going backwards if necessary. Match each sample to a
point within \(10r_j\) on \(A\). Two matches lie on the same piece.
The sample spacing is at least \(c_0/(1+R)\), so \(Rr_j=o(1)\)
makes both corresponding chords at least \(c/(1+R)\) long.

Both short chords are minimizing. Comparing their vectors
by the inverse exponential map in this neighborhood and
normalizing gives an error at most \(C(1+R)r_j\) in the
unit directions, allowing either orientation on \(A\). We
flow back for a bounded time to the given point on \(D\),
extending the comparison geodesic if necessary. This gives
a match within \(C(1+R)r_j\) to a signed tangent of \(A\) at
a parameter in \([-l_0,\operatorname{length}(A)+l_0]\).
\end{proof}

\subsection{Separation on a whole cube}\label{sec:pair}

\begin{lemma}[Separation of phases]\label{separation}
Suppose that all reference rays move by \(o(r_j)\) in position at
equal fractions of their length on passage to \(g'\), uniformly on
the cube. For each nonneighbor pair a coordinate \(v=\omega_{ji}\)
chosen from the reference traces alone gives, throughout the cube,
the following bounds for the final phase difference \(\Phi\).
\[
 |\partial_v\Phi|\ge c_3\eta_j r_j,\qquad
 |\partial_v^{1+b}\Phi|\le R^{C(1+b)}L^{b}\quad (1\le b\le q). \tag{28}\label{eq:28}
\]
\end{lemma}
\begin{proof}
One reference trace contains a point more than \(10r_j\) from the other.
Use the first net center within \(r_j/4\) of either trace and more
than \(9r_j\) from the other. Such a center exists by the mesh, and
this rule is Borel by continuity of the compact traces. With the
row varied, one smoothed ray still traverses at least \(c_2r_j\)
arclength in the inner ball and the other misses the outer ball.
The length bound uses uniform speed comparison and a one-sided
interval if the point is near an end.

Indeed, for either lift \(A\), with unit-speed parametrization \(c_A\)
in the smoothed metric and length \(r_A\), Lemma~\ref{variation} gives
\[
 \partial_v\phi_A
   =\frac{c\eta_j\rho_A}{2}\int_0^{r_A}
        P_\epsilon(\psi_{ji}g_*)_{c_A(s)}
            (\dot c_A(s),\dot c_A(s))\,ds .
\]
By the first-order convolution estimate,
\(\|P_\epsilon(\psi_{ji}g_*)-\psi_{ji}g_*\|_\infty\le C\epsilon r_j^{-1}\).
Integrated over the two rays the error is \(O(R\epsilon/r_j)=o(r_j)\),
since \(\log R+2\log(1/r_j)+\log\epsilon\to-\infty\) on both grids.
Before smoothing the direction is positive semidefinite and equals
\(g_*\) on the inner ball. Repeated visits can only increase this
contribution. The speeds stay in a fixed positive band by length
comparison. This proves the lower bound. The single directions are
bounded in every fixed seminorm before smoothing, so \eqref{eq:14}
applies throughout the cube and gives the upper bounds.
\end{proof}

\subsection{Integration by parts on the full parameter interval}\label{sec:full}

Fix the other coordinates and integrate a separated pair in the
square of \(\mathscr P K_m\) by parts \(q\) times over \([-1,1]\).
Up to unit factors the operation on the amplitudes times \(\varpi(v)\) is
\[
                   f\ \longmapsto\ \lambda^{-1}(f/\Phi')' .
\]
The denominator stays nonzero by \eqref{eq:28} and flatness eliminates
all boundary terms.

In each term of the expansion \(s\) derivatives fall on the two amplitudes
and \(k\) on the density. If the phase factors in the numerator have
orders \(1+b_i,\ b_i\ge1,\ 1\le i\le p_1\), then
\[
 s+k+\sum_i b_i=q,\qquad
 \text{denominator power}=q+p_1\le 2q . \tag{29}\label{eq:29}
\]
Division adds one denominator. A derivative on a reciprocal adds
another and creates \(\Phi''\), while a numerator derivative raises
one order. At step \(i\) there are \(O(i)\) factors and denominator
power at most \(2i\), giving absolute coefficient sum \(\le(Cq)^{Cq}\).

Take absolute values only now. The two factors
\(\exp[-1/(2(1\pm v))]\) of the unnormalized density on \((-1,1)\)
are rescalings of the flat function in Section~\ref{sec:tests}.
By the product rule and support in \([-1,1]\),
\[
       \|\varpi^{(k)}\|_{L^1}\le C^{k+1}(k!)^2 .
       \tag{29a}\label{eq:29a}
\]
All other densities have integral one. By \eqref{eq:26} and
\eqref{eq:28} the smoothing loss is \(L^{s+\sum b_i}=L^{q-k}\)
at most, and \(\sum(1+b_i)\le2q\). The density and combinatorial
factors fit in \(R^{C(q+1)}\). Using \(W\le1,\ |B|\le C\theta R\)
and including the square of the lift count, we bound the sum of
absolute values of separated conditional integrals by
\[
 e^{CR}R^{C(q+1)}
       \big[H^{-1}L\,\eta_j^{-2}r_j^{-2}\big]^q . \tag{30}\label{eq:30}
\]
The exponential constant here is independent of \(q,m\).

On the logarithmic grid the single-pair bound before counting lifts
is \(e^{o(j)+2\theta R\|a\|_\infty}\lambda^{-q}L^q
(c_3\eta_j r_j)^{-2q}\), taking \(c_3\le1\). Indeed
\(q(\log R+j^{2/3}+j^{1/3})=o(j)\).
Since \((1-\delta)qj\ge (1-\delta)A_2 j^{1+\nu}\), we can make
\eqref{eq:30} at most \(e^{-C_*j^{1+\nu}}\) for any fixed \(C_*\)
by choosing \(A_2\) large, even when \(\theta=1\).

With \eqref{eq:4a} the bracket in \eqref{eq:30} has logarithm
\(-7j/8+2j^{5/6}+2j^{2/3}\). Even doubling the last term gives
the following upper bound for the logarithm of the full expression.
\[
 CR+C(q+1)\sqrt j+q[-7j/8+2j^{5/6}+4j^{2/3}]\le -c jR . \tag{30a}\label{eq:30a}
\]
Here \(q=\lceil R\rceil\) and each positive term divided by \(q\)
is \(o(j)\). Neither estimate requires cancellation between pairs.

\section{From a normalized kernel estimate to prevalence}\label{sec:prevalence}

Let \(K=K_m(\lambda,1+iy)\) at \(g'\), without \(h^{-d/2}\), on
\(\mathcal Q=[H,eH]\times[-R,R]\). Use the norm \(\|\cdot\|_{\aux}\)
in \(L^2(M^2,dv_{g_*}\otimes dv_{g_*})\). At fixed endpoints
\[
 |\mathscr P K|^2=\sum_{\gamma,\gamma'}
 e^{i\lambda(\phi_\gamma-\phi_{\gamma'})}
 A_\gamma^{\mathscr P}\overline{A_{\gamma'}^{\mathscr P}} .
\]
On a localized cube the sum is locally finite with a uniform bound
on its length. We can integrate in the row before the endpoints.
The graph at \(g^\circ\) fixes the decomposition into neighbors and
separated pairs. To normalize the expectation, choose a second
row-independent metric \(g^{\mathrm{mom}}\) and put
\[
 D_{p,c}(g)=(I_c^{(p)}(g))^{2/p},\qquad J_0=D_{p,3/2}(g^{\mathrm{mom}}).
\]
For logarithmic times take \((p,\kappa)=(2,3)\), for the smooth
time \((p,\kappa)=(4,4)\). The lower bounds in \eqref{eq:7}
and \eqref{eq:7a} give \(J_0\ge e^{-C(1+R)}\) on the compact
families below. No upper pressure bound is needed here.

For each fixed translate and positive scale, exhaust the negatively
curved part of the compact image of all draws by its intersections
with the closed sets at \(C^2\)-distance at least \(1/l\) from the
complement of the negative locus in \(C^2\), \(l=1,2,\ldots\).
For a fixed member of this exhaustion let \(H_j\) mean that the
entire row cube lies in it. This event is measurable by compactness
and continuity and is independent of row \(j\).

\begin{lemma}[Normalized kernel estimate]\label{normalized}
On each such localization suppose that, uniformly over the tests
and times of a row in a fixed box and throughout \(\mathcal Q\),
\[
 \E\left[\one_{H_j}\|\mathscr P K\|_{\aux}^2/J_0\right]\le e^{o(j)}
        \qquad(\mathscr P=1,\partial_\lambda,\partial_y,
                          \partial_\lambda\partial_y).
 \tag{31}\label{eq:31}
\]
This is a full expectation, with quotient zero off \(H_j\).
Suppose \(J_0\le C D_{p,2}(g)\) on \(H_j\cap G_j\) and
\(\sum_j\Prob(H_j\cap G_j^c)<\infty\) for events common to the row
lists. Then the metrics where
\[
 \sup_{\mathcal Q}\|K\|_{\aux}^2\le e^{\kappa j}D_{p,2}(g)
        \tag{32}\label{eq:32}
\]
fails infinitely often in the sense below form a Borel set of
probability zero. The estimates are required for each fixed dyadic
\(t_0\) and each fixed truncation constant \(A_1\) on the short grid,
and for \(m=\lceil R\rceil\) on the smooth grid.
\end{lemma}

\begin{proof}
Let \(\mathcal M_j(Q)\) be the unsigned modes of \eqref{eq:8a}
in a box \(Q\). Let \(\mathcal D_j\) consist of all pairs
\((R,\theta)\) of Section~\ref{sec:parameters} in the regime in
question, including both choices at the longest logarithmic time.
For each list entry write \(\mathcal B_j\) for the set of metrics
\(g\in\mathcal G\) with \(P_\epsilon g\in\mathcal G\) failing
\eqref{eq:32} for that entry. Define
\[
 E_{\mathrm{ker}}=\bigcup_{Q,t_0,A_1}\limsup_{j\to\infty}
 \ \bigcup_{\substack{f\in\mathcal M_j(Q),\ \sigma=\pm1\\
                        (R,\theta)\in\mathcal D_j}}
       \mathcal B_j(Q,t_0,A_1;\sigma f,R,\theta).
\]
Omit \(A_1\) in the smooth case. The inner union lets both mode and
time vary with \(j\). The number \(q\) never enters this event.
The outer union is countable and the definition uses only \(g\).
Smoothing preserves negativity eventually for every such metric.

For each \(j\), locally only finitely many lifts occur per endpoint
patch pair. Distances, transports and their integrals are continuous
in the smoothed metric. Take the rectangle supremum over a countable
dense set. For \(g\) itself, distance and Jacobi data away from the
pole vary continuously in \(C^2\) at finite times. The band boundaries
have volume zero by polar coordinates, so dominated convergence gives
continuity of the moment. Thus \(E_{\mathrm{ker}}\) is Borel even in
the full H\"older spaces, without a separability assumption.

On a unit interval \(J\), \(\|f(x)\|\le\|f(s)\|+\int_J\|f'\|\)
for all \(s,x\in J\). Square, apply Cauchy--Schwarz and integrate
in \(s\). Since each point of any interval \(I\) of length at least
one lies in such a \(J\subset I\),
\[
  \sup_I\|f\|^2\le 2\int_I(\|f\|^2+\|f'\|^2)
\]
for every \(C^1\) Hilbert-valued \(f\). Applying this on both axes gives
\[
 \E\left[\one_{H_j}\sup_{\mathcal Q}\|K\|_{\aux}^2/J_0\right]
 \le 4\sum_{\mathscr P}\int_{\mathcal Q}
    \E[\one_{H_j}\|\mathscr P K\|_{\aux}^2/J_0]\,d\lambda\,dy
 \le e^{j+o(j)}
\]
by \eqref{eq:31}, since \(J_0\) is constant on the rectangle and
\(|\mathcal Q|=O(HR)\). A failure on \(H_j\cap G_j\) forces the
normalized supremum above \(C^{-1}e^{\kappa j}\). Markov's inequality
bounds its probability by \(e^{-(\kappa-1)j+o(j)}\).
There are \(O(M_j^{2d})\) modes in the box and at most polynomially
many times. The same bound holds for their union. Add
\(\Prob(H_j\cap G_j^c)\) once. When \(G_j\) is certain and the
hypothesis holds conditionally on the other rows, the rectangle and
Markov bounds hold conditionally too. In particular \(R^C\) in place
of \(e^{o(j)}\) in the smooth case gives \(e^{-3j}R^{C'}\) after
the union.

For every realization in \(\mathcal G\), some \(l\) works for
the whole row cube for all sufficiently large \(j\), since
the row diameters tend uniformly to zero. Borel--Cantelli
and countability now give \(\Prob(g\in E_{\mathrm{ker}})=0\), without
any independence assumption on the failure events. The null
event may depend on the fixed translate and scale.
\end{proof}

\section{From strip interpolation to individual states}\label{sec:strip}
Fix a metric outside \(E_{\mathrm{ker}}\) for which the corresponding
upper bound in \eqref{eq:7} or \eqref{eq:7a} holds. In a fixed box
choose a sufficiently small dyadic \(t_0\) for the initial operator.
For logarithmic times choose \(A_1\) large in \eqref{eq:25a} and use
only \(R/j\ge K_g\), with \(K_g\) large enough for both tilts to be
in the fixed flow's pressure neighborhood. This restriction follows
the probability estimate on the full grid. For smooth long times
\(\theta\to0\). By volume comparison, \eqref{eq:32} and \eqref{eq:22}
give, uniformly in frequency,
\[
 \sup_{|y|\le R}\|V_{1+iy}(R)T_h\|
                  \le \exp(\theta R m_g(a)+C_g j). \tag{33}\label{eq:33}
\]
Indeed, the Hilbert--Schmidt bound for the finite expansion is
\(C h^{-d/2}e^{\kappa j/2} I_2^{(p)}(g)^{1/p}\). The mean contributes
exactly \(\theta Rm_g(a)\) to its logarithm. The other terms are bounded
above by \(C_g(j+\theta^2 R+\theta Rw+\log(2+R))=O_g(j)\).
Even for a negative mean, take \(C_*\) larger than the common test
bound plus one for the logarithmic remainder. At the smooth time
\(e^{-cjR}\) suffices.

Now choose a state. Take a unit \(v_h=T_h\psi_h\) from \eqref{eq:13}
or \eqref{eq:13a}, using the corrected state of \eqref{eq:51} as target
in \eqref{eq:13} at two derivatives. In each case
\(\log^+\|\psi_h\|=O(j)\). With the inner product linear in its
first argument, the entire function
\[
 \mathcal F(\zeta)=
 \exp(\zeta^2-\zeta\theta R m_g(a))
           \langle U(-R)V_\zeta(R)v_h,v_h\rangle
\]
satisfies \(\mathcal F(0)=1\). On the imaginary axis unitarity
bounds its modulus by \(e^{-y^2}\). On the line of real part one,
the logarithm of the modulus is at most \(C_g j\) for \(|y|\le R\)
by \eqref{eq:33} and the input bound. For larger \(|y|\) the
same logarithm is \(\le 1-y^2+C\theta R<0\) throughout the strip
by \eqref{eq:19}. Hadamard's three-lines theorem therefore gives
\(|\mathcal F(x)|\le e^{C_g j x}\) for \(0\le x\le1\).

Both sides equal one at zero. The right derivative of the modulus
there is \(\operatorname{Re}\mathcal F'(0)\). By Duhamel's identity
\[
 \left.\frac{d}{d\zeta} U(-R)V_\zeta(R)\right|_{\zeta=0}
     =\theta\int_0^R U(-s)A_h(a)U(s)\,ds ,
\]
we obtain
\[
 \frac{\operatorname{Re}\mathcal F'(0)}{\theta R}
  =\frac1R\int_0^R\langle A_h(a)U(s)v_h,U(s)v_h\rangle\,ds-m_g(a)
  \le C_g\frac{j}{\theta R}. \tag{34}\label{eq:34}
\]
Repeating the argument for \(-a\) with the same \(v_h\) gives the
corresponding lower bound. If \(u_*\) is the unit target used for
the initial operator, Section~\ref{sec:initial} gives
\[
 \sup_{0\le s\le R}\|U(s)v_h-u\|\le
 \|v_h-u_*\|+\|u_*-u\|+\frac R{2h}\|(H_{g'}-1)u_*\|.
\]
For \(u_*=u\) use \eqref{eq:11} or \eqref{eq:13a}, and for
\(u_*=u'\) use \eqref{eq:51}. The resulting bounds are
\(C(e^{-c'j}+Rr_h/h)\) at logarithmic times for \(r_h\le h\)
and \(C(hR^C+RH^{-3}/h)\) for smooth eigenfunctions at the longer time.
Only the free unitary group acts on the errors. Since
\(\|A_h(a)\|\le C\), each matrix element changes by at most twice
this bound times the state error. Thus the signed estimates give
discrepancy at most \(C_g j/(\theta R)\) plus the stated errors,
uniformly in the list and in the unit vector.

\section{Logarithmic times and positive H\"older regularity}\label{sec:short}

Throughout this section use the full logarithmic grid. The following
count only needs a compact \(C^2\) reference family.

\begin{lemma}[Multiplicity of a projected trace]\label{traces}
The row-independent graph, including loops, has maximum degree
\[
 D_j\le \exp\{C(1+R/j^{1/3})\log(2+R)\}=\exp(o(j)). \tag{35}\label{eq:35}
\]
\end{lemma}

\begin{proof}
Fix a trace \(A\) and apply Lemma~\ref{chords} to \(D\sim A\).
In parallel frames the flow differential solves the first-order
Jacobi system with bounded coefficients, hence is \(O(e^{Ct})\)
by Gronwall's inequality. Since \(r_j=e^{-j^{1/3}}\), the two base
points stay within \(o(1)\) for the next \(c_1 j^{1/3}\) units of
arclength for sufficiently small fixed \(c_1>0\).

We divide \(D\) into blocks of this length. At the beginning of each
block we record the sign and the \(A\)-parameter rounded to a fixed
mesh \(\kappa\) much smaller than the injectivity radius. Rounding
shifts time on a unit-speed geodesic and so moves the comparison
point by at most \(\kappa\) throughout the block. We also record the
number of blocks and the last length rounded to the same mesh. Two
segments with the same record stay within \(3\kappa+o(1)\) of each
other after we extend the shorter one constantly to the length of
the longer one. The short joining geodesics give a homotopy relative
to the endpoints. Thus the two lifts starting at \(z\) have the same
endpoint. There are \(O(1+R)\) choices per block and polynomially many
choices of lengths, giving \eqref{eq:35} since \(1+\nu-1/3<1\).
\end{proof}

\paragraph{Positive H\"older exponent.}
For the law \eqref{eq:27} and \(g=g_0+cF\) in \(C^{2,\alpha}\),
\(0<\alpha\le1\), use \(g^{\mathrm{mom}}=g^\circ\) and \(G_j\) the
whole space in Lemma~\ref{normalized}. On \(H_j\) the original
metric and \(g'\) lie within
\[
 C\left(e^{-j^{2/3}+(d+2)j^{1/3}}+e^{-\alpha\delta j}\right)
 \tag{35a}\label{eq:35a}
\]
of \(g^\circ\) in \(C^2\). The smoothing estimate \eqref{eq:9}
and Lemmas~\ref{variation} and~\ref{stability} apply, since all
joining segments lie in \(\mathcal G\) for sufficiently large \(j\).
For reference lengths in \([\tau/4,4\tau]\), the displacements
are \(o(r_j^l)\) for every fixed \(l\), and the changes in
\(\log W_\gamma,B_\gamma\) are \(o(1)\), uniformly. In making these
comparisons we may enlarge the speed bands by a fixed factor at their
outer endpoints. All active rays lie in the reference range.

Thus Lemma~\ref{separation} and \eqref{eq:30} control the separated
pairs. For neighbors, \eqref{eq:26} at \(s=0\), \eqref{eq:35} and
\(2|ab|\le |a|^2+|b|^2\) reduce the bound to \(e^{o(j)}\) times a sum
of squared weights. The active band lies in the reference \(3w/2\)
band, and the squared weights change by \(e^{o(1)}\). Volume comparison
gives an integrated bound of \(e^{o(j)} I_{3/2}^{(2)}(g^\circ)\).
Passing from the reference band to the original \(2w\) band gives
\[
                  I_{3/2}^{(2)}(g^\circ)\le C I_2^{(2)}(g) \tag{35b}\label{eq:35b}
\]
on the whole cube. Taking \(C_*\) large enough to absorb the separated
sum by the lower bound in \eqref{eq:7}, we obtain
\[
  \E_j\|\mathscr P K_m(\lambda,1+iy)\|_{\aux}^2
                           \le e^{o(j)} I_{3/2}^{(2)}(g^\circ). \tag{35c}\label{eq:35c}
\]
Dividing by \(J_0\) and integrating over the other rows proves
\eqref{eq:31}. Hence Lemma~\ref{normalized} gives
\(\Prob(g_0+cF\in E_{\mathrm{ker}})=0\) for every fixed \(g_0,c\).
The exceptional set is common to all tests.

For \(C^k,\ k\ge3\) the continuous inclusion into \(C^{2,1}\)
on a compact manifold allows us to take the Borel preimage
of the set obtained for \(\alpha=1\). The same argument
applies in the smooth topology and, with the inclusion for the
corresponding exponent, in the little H\"older spaces.

The probe itself may have finite regularity. We may convolve
the compactly supported smooth law with any compactly supported
probability measure on the given ambient space. Conditioning on
the second summand absorbs it into the fixed translate and gives
the same null assertion. For instance, we may add a bounded random
scalar with a continuous density times a localized tensor with
component \(\chi_0(x)|x_1|^{k+1/2}\) in a chart, where \(\chi_0=1\)
near zero. Almost surely the resulting probe in \(C^k\) fails to
be \(C^{k+1}\). The regularity is exact only on the integer scale,
since the \(k\)-th derivatives in this example are \(1/2\)-H\"older.
The scale can be taken arbitrarily small in any prescribed
neighborhood of a fixed negatively curved metric, so the assertion
applies to nonsmooth metrics even at nonsmooth centers.

\section{Variable propagation times and quasimodes}\label{sec:times}
Outside the exceptional set of Section~\ref{sec:short}, Section~\ref{sec:strip} gives, for \(R/j\ge K_g\)
on the grid and \(r_h\le h\),
\[
 \left|\langle A_h(a)u,u\rangle-m_g(a)\right|
       \le C_{g,a}\left(\sqrt{j/R}+R r_h/h\right). \tag{36}\label{eq:36}
\]
Indeed \(j/(\theta R)=\sqrt{j/R}\) for the optimized tilt, with
asymptotic equality at the other longest-time choice. The constants
are uniform in each box. For a general symbol, sum the estimates
using Section~\ref{sec:tests} with \(M_j=j\), taking the largest of
the finitely many box thresholds. The tail \(O_{a,n}(j^{-n})\) in
operator norm and mean is negligible. This includes complex symbols.
Changes of standard smooth quantization preserving the principal
symbol cost \(O_a(h)\) on a compact shell. At the longest duration
we obtain \eqref{eq:2} and hence \eqref{eq:1}. If \(r_h>h\),
boundedness alone gives \eqref{eq:2} and \eqref{eq:36}.

We now assume \(\sigma_j=j r_h/h\to0\). In terms of
\(K=R/j\) the error bound in \eqref{eq:36} is proportional
to \(K^{-1/2}+K\sigma_j\). The two terms balance at
\(K=\sigma_j^{-2/3}\) when this choice is available. We therefore
take for \(R/j\) the largest multiple of \(1/j^2\) not exceeding
\(\min(j^\nu,\sigma_j^{-2/3})\), interpreting the second entry
as infinity at zero residual. The minimum tends to infinity,
so it eventually exceeds the fixed threshold. If \(K=j^\nu\)
is the smaller choice, then \(K\sigma_j\le j^{-\nu/2}\).
Otherwise both terms equal \(\sigma_j^{1/3}\) before rounding.
Rounding down changes \(K\) by at most \(j^{-2}\), a relative
error of \(o(1)\). We thus obtain the uniform estimate
\[
 E_h(a,u)\le C_{g,a}\big(j^{-1/20}+\sigma_j^{1/3}\big). \tag{37}\label{eq:37}
\]
Consequently every limiting measure for residual \(o(h/\log(1/h))\)
agrees with \(m_g\) on \(C_c^\infty(T^*M)\), which determines the
measure. The entropy formula gives \(h_{\mathrm{KS}}(m_g)=D_{m_g}\).

This argument also explains the role of connectedness. On a disjoint
union we use the product of the component laws and exclude the
finite union of the inverse images of their exceptional sets. Along
a subsequence the component masses converge. On each component of
positive limiting mass we can normalize the restriction and apply
the result there, since the normalization factors stay bounded.
Entropy is affine on the resulting invariant mixture. Since
eigenfunctions may be supported on a single component, there can
be no general QUE assertion with a fixed global mixture.

On the connected manifold of Theorem~\ref{main} we obtain a variance estimate
for each \(g\in\mathcal G\setminus E\). For any orthonormal eigenbasis we write
\(I_\Lambda=\{i:\Lambda\le\lambda_i\le 2\Lambda\}\), where \(\lambda_i^2\) are
the eigenvalues of \(-\Delta_g\). Squaring \eqref{eq:1} and averaging gives
\[
 \frac{1}{|I_\Lambda|}\sum_{i\in I_\Lambda}
 \left|\langle A_{1/\lambda_i}(a)u_i,u_i\rangle-m_g(a)\right|^2
             \le C_{g,a}(\log\Lambda)^{-1/10} \tag{38}\label{eq:38}
\]
for all sufficiently large \(\Lambda\) with
\(I_\Lambda\ne\varnothing\). In fact the same bound holds
for the average over any nonempty subset of the window.

\section{Short arcs at the \texorpdfstring{\(C^2\)}{C2} endpoint}\label{sec:arcs}

Direct transfer \eqref{eq:11} and propagation \eqref{eq:22} require
the respective small factors
\[
  \epsilon^{2+\alpha}/h\asymp h^{(2+\alpha)\delta-1},\qquad
  h/\epsilon^2\asymp h^{1-2\delta}.
\]
At \(\alpha=0\) the first condition forces \(\delta>1/2\) and the
second forces \(\delta<1/2\). On the classical side, continuity
of the curvature alone gives neither the power modulus used in
Section~\ref{sec:stability} nor the H\"older bound for the flow
derivative in Section~\ref{sec:geometry}.

We seek cancellation by independently perturbing the geodesic
transversely. Section~\ref{sec:threshold} shows why a fixed metric can fail
this auxiliary estimate.

We compare consecutive dyadic smoothings of the metric with the operators
of Section~\ref{sec:quantization}. For \(s=2^{-n}\) we put
\[
    \ell=s^{1/10},\qquad T_s=s^{1/20},\qquad \beta=1/100.
\]
We divide the longitudinal coordinate into cells of length \(\ell\). On
arcs of length \(T_s\) we seek a gain of \(s^\beta\) in the integral.
In fixed charts we associate to each component of the metric and each
spatial multi-index of order \(b=0,1,2\) the scalar function
\[
  f_s(g)=s^{b-2}\partial_x^b (P_{s/2}g-P_s g). \tag{39}\label{eq:39}
\]
We cover \(M\) by finitely many pairs of nested coordinate boxes. We
work on the inner boxes, leaving room in each chart first to enlarge
the box and then to insert the chart cutoffs. The cover may include
any fixed compact subcharts needed in the sequel.

\begin{proposition}[Short-arc averages]\label{arcs}
There is a compactly supported law of tensors
\(\mathcal T\) in \(C^3\) such that, for every fixed \(C^2\) tensor \(g_b\)
and \(c>0\), almost every realization with \(g=g_b+c\mathcal T\in\mathcal G\)
has the following property. At every sufficiently small dyadic
scale \(s\), every function in \eqref{eq:39} satisfies
\[
 \left|\int_I f_s(g)(x(t))\,dt\right|\le T_s s^\beta \tag{40}\label{eq:40}
\]
on every unit-speed \(g\)-geodesic segment in the indicated box,
for every subinterval \(I\) of length at most \(T_s\).
Intervals may occur anywhere on a longer arc. More precisely, let
\(K\) be a compact set of \(C^2\) backgrounds, and let \(K'\) be a
fixed compact subset of \(\mathcal G\) in the image of the draws
from \(K\). If \(\mathcal B_s\) denotes failure of \eqref{eq:40}
for at least one such test or arc, then
\[
 \sup_{g_b\in K}\Prob_{\mathcal T}\{g_b+c\mathcal T\in K'\cap\mathcal B_s\}
                \le C\exp(-c_0 s^{-1/50}). \tag{41}\label{eq:41}
\]
The constants may depend on \(K,K'\) and \(c\).
\end{proposition}
The perturbation of Section~\ref{sec:arcspatial} displaces the geodesic in all
transverse directions. Since the displacement persists in the next cell,
averaging over one cell bounds the conditional mean of the integral over
the next (Section~\ref{sec:preceding}). Summing over alternate cells controls
the fluctuations and completes the proof of Proposition~\ref{arcs} in
Section~\ref{sec:everyarc}.

\subsection{Spatial estimates and construction}\label{sec:arcspatial}

We first examine cancellation under spatial integration. On compact
subcharts and bounded sets in \(C^2\), the function \(f=f_s(g_b)\)
satisfies, for every test \(\psi\) compactly supported in the chart,
\[
 \|f\|_\infty+s\|\partial_x f\|_\infty\le C,\qquad
 \left|\int f\psi\,dx\right|\le
             Cs(\|\psi\|_1+\|\partial_x\psi\|_1). \tag{42}\label{eq:42}
\]
By approximation the second estimate extends to tests of bounded
variation, with total variation in place of the derivative norm. The
first estimate follows from the \(C^2\) Taylor bound, placing one further
derivative on the kernel if necessary. For \(b\ge1\), integration by
parts in \eqref{eq:39} reduces the second estimate to the supremum bound
of order \(b-1\).

For \(b=0\) there is no derivative to transfer, and we use the vanishing
second moments. For a localized component \(G\) in its smoothing chart
the remainder after the linear term in the Taylor expansion of
\(G(x-sz)\) is
\[
 s^2\int_0^1(1-t) z^T\partial^2G(x-tsz)z\,dt .
\]
In the integral against the kernel and the test function we translate
the test by \(tsz\). The second moment conditions allow us to subtract
the untranslated test. The \(L^1\) norm of the difference is at most
\(ts|z|\,\|\partial\psi\|_1\). Dividing by \(s^2\) and arguing similarly
at scale \(s/2\) gives \eqref{eq:42}, since chart changes and tensor
coefficients have bounded first derivatives. By Taylor's formula a
bounded \(C^3\) family contributes \(O(s)\) to \eqref{eq:39} uniformly,
even for \(b=2\).

To use \eqref{eq:42} for integrals along a curve we shall average
over transverse displacements of the curve. In each box we take each
signed coordinate \(x=x^1\) in turn as independent variable and write
\(y\in\mathbb R^{d-1}\) for the remaining coordinates. At scale \(s\)
we partition the \(x\)-axis into cells \(J_k=[k\ell,(k+1)\ell]\). We
fix a nonnegative smooth function \(b_0\) supported in \((0,1)\) with
positive integral. In each cell we add a symmetric tensor whose only
possibly nonzero components are
\[
 \mathcal T^{s,k}_{1a}=\mathcal T^{s,k}_{a1}
     =\ell^4\,\omega_{ka}\, b_0(x/\ell-k)\,\chi_0(x,y),
                       \qquad 2\le a\le d. \tag{43}\label{eq:43}
\]
Here \(\chi_0\) is supported in the larger chart and equals one on an
enlarged box. The vectors \(\omega_k\) are independent as the chart,
axis, scale and cell vary, with a common smooth density compactly
supported in \((-1,1)^{d-1}\). We obtain \(\mathcal T\) by summing \eqref{eq:43}
over these choices. The cells in any one row have disjoint interiors, so
the \(C^3\) norm of the row is at most \(C\ell\). The series therefore
converges in \(C^3\) uniformly on the compact product of cubes, and its
law has compact support.

\subsection{Conditional averaging over the preceding cell}\label{sec:preceding}

For a fixed chart, signed longitudinal coordinate and scale \(s\) we
write \(\mathcal T=\mathcal T_{\mathrm{other}}+\mathcal T_{\mathrm{row}}\), where
\(\mathcal T_{\mathrm{row}}\) consists of the cells of \eqref{eq:43} for this
choice. Conditioning on all other scales, charts and coordinate rows
fixes \(\widehat g_b=g_b+c\mathcal T_{\mathrm{other}}\) and leaves
\(g=\widehat g_b+c\mathcal T_{\mathrm{row}}\) to vary with the row. The resulting
backgrounds lie in a fixed compact subset of \(C^2\). Indeed, setting
any one row to zero leaves us in the compact product image, and \(g_b\)
ranges over a compact set.

The perturbation changes both the integrand and the geodesic, but its
effect on the integrand is small. By linearity of \eqref{eq:39} and
the uniform \(C^3\) bound above,
\[
              f_s(g)-f_s(g_b)=f_s(c\mathcal T)=O(s)
\]
uniformly in the chart, the component, \(b=0,1,2\) and the realizations
of both parts of the perturbation, for fixed \(c\). The same estimate
holds when we pass from \(g_b\) to \(\widehat g_b\). Thus we may
integrate \(f_s(g_b)\), which is independent of the whole row, along
the geodesic of \(g\). The error in the integral is at most \(CsT_s\),
hence \(o(T_s s^\beta)\).

In estimating the probability on \(K'\) we need only consider cubes of
row parameters whose images meet \(K'\). This condition depends on the
other rows alone. The images have \(C^2\) diameter \(O(\ell^2)\), so
for small \(s\) they lie in the common compact image at distance at
least \(\tfrac12\operatorname{dist}_{C^2}(K',\mathcal G^c)>0\) from
\(\mathcal G^c\). We may consequently average over each full cube.

To see why the off-diagonal entries in \eqref{eq:43} suffice, we
write a short unit-speed geodesic as a graph over a signed coordinate
\(x\). For the initial velocity \(v\) some index \(i\) satisfies
\(v^i(gv)_i\ge1/d\), since the sum is one. Orienting the axis so that
\(dx/dt>0\) gives a uniform positive lower bound for \(dx/dt\) and
bounds \(g_{11}+g_{1a}u^a\) away from zero, where \(u=dy/dx\) and
repeated transverse indices are summed. By the \(C^2\) bounds both
inequalities persist with a uniform margin on a fixed short interval.
We need only coordinate lengths at most \(C T_s\), so the slopes and
graph velocities remain in fixed bounded sets.

With \(x\) as the independent variable, the length Lagrangian
and the transverse momentum are
\[
       F(x,y,u)=(g_{11}+2g_{1a}u^a+g_{ab}u^a u^b)^{1/2},\qquad
       p=F_u.
\]
The restriction of the Hessian of the norm at \((1,u)\) to the
transverse directions is positive definite. Thus \(F_{uu}\) and its
inverse are uniformly bounded on the sets under consideration. The
graph satisfies
\[
       y'=V(x,y,p),\qquad p'=F_y(x,y,V),\qquad F_u(x,y,V)=p .
\]
The right hand sides have bounded first derivatives. Holding \(x,y,p\)
fixed, we find that the derivative of \(V\) with respect to the vector
of entries \(g_{1a}=g_{a1}\) is
\[
        M=-F_{uu}^{-1}(I-pu^T/F)/F. \tag{44}\label{eq:44}
\]
Indeed, the differential of \(F_u\) at fixed \(u\) is
\((I-pu^T/F)\,d(g_{1a})/F\), and \(\det(I-pu^T/F)=(g_{11}+g_{1a}u^a)/F^2\).
Our choice of axis thus bounds both \(M\) and its inverse uniformly in the
cone. Moreover, \(M\) is a smooth function of the metric matrix and the
slope alone.

We vary \(\omega_k\) and follow the graph into the \emph{next} cell.
With initial data prescribed before a complete cell \(J_k\) we condition
on the preceding cells and, temporarily, also on \(J_{k+1}\). The entry
data at \(k\ell\) are independent of \(\omega_k\). For \(x\in J_{k+1}\)
we denote by \(y_0(x)\) the graph for \(\omega_k=0\). We claim that
uniformly on the full cube
\[
 \partial_{\omega_k} y(x)=
       c\ell^5 \left(\int_0^1 b_0\right)M_{\mathrm{in}}+O(\ell^6)
                           =\ell^5 M_0+O(\ell^6). \tag{45}\label{eq:45}
\]
Here \(M_{\mathrm{in}}\) is the value at entry to \(J_k\) and is
independent of \(\omega_k\). To prove the claim we differentiate the
graph equations. The direct forcing in the \(y\) equation on \(J_k\)
is \(c\ell^4 b_0(x/\ell-k)M\). In the \(p\) equation it is only
\(O(\ell^4)\), since the metric enters there through its values and
its \(y\)-derivatives and the cutoff is constant here. The common
\(C^2\) bound controls the coefficients of the linearized equations,
whence both variations are \(O(\ell^5)\) throughout the two cells. By
the first derivative bounds along the graph, replacing \(M\) in the
forcing by \(M_{\mathrm{in}}\) makes an error of \(O(\ell)\) in this
factor. Integration now gives the leading term in \eqref{eq:45}, and
the propagated errors remain \(O(\ell^6)\) through the second cell.
This argument uses no modulus of continuity of the second derivatives.

Since the integrand may oscillate on scales much smaller than \(\ell^5\),
we compare the displacement laws in total variation. For fixed \(x\) in
the next cell, integration of \eqref{eq:45} in the parameter shows that
\((y(x)-y_0(x))/\ell^5\) differs from the linear map
\(\omega_k\mapsto M_0\omega_k\) by at most \(C\ell\) in \(C^1\) on the
cube. Composing the former map on the left with \(M_0^{-1}\), we obtain a
map \(T\) with \(\|T-\mathrm{id}\|_{C^1}\le C\ell\). It is injective by
convexity of the cube, and its image contains the support of the original
density \(\varrho\) for small \(\ell\). Indeed, for each \(z\) in the
support, \(\omega\mapsto z+\omega-T(\omega)\) is a contraction and maps
the closed cube into itself by the fixed margin at the boundary. On the
image of \(T\) the density \((\varrho/|\det DT|)\circ T^{-1}\) differs
from \(\varrho\) by \(O(\ell)\) in supremum norm, and both vanish off the
image. The two pushforward laws thus differ by \(O(\ell)\) in total
variation, which suffices for bounded integrands.

We can now estimate the conditional mean of
\(Y_{k+1}=\int_{J_{k+1}} f_s(g_b)(x,y(x))\,dx\). For the affine
displacement the test density in \((x,y)\) is
\[
 \one_{J_{k+1}}(x)\ell^{-5(d-1)}
         \varrho_{M_0}\big((y-y_0(x))/\ell^5\big),
\]
where \(\varrho_{M_0}\) is the density of the linear image. The test
has mass \(\ell\) and total variation \(O(1+\ell\,\ell^{-5})\), since
\(y_0'\) is bounded and each end face contributes one. The estimate
\eqref{eq:42} for this density, together with the error in total
variation, gives
\[
   \left|\E_{\omega_k}Y_{k+1}\right|
          \le C\ell(\ell+s\ell^{-5}). \tag{46}\label{eq:46}
\]
The estimate is uniform even after conditioning on \(\omega_{k+1}\).
Later cells cannot affect the integral since \(x\) is the independent
variable and the cell supports are disjoint.

\subsection{From conditional bounds to every arc}\label{sec:everyarc}

Each conditional estimate involves two consecutive cells. For fixed
initial data and a fixed coordinate interval, the partial end cells
and, if necessary, the first complete cell contribute only \(O(\ell)\).
We omit these contributions and sum separately over even and odd cells.
For each parity we reveal consecutive pairs \((\omega_k,\omega_{k+1})\)
ending with the cell of integration. The pairs are disjoint within each
sum, and the past of each pair includes all preceding cells. Uniformity
of \eqref{eq:46} in the second member therefore gives the same bound
conditional on the past.

Subtracting the conditional means gives martingale differences bounded
by \(C\ell\), at most \(C(1+T_s/\ell)\) in number. For either sum the
martingale bounded-differences inequality gives the tail bound
\[
  2\exp\{-c_1 T_s s^{2/80}/\ell\}
      = 2\exp\{-c_1 s^{-1/40}\} \tag{47}\label{eq:47}
\]
at the threshold \(T_s s^{1/80}\). Indeed, bounding the exponential by
its chord on the symmetric interval gives a conditional exponential
moment at most \(\exp(C z^2\ell^2)\) for each centered increment at
real argument \(z\). Iterating this bound and optimizing in \(z\)
gives \eqref{eq:47}. The means and the omitted cells together
contribute
\[
 O\big(T_s(\ell+s\ell^{-5})+\ell\big)
    =o(T_s s^{1/80}),
\]
since \(\ell/T_s=s^{1/20}\) and \(s\ell^{-5}=s^{1/2}\). The same absolute
threshold works for every shorter interval.

To pass to all arcs we select the initial data independently of the
row being varied. In compact boxes with bounded slopes we fix a
rectangular grid of mesh \(s^3\) in the initial \((x,y,u)\) and final
\(x\), with horizon at most \(C T_s\). After conditioning, we select
grid points using the metric with this row set to zero and slightly
relaxed initial cone, slope and box bounds. Since the row is uniformly
small in \(C^2\) and the horizon shrinks, a further slight relaxation
ensures the estimates for every selected path throughout the cube. The
constants for the nested cones depend only on \(1/d\), uniform
ellipticity and first derivative bounds. Every interval admits a
signed coordinate as in Section~\ref{sec:preceding} and is covered by the
grid in that chart.

If the starting point lies inside a cell, converting the initial slope
to \(p\) involves only the row variable of that partial cell, already
in the past for every pair used in \eqref{eq:46}. At a cell boundary
the bumps vanish. Thus the initial momentum there is independent of
the entire row even when the first cell serves as a predictor.

We bound intervals shorter than the mesh by the supremum norm. On the
others the graph equation gives Lipschitz dependence on the grid data
over the bounded time interval, uniformly in the realized metric. By
the \(O(s^{-1})\) Lipschitz bound in \eqref{eq:42} the mesh error is
\(O(s^2 T_s+s^3)\). The grid has cardinality polynomial in \(1/s\).
Since \(1/40>1/50\), the tail bound \eqref{eq:47} still gives
\eqref{eq:41} after a union over the grid and the finitely many
coordinate choices and components.

Since the estimate holds on every subinterval, it bounds the primitive
from any initial endpoint. Integration by parts therefore allows us to
pass from \(dx\) to arclength \(dt=F\,dx\), as both \(F\) and its
derivative along the graph are uniformly bounded. The same argument
applies to any multiplier with bounded supremum norm and bounded total
variation on the short interval. Since \(\beta<1/80\), the passage
from \(s^{1/80}\) to \(s^\beta\) absorbs all fixed constants for small
\(s\). This proves \eqref{eq:40}--\eqref{eq:41}, with the contribution
of \(c\mathcal T\) in \eqref{eq:39} included.

At each fixed scale these conditions are Borel. Indeed, with closed
inner boxes nested in larger ones, the suprema are those of continuous
integrals over compact sets of initial data and times subject to closed
box constraints. Exhaustion and summability now give the almost sure
assertion of Proposition~\ref{arcs}.

\section{Geometry at the endpoint}\label{sec:arcgeometry}

We sum the short-arc bounds on bounded intervals, then use the
shape equation of Lemma~\ref{stability} along the full ray.

We smooth at a dyadic length \(\epsilon\asymp e^{-\delta j}\), where
\(\delta=499/1000\) and \(L=1/\epsilon\). Since \(\delta<1/2\), we
retain the gain in \eqref{eq:22}. The comparison of the long rays will
also involve a much larger dyadic length \(s_*\asymp e^{-j^{1/3}}\).
Throughout we round positive lengths down to the nearest dyadic length,
changing them by at most a factor of two.

On a compact family in \(C^2\) the smoothings converge uniformly in
\(C^2\) and \eqref{eq:10} still holds. Taylor's formula gives errors
of order \(O(\epsilon^2)\) and \(O(\epsilon)\) in \(C^0\) and
\(C^1\), respectively. By compactness in \(C^2\) and the flow
equation, the short-time mixed matrices of Section~\ref{sec:initial} have a
common modulus of continuity. This suffices to fix the inverse charts
there. The derivative estimates of Sections~\ref{sec:vertices}--\ref{sec:continuous}
require only the uniform bounds through two derivatives and
\eqref{eq:10}.
\subsection{Summing the short-arc estimates across scales}\label{sec:restart}
\begin{lemma}[Averages with restarted geodesics]\label{restart}
Assume \eqref{eq:40} at every dyadic \(s\le a\) for sufficiently small
dyadic \(a\). On a compact positive speed band, \eqref{eq:48} holds on
original rays. If \(\epsilon\le a\), it holds with \(P_\epsilon g-P_a g\)
on \(g'\)-rays, which also satisfy \eqref{eq:49} at the finer scales.
\end{lemma}
\begin{proof}
On an original geodesic in a bounded time interval we claim
\[
 \left|\int_I u(t)\,\partial^b(g-P_a g)(x(t))\,dt\right|
              \le C a^{2-b+\beta} ,\qquad b=0,1,2, \tag{48}\label{eq:48}
\]
for uniformly bounded \(C^1\) multipliers and all subintervals in a chart.
At scale \(s\) we subdivide into lengths \(\le c T_s\) to allow for the
speed. By \eqref{eq:40} and integration by parts against the multiplier,
the contribution on the bounded interval is \(O(s^{2-b+\beta})\). The
dyadic series converges even for \(b=2\), when the second derivatives
telescope in \(C^0\) by convergence in \(C^2\). A Lebesgue number for a
fixed finite cover by small boxes suffices for the subdivision into chart
intervals.

On a geodesic of \(g'=P_\epsilon g\) we have \eqref{eq:48} with
\(P_\epsilon g-P_a g\) in place of \(g-P_a g\) whenever \(\epsilon\le a\).
The point is to restart the comparison on each short interval. For
\(\epsilon\le s\le a\) we start a geodesic of the original metric with the
same point and tangent at the beginning of each interval of length
\(\le c T_s\). The second-order geodesic equation gives a position error
\(O(\epsilon T_s^2)\), since the connections differ by \(O(\epsilon)\) and
are uniformly Lipschitz in the chart. Speeds stay bounded above and away
from zero. By \eqref{eq:42} the error in the normalized integrand of
\eqref{eq:39} is therefore \(O(\epsilon T_s^2/s)=O(s^{1/10})\). Applying
\eqref{eq:40} with the same time multiplier in a slightly enlarged chart
proves the assertion for \(g'\).

The transfer of the state requires an estimate at still finer scales. On a
\(g'\)-geodesic interval of length \(t_\epsilon=\epsilon^{1/20}\) the zeroth
order differences \(P_{s/2}g-P_s g\) with \(\epsilon_1\le s\le\epsilon\),
where \(\epsilon_1\asymp e^{-(501/1000)j}\) is dyadic, satisfy
\[
 \left|\frac{1}{t_\epsilon}\int_0^{t_\epsilon}
    u(t)(P_{s/2}g-P_s g)(x(t))\,dt\right|\le C s^{2+\beta}. \tag{49}\label{eq:49}
\]
Here the smoothing length for the geodesic may exceed \(s\). We divide
the interval into \(O(t_\epsilon/T_s)\) pieces of length \(\le c T_s\),
since \(T_s\le t_\epsilon\). The normalized comparison error is now
\(O(\epsilon s^{-1}T_s^2)=O(s^{499/501-1+1/10})=O(s^\beta)\), still
small enough to give \eqref{eq:49}. The constants allow us to double
the metric speed, as required for the Hamiltonian \(|\xi|_{g'}^2\).
Multipliers with uniformly bounded supremum norm and total variation on
these pieces suffice. Both \eqref{eq:48} and \eqref{eq:49} hold
componentwise in coordinate charts.
\end{proof}
\subsection{H\"older continuity of the flow derivative}\label{sec:conjugation}
\begin{lemma}[Regularity after conjugation]\label{conjugate}
For a fixed \(g\) satisfying \eqref{eq:40} eventually, a
\(C^{1+\beta/2}\) coordinate change gives a \(C^{1+\beta/2}\)
generator on the reference bundle. Thus \eqref{eq:8} and the entropy
identity hold for \(g\).
\end{lemma}
\begin{proof}
In tangent coordinates the geodesic
vector field \(X\) is \(C^1\) on a compact band of positive speeds. The
matrix \(D X\) in the variational equation is affine in the second
derivatives of the metric, with coefficients smooth in the velocity, the
metric and its first derivatives. Along bounded pieces of trajectories
these coefficients have uniformly bounded first time derivatives.
Replacing only the second derivatives by those of \(P_a g\) gives a
matrix function \(K_a\) on the band with Lipschitz constant \(O(1/a)\).
By \eqref{eq:48} the primitive of \(DX-K_a\) along each such piece has
norm \(O(a^\beta)\).

As in Lemma~\ref{stability}, the fundamental matrices for bounded
coefficients \(D_1,D_2\) on a bounded interval differ by at most
\(C\sup_t\|\int_0^t(D_1-D_2)\|\). In Duhamel's integral both matrix
factors and their first time derivatives are bounded, so integration
by parts against this primitive suffices.

Two trajectories initially at distance \(r\) stay within \(Cr\) of each
other on a bounded interval. Comparing the variational coefficients
with \(K_a\) along the respective orbits bounds the primitive of their
difference by \(O(a^\beta+r/a)\). With \(a\asymp\sqrt r\) we obtain the
H\"older exponent \(\beta/2\) for the flow derivative, uniformly in
time on fixed short intervals in a common chart. Composing the flow
maps over a bounded number of intervals gives the same exponent on any
fixed bounded time range. The variational equation gives Lipschitz
continuity in time. Since the metric is \(C^2\), restriction to the
unit bundle and radial identification with a smooth reference bundle
preserve the H\"older bounds.

So far we have obtained regularity of the flow maps. To use the usual
theorems for a \(C^{1+\kappa}\) generator, we change coordinates by
averaging an embedding over a short time. We denote the flow on the
smooth reference bundle by \(G^t\), a smooth embedding of this bundle
in Euclidean space by \(i\) and a smooth tubular retraction to the
bundle by \(\pi\). For small fixed \(b>0\) we put
\[
       J(z)=b^{-1}\int_0^b i(G^s z)\,ds,\qquad \Psi=\pi\circ J .
\]
Then \(\Psi\) is \(C^{1+\beta/2}\) and is close to the identity in
\(C^1\), hence is a diffeomorphism. Differentiating \(\Psi(G^t z)\) at
time zero, we obtain for the transformed generator at \(\Psi(z)\) the
expression
\[
                D\pi(J(z))\,\frac{i(G^b z)-i(z)}{b}.
\]
By the regularity of the flow maps and of the inverse diffeomorphism
this expression is \(C^{1+\beta/2}\) in the new coordinates. The
diffeomorphism carries over the Anosov splitting supplied by Jacobi
comparison for the original \(C^2\) metric. The image of Liouville
probability is still absolutely continuous and has full support. We may
thus use the argument for \eqref{eq:8} on the transformed flow,
transporting the uniformly Lipschitz tests by the fixed inverse and
using any smooth reference norm for the geometric potential on the
transformed bundle. This proves \eqref{eq:7} for the original metric,
even in the absence of a pointwise H\"older modulus for the curvature.
The entropy formula follows in the same coordinates, since the unstable
log Jacobian changes by a coboundary.
\end{proof}
\subsection{A two-scale comparison for the long rays}\label{sec:integrated}
\begin{lemma}[Integrated curvature comparison]\label{primitive}
Put \(s_+=2^{-\lfloor(-\log_2 s_*)/2\rfloor}\asymp\sqrt{s_*}\).
If \eqref{eq:40} holds through \(s_+\), then for fixed lifted endpoints
in the reference range, comparing \(g\) or \(P_\epsilon g\) to \(P_{s_*} g\)
gives \eqref{eq:50} and changes \(\log W_\gamma,B_\gamma\) by \(o(1)\),
uniformly over the logarithmic grid.
\end{lemma}
\begin{proof}
Use Lemma~\ref{restart} at both dyadic lengths \(s_*,s_+\).
Comparing \(g\) or \(P_\epsilon g\) with \(P_{s_*}g\),
we obtain from Lemma~\ref{variation} a bound of \(C(1+R)^C s_*\) for
the differences in distance, position and velocity, since the forcing
involves only the \(C^1\) difference. The same bound with \(b\) in
place of \(s_*\) holds at every sufficiently small dyadic scale
\(b\ge s_*\).

At scale \(s_*\) the Lipschitz constant for the curvature is bounded by
\(C/s_*\), too large to give a gain from the preceding estimate on the paths.
We therefore compare the paths at scale \(s_*\) and the curvatures at the
coarser scale \(s_+\). This is where the stronger short-arc event
of Section~\ref{sec:twolaws} is needed.

Along each ray we replace the second derivatives in the curvature
coefficient by those of \(P_{s_+}g\). By \eqref{eq:48} and its analogue for
the smoothed ray, this changes the indefinite integral on each bounded
interval by \(O(s_+^\beta)\). Indeed, the curvature in coordinates is
affine in the second derivatives with coefficients smooth in the lower
order data. These coefficients, the velocities and the entries of the
parallel frames have bounded first time derivatives on each such interval.
The connection comparison of Section~\ref{sec:stability} bounds the
difference of the parallel frames by \(C(1+R)^C s_*\). After the
substitution, \eqref{eq:10} gives the pointwise bound \(O((1+R)^C s_*/s_+)\)
for the remaining difference of coefficients. Subdividing the segment into
\(O(1+R)\) intervals of bounded length in common lifted charts, we conclude
that the primitive of the difference of the curvature matrices, taken at
common times over the whole segment, is bounded by
\[
              C(1+R)^C(s_+^\beta+s_*/s_+). \tag{50}\label{eq:50}
\]
This bound decays faster than every inverse power of \(j\).
The primitive estimate in the proof of Lemma~\ref{stability}
bounds the change in \(\log W_\gamma\) by \(C(1+R)^2\) times
\eqref{eq:50}, still \(o(1)\). For the continuous \(B_\gamma\) the
path and momentum bounds alone give \(O((1+R)^C s_*)=o(1)\).
\end{proof}

The final comparison holds throughout the cube of row parameters in
\eqref{eq:27}. The coarse smoothings \(P_{s_*} g^\circ\) and \(P_{s_*} g\)
differ by \(O(e^{-j^{2/3}+C j^{1/3}})\) in \(C^2\), and both have
\(C^3\) norm at most \(C/s_*\). Thus the curvature comparison in
Section~\ref{sec:stability} costs only an additional factor \(O(1/s_*)\),
and the log weights still differ by \(o(1)\). We need the event of high
probability only for the comparisons involving the finer smoothing or
the original metric.

\section{Transfer of the state at \texorpdfstring{\(C^2\)}{C2}}\label{sec:transfer}

At the propagation scale \eqref{eq:11} would cost
\(O(\epsilon^2)=O(h^{0.998})\) in the residual. By \eqref{eq:49}
the averaged principal error is \(o(h)\). We correct the remaining
oscillation with a quantized Poisson bracket.

With the dyadic lengths of Section~\ref{sec:arcgeometry} we put
\[
 t=\epsilon^{1/20},\quad X=\epsilon_1^{-1},\quad Y=tX,\quad
 \hbar_*=hXY,\quad P=H_{g'}-1,\quad E=H_g-H_{g'} .
\]
The different scales \(X,Y\) for position and momentum derivatives reflect
the short time \(t\) available for a variation of the initial momentum to
displace the base point. Up to fixed factors, \(\epsilon,\epsilon_1,t\)
are powers of \(h\) with respective exponents \(0.499,0.501,0.02495\). In
particular \(\hbar_*\asymp h^{0.02295}\).

\begin{proposition}[Transfer of the state]\label{transfer}
Assume that \(g\) satisfies \eqref{eq:40} at all sufficiently small dyadic
scales. For
\(\|u\|=1,\ r_h\le h\), there is a normalized half-density \(u'\) with
\[
 \|u'-u\|\le C e^{-c'j},\qquad
 \|P u'\|\le C r_h+C h e^{-c'j}. \tag{51}\label{eq:51}
\]
The constants may depend on \(g\) and are uniform in the state.
\end{proposition}

The finer smoothing costs only \(O(\epsilon_1^2)=o(h)\) in the
principal coefficient and permits the use of \eqref{eq:49}.
\subsection{A short classical primitive}\label{sec:primitive}

To realize the error minus its average as a Poisson bracket, we write
\(p=|\xi|_{g'}^2\), denote its Hamiltonian flow by \(\Phi^s\) and put
\(g_1=P_{\epsilon_1}g\). We fix a smooth compact momentum cutoff
\(\chi_1\) equal to one on a fixed neighborhood of the unit shell for
\(g\) and supported on a positive speed band. The error, its average
and the primitive we shall quantize are
\[
 e=\chi_1\big(|\xi|_{g_1}^2-p\big),\quad
 \bar e=t^{-1}\int_0^t e\circ\Phi^r\,dr,\qquad
 b_*=-\int_0^t (1-r/t)e\circ\Phi^r\,dr .
\]
With the convention \(\{p,b\}=p_\xi b_x-p_x b_\xi\) we have
\[
              \{p,b_*\}=e-\bar e,\qquad
              \|\bar e\|_\infty\le C\epsilon^{2+\beta}. \tag{52}\label{eq:52}
\]
Integration by parts in \(r\) gives the bracket identity. To estimate
the average, we write \(g_1^{-1}-(g')^{-1}=-g_1^{-1}(g_1-g')(g')^{-1}\)
and telescope \(g_1-g'\) using \eqref{eq:49}. Along the orbit the
inverse factors, the two momenta and the cutoff have uniformly bounded
first time derivatives. The base curve is a geodesic of constant speed
equal to twice the momentum norm. When the integral is nonzero this
speed belongs to a fixed compact band of positive speeds, so for large
\(j\) the short curve lies in a single enlarged chart. Summation of
\(s^{2+\beta}\) gives the bound in \eqref{eq:52}.

For every fixed order of differentiation we have, in each of the
compact charts,
\[
 |\partial_x^i\partial_\xi^l c_0|\le C_{i,l}\epsilon^2 X^i Y^l,
               \qquad c_0=e,\ \bar e,\ b_*/t . \tag{53}\label{eq:53}
\]
For \(e\) we use the bounds \(O(\epsilon^2),O(\epsilon)\) for the
difference and its first derivative, respectively, and \eqref{eq:10} for
\(i\ge2\), recalling that \(X\ge1/\epsilon\). To deal with the flow we
pass to coordinates \((X x,Y\xi)\) and time \(r/t\). The vector field
becomes \((tX p_\xi,-tYp_x)\). All its derivatives of fixed positive
order are bounded, since \(tX/Y=1\), \(Y\le X\) and the spatial
derivatives of order \(i\) of \(p\) are bounded by \(C_i X^{(i-2)_+}\)
on the compact band. The drift itself may be large in these coordinates.
The orbit, however, stays in the original compact chart for the short
time in question. Differentiating the flow equation on a scaled time
interval of length at most one gives uniform bounds of every fixed
positive order for the scaled flow. Composition proves \eqref{eq:53}.
Smooth changes of charts on a compact momentum set preserve these bounds
since \(Y\le X\).

\subsection{Local operator estimates with the two scales}\label{sec:localleft}

Since the commutator calculation is local and requires no symmetry, we
use left quantization. In this section only, \(\mathcal A(b)\) denotes
the sum over half-density charts of the left quantizations of
\(\chi_i(x)b\), with a smooth partition of unity and the same diagonal
cutoffs as before. In each chart the substitution \(Xx,Y\xi\), with
unitary dilation in the space variable, gives the usual quantization
with parameter \(\hbar_*\).

For a symbol or amplitude with derivative bounds \(M X^iY^l\) through the
requisite fixed orders, counting both space variables for an amplitude,
the fixed-order boundedness theorem gives operator norm \(O(M)\). Indeed,
in the dilated Euclidean coordinates the derivative bounds are global and
independent of the diameter of the dilated supports. For a symbol the
sharper bound \(C(\|b\|_\infty+M\sqrt{\hbar_*})\) follows by composition
and sharp G{\aa}rding applied to the squared supremum minus the squared
modulus. Equivalently, one can use the midpoint calculus for functions
with bounded derivatives, passing from amplitudes to left symbols at a
cost of \(O(\hbar_* M)\). Integration by parts in momentum shows that
cutoffs away from the diagonal cost \(O(h^n)\) for every fixed \(n\),
since \(hY=O(h^{0.52395})\) and the original momentum supports are
compact. There are only finitely many charts.

In particular, for \(A=\mathcal A(b_*)\) we obtain
\[
 \|A\|\le C t\epsilon^2,\qquad
 \|\mathcal A(\bar e)\|\le
       C\epsilon^2(\epsilon^\beta+\sqrt{\hbar_*}). \tag{54}\label{eq:54}
\]
For the commutator, division by \(h\) makes the first remainder in the
dilated calculus too large. We use the differential form of \(P\) to
prove the sharper estimate
\[
 \left\|\frac{i}{h}[P,A]-\mathcal A(e-\bar e)\right\|
        \le C\epsilon^2 t(1+hX^2). \tag{55}\label{eq:55}
\]
In one chart the left symbol of \(P\) is \(p-1+h p_1+h^2p_2\), with
\(p_l\) of degree at most \(2-l\). On compact momentum sets \(p_1,p_2\)
and their scaled derivatives are bounded by \eqref{eq:10}. The products
of the lower order terms with the local kernel on either side are
\(O(h t\epsilon^2)\) before division by \(h\). On the right we integrate
by parts to move the differential operator off the input. A derivative
falling on a coefficient gives an extra \(h\) times a bounded first
derivative of \(p_1\), and \(p_2\) acts by multiplication.

Applying the principal differential expression on the left to the local
operator with left symbol \(a_i=\chi_i b_*\) gives
\[
 (p-1)a_i+(h/i)\,p_\xi\cdot\partial_x a_i
             +O_{\mathrm{op}}(h^2X^2 t\epsilon^2).
\]
Here \(i\) in \(h/i\) denotes the imaginary unit. For composition on
the right we transfer the differential expression to the kernel. Terms
in which a spatial derivative falls on a metric coefficient are already
\(O_{\mathrm{op}}(h t\epsilon^2)\) since the first two derivatives of
the coefficients and their scaled derivatives are bounded. We expand
\(p(x',\xi)\) in the input variable \(x'\) about the output variable
\(x\). Transferring the linear displacement to a momentum derivative
gives \((h/i)\partial_\xi a_i\cdot p_x\) and a term of size
\(O_{\mathrm{op}}(h t\epsilon^2)\) from \(\partial_\xi p_x\). The two
displacements in the integral remainder give two momentum derivatives,
hence operator norm \(O(h^2Y^2 t\epsilon^2)\) by the amplitude
estimate, since \(\partial_x^2 p\) and its scaled derivatives are
bounded. All errors from diagonal cutoffs satisfy the preceding tail
estimate.

On subtracting the two products and dividing, we obtain a term from
\(\{p,\chi_i\}b_*\) of size \(O_{\mathrm{op}}(t\epsilon^2)\), which we
can estimate in its own chart. By \eqref{eq:52} the remaining leading
term is exactly the local quantization of \(\chi_i(e-\bar e)\). Since
\(Y\le X\), this proves \eqref{eq:55} without having to change
coordinates in a large leading term.

\subsection{Applying the correction}\label{sec:correction}

To exploit the cancellation in \eqref{eq:55} we compare \(\mathcal A(e)\)
with the actual error \(E\) on \(u\). Subtraction of the half-density
differential expressions gives \(\|E\|_{H_h^2\to L^2}\le C\epsilon^2\),
whence \(\|P u\|\le r_h+C\epsilon^2\). We claim that
\[
 \|(E-\mathcal A(e))u\|\le C\big(
    \epsilon_1^2+h\epsilon+h^2+\epsilon^2\hbar_*
                         +\epsilon^2(r_h+\epsilon^2+h^2)\big). \tag{56}\label{eq:56}
\]
To localize near the shell we use the fixed quantization \(C_h\) of a
smooth phase-space cutoff \(\chi_2\) equal to one near the true shell
and supported with a fixed margin inside the region where \(\chi_1=1\).
Off this cutoff ellipticity of \(P\) gives
\[
       \|(I-C_h)u\|_{H_h^2}\le C(r_h+\epsilon^2+h^2).
\]
Indeed, \(P\) satisfies uniform symbol bounds in \(S_{\delta'}^2\) for
every fixed \(\delta<\delta'<1/2\). The elliptic expansion on the
complement gains \(h^{1-2\delta'}\) per order up to any fixed order.
We represent the cutoff by kernels microlocally equal to the identity
where its symbol is one and expand to a fixed order \(m_*\) with
\(m_*(1-2\delta')>2\). The remainder is \(O(h^2)\) on \(H_h^2\), where
\(u\) is uniformly bounded by ellipticity. The estimates on \(E\) and
\(\mathcal A(e)\) applied to the excluded part give the last term of
\eqref{eq:56}.

On \(C_h u\) the lower order terms of \(E\) contribute
\(O(h\epsilon+h^2)\), and replacing the true inverse metric by
\(g_1^{-1}\) in the principal coefficient costs \(O(\epsilon_1^2)\).
The remaining principal symbol difference multiplied by \(\chi_2\)
is \(e\chi_2\). To make the comparison in a single chart we multiply
\(E C_h\) on the left by \(\chi_i\). In that chart \(C_h\) has
symbol \(\chi_2+O(h)\) in the ordinary smooth calculus, with the
remainder bounded into \(H_h^2\) on the compact microlocal support.
Applying the principal differential part gives the local leading
left symbol \(\chi_i e\chi_2\). The extra derivatives on the cutoff
cost \(O(h\epsilon^2)\) in norm. On the other hand, the product of
the left quantization of \(\chi_i e\) with \(C_h\) has the same
leading symbol, with error \(O(\epsilon^2\hbar_*)\) by the dilated
calculus. Kernels away from the chart are negligible by the diagonal
cutoffs and the preceding integrations by parts. This proves
\eqref{eq:56}.

We can now correct the state by setting \(u^\flat=(I+iA/h)u\). Since
\(P u=(H_g-1)u-Eu\), we have
\[
 P u^\flat=(H_g-1)u-Eu+\frac{i}{h}[P,A]u+\frac{i}{h} A P u .
\]
With this choice of sign the leading term \(\mathcal A(e)u\) of
the commutator cancels the corresponding part of \(Eu\). The
correction is of size \(O(t\epsilon^2/h)\), and the last term in
the display is bounded by \(C(t\epsilon^2/h)(r_h+C\epsilon^2)\).
By \eqref{eq:54}--\eqref{eq:56} all errors apart from \(O(r_h)\)
are \(O(h^{1+c'})\). Indeed, the powers of \(h\) in the relevant
terms are
\[
\begin{array}{c|c}
 \epsilon_1^2 &1.002\\
 \epsilon^2\epsilon^\beta &1.00299\\
 \epsilon^2\sqrt{\hbar_*} &1.009475\\
 \epsilon^2 t &1.02295\\
 \epsilon^2 t h X^2 &1.02095\\
 t\epsilon^4/h &1.02095 .
\end{array}
\]
In particular the commutator error in \eqref{eq:55} is
\(O(h^{1.02095})=o(h)\), while the correction itself is
\(O(h^{0.02295})\). Normalizing \(u^\flat\) gives \eqref{eq:51}. The
auxiliary operators are smooth and \(u\in H^2\), so the commutator
identity holds on the indicated domain. We may now apply \eqref{eq:13}
to \(u'\) using \eqref{eq:51} and compare with \(u\) in the original
Hilbert space. This is the desired replacement for \eqref{eq:11} at
the endpoint.
\section{Combining the two metric averages}\label{sec:twolaws}
\begin{proposition}[The two independent perturbations]\label{endpoint-law}
In \(C^2\), the law of the sum of the independent tensors \(F,\mathcal T\)
of \eqref{eq:27} and \eqref{eq:43} witnesses the nullity of the union of
\(E_{\mathrm{ker}}\) and the set in \(\mathcal G\) where \eqref{eq:40}
fails at arbitrarily small dyadic scales.
\end{proposition}
\begin{proof}
Use the logarithmic times, dyadic smoothing and \(\delta=499/1000\).
Both failure sets are Borel by Lemma~\ref{normalized} and
Section~\ref{sec:everyarc}.
Fix \(g_0\in C^2,\ c>0\) and put \(g=g_0+c(F+\mathcal T)\).
For short arcs we condition on \(F\), so
the backgrounds \(g_b=g_0+cF\) range over a fixed compact subset of
\(C^2\). For long times we condition on \(\mathcal T\) and all rows of \(F\)
except row \(j\).

Fix the localization \(H_j\) of Lemma~\ref{normalized} with
compact set \(K'\). Write \(G_j\) for the
event that \eqref{eq:40} holds at every dyadic scale \(s\le s_+\) of
Section~\ref{sec:integrated}. We claim that for every fixed \(C>0\),
\[
       \Prob(H_j\cap G_j^c)=O_C(e^{-C j^{1+\nu}}). \tag{57}\label{eq:57}
\]
Indeed, at each scale \(s\) the event \(H_j\cap\{g\in\mathcal B_s\}\) is
contained in \(\{g\in K'\cap\mathcal B_s\}\). Conditioning on \(F\) gives
\eqref{eq:41} for the latter event, uniformly in \(g_b=g_0+cF\). We may
now average over \(F\). Summing over dyadic scales from \(s_+\) downwards
gives at most a constant times \(\exp(-c_1 s_+^{-1/50})\), where
\(s_+\asymp e^{-j^{1/3}/2}\). In particular, the bound \eqref{eq:57} is
unconditional.

On \(H_j\) set \(g^{\mathrm{mom}}=P_{s_*}g^\circ\), so
\(J_0=I_{3/2}^{(2)}(P_{s_*} g^\circ)\) is fixed before integrating the
row. Here \(g^\circ\) includes \(c\mathcal T\). The coarse smoothings
are relatively compact in \(\mathcal G\) by uniform \(C^2\) convergence.
For the graph we need displacement \(o(r_j)\) with \(r_j=e^{-j^{1/3}}\).
Since \(s_*\asymp r_j\), we use the unsmoothed \(g^\circ\).
Lemma~\ref{traces} applies. The \(C^1\) difference between \(g^\circ\) and each
\(g'\) is \(O(e^{-j^{2/3}+C j^{1/3}}+\epsilon)\). The position and
velocity estimates of Section~\ref{sec:stability} thus give a uniform
error \(o(r_j)\) without any assumption on \(G_j\). Consequently
\eqref{eq:28} holds on the entire row cube. The single-coordinate
directions satisfy \eqref{eq:10}. Thus \eqref{eq:26} and
\eqref{eq:30} hold for all four operators on the entire cube.

Expand the full expectation in \eqref{eq:31} into pairs. For separated
pairs integrate over the full row with \(H_j,J_0\) and graph fixed.
Choose \(C_*\) in Section~\ref{sec:full} large enough to absorb
\(J_0^{-1}\). Restricting the integral to \(G_j\) could destroy
cancellation. For instance, \(\int_0^1 e^{2\pi i n x}\,dx=0\) for every positive
integer \(n\), whereas the integral of the real part over
\(\{\cos(2\pi n x)>0\}\) equals \(1/\pi\).

For neighboring pairs we estimate absolute values and so may split the
expectation according to \(G_j\).

\begin{itemize}
\item On \(H_j\cap G_j\), Lemma~\ref{primitive} compares the
  squared weights and speed bands of \(g'\) with those of \(P_{s_*} g\).
  The comparison following the lemma then allows us to pass to
  \(g^{\mathrm{mom}}\). By \eqref{eq:35} and \(2|ab|\le |a|^2+|b|^2\), the integrated absolute contribution divided
  by \(J_0\) is at most \(e^{o(j)}\). The same comparisons for \(g\)
  give \(J_0\le C I_2^{(2)}(g)\) for each such realization. The loss
  in speed at each comparison is \(o(1/j)\), so the two band margins
  suffice.
\item On \(H_j\cap G_j^c\) the contribution divided by \(J_0\) is at
  most \(e^{C(1+R)+o(j)}\) pointwise, as follows from \eqref{eq:26},
  \(W\le1\) and the lift count. Its full expectation is therefore
  negligible by \eqref{eq:57}.
\end{itemize}

This proves \eqref{eq:31} as a full expectation. By \eqref{eq:57}
and Lemma~\ref{normalized}, the probability of \(E_{\mathrm{ker}}\) is zero.
Conditioning on \(F\) in Proposition~\ref{arcs} also gives eventual
\eqref{eq:40} almost surely in \(\mathcal G\). The sum law has compact
support by continuity of addition.
\end{proof}

For each surviving metric Lemma~\ref{conjugate} supplies \eqref{eq:7}
and the entropy identity. Proposition~\ref{transfer} supplies the
unit target of \eqref{eq:13}. The dyadic factors in the order
estimates cost at most \(e^{O(m+q)}=e^{o(j)}\). Sections~\ref{sec:strip}
and~\ref{sec:times} now give \eqref{eq:36}--\eqref{eq:38}, including
the longest duration and zero residual. This completes the proof of
Theorem~\ref{main}.

We may even arrange that the law be supported on tensors in
\(C^2\setminus C^3\) whose second derivatives have no positive H\"older
exponent. To the convolution of Section~\ref{sec:short} we add an independent
scalar in \([1,2]\) times a tensor with one localized component
\[
  \chi_0(x)\int_0^{x_1}\!\int_0^v \frac{du\,dv}{\log(e/|u|)} .
\]
Here \(\chi_0\) is supported in \(|x_1|<1\) and equals one near the
origin. The integrand extends continuously by zero at the origin. Along
the first axis the second derivative tends to zero more slowly than any
positive power of \(|x_1|\). Since \(F+\mathcal T\) is \(C^3\), adding it cannot
remove this defect.
\section{The classical regularity threshold}\label{sec:threshold}

Theorem~\ref{main} gives the same logarithmic rate down to \(C^2\). Two
distinct issues arise at this endpoint. The short-arc estimate used in
the proof may fail for a prescribed \(C^2\) metric. Moreover, below two
derivatives there is no nonempty open set on the integer scale on which
the classical curvature hypothesis holds.

\subsection{Failure of the short-arc estimate at a fixed metric}

An oscillation transverse to a geodesic need not give any cancellation
along the geodesic. To see this, we work in analytic Fermi coordinates
\((x,y)\) near a segment \(y=0\) on a closed hyperbolic surface, with
\(x\) denoting arclength. We take the smoothing partition to be
identically one in this chart near the segment. With a smooth cutoff
equal to one on a smaller rectangle, we add to \(g_{11}\) a small
constant multiple of
\[
    \sum_{n\ge1} n^{-2} N_n^{-2}\big(\cos(N_n y)-1\big),
                    \qquad N_n=c\,2^{n^2}.
\]
The series converges uniformly with its first two derivatives, so
negative curvature persists for a sufficiently small multiple. Since the
perturbation and its first derivatives vanish on \(y=0\), the segment
remains a unit-speed geodesic.

We denote by \(m(\xi)\) the transverse Fourier multiplier of the radial
smoothing kernel. There exists \(c>0\) with \(m(c/2)\ne m(c)\), for
otherwise iteration and continuity would give \(m\equiv m(0)=1\),
contradicting decay at infinity. For this choice of \(c\) the scale
\(s_n=2^{-n^2}\) isolates the \(n\)-th oscillation. Indeed,
\(s_n N_n=c\), so on the central segment the \(n\)-th term contributes
a nonzero constant times \(n^{-2}\) to the second transverse derivative
in \eqref{eq:39}. The earlier terms contribute \(O(2^{-2n+1})\) in all
by the boundedness of the first derivative of \(m\). The later terms
satisfy the same bound by decay of \(m\), and the smooth background
contributes \(O(s_n)\). The compact support of the kernel makes these
estimates uniform on a smaller segment.

Thus for large \(n\) the integrand has constant sign there and absolute
value at least \(c_1n^{-2}\). Integrating over an interval of length
\(T_{s_n}\) contradicts \eqref{eq:40} for every positive exponent
\(\beta\), since \(s_n^\beta=o(n^{-2})\). The example concerns only the
auxiliary estimate. It leaves the quantum limits of this metric
undetermined.

\subsection{Why the integer scale stops at two}

\begin{proposition}\label{threshold}
For the problem on nonempty open domains of metrics with continuous
classical sectional curvature that is everywhere strictly negative,
the least integer regularity is \(k_0(d)=2\) for every \(d\ge2\).
\end{proposition}

\begin{proof}
A variation of one metric coefficient will suffice to detect the
obstruction. For the upper bound, curvature depends continuously on
the two-jet of a positive metric. By compactness strict negativity
is open in \(C^2\), and Theorem~\ref{main} gives prevalence in this
topology.

For the lower bound we construct a direction along which a necessary
classical derivative can exist at most once on any affine line. In a
coordinate ball we take \(K\) with sole nonzero component
\(K_{22}=\chi(x)|x^1|^{1+\eta}\), where \(0<\eta<1\) and the smooth
cutoff equals one near zero. For an arbitrary \(C^1\) center \(b\) we
consider \(g_t=b+tK\) at those parameters for which it is a metric.
If there is such a parameter then \(b(0)\) is positive definite.
Writing \(x=x^1\) on the first coordinate axis, we obtain from the
Christoffel formula
\[
 \Gamma^1_{22}(g_t)-\Gamma^1_{22}(g_s)
 =-\frac{t-s}{2}b^{11}(0)(1+\eta)\operatorname{sgn}(x)|x|^\eta
   +o(|x|^\eta).
\]
Indeed, the difference of the inverse matrices is \(O(|x|^{1+\eta})\)
and the first derivatives of \(b\) are bounded. For \(t\ne s\) the
difference quotient of the displayed expression is unbounded at zero.
Thus \(\partial_1\Gamma^1_{22}\) cannot exist there for both
parameters. The other differentiated symbol in the classical formula
for \(R^1{}_{212}\) is \(\partial_2\Gamma^1_{12}\). The corresponding
difference in that direction vanishes, since the metrics and their
first jets agree on \(x^1=0\).

Even convergence of the first difference quotient along a fixed positive
sequence tending to zero is possible for at most one parameter giving a
positive metric on the line. This condition is Borel. A compactly
supported nonatomic law on the line therefore assigns measure zero to
the corresponding class on every translate. In particular, there is no
nonempty \(C^1\)-open domain with the required classical derivatives. By
smooth approximation any nonempty \(C^0\)-open domain would contain a
smooth metric together with small perturbations in \(C^1\), giving the
same contradiction.
\end{proof}

This threshold concerns classical curvature on the integer scale only.
Weak or synthetic curvature bounds and the \(C^{1,1}\) category lie
outside the assertion.
\setcounter{equation}{57}

\section{Squared polar weight of repeated rays}\label{sec:repetitions}
Use the smooth parameters \eqref{eq:4a} and \eqref{eq:10a} on compact
families as in Section~\ref{sec:parameters}. The only pairs left to
bound in absolute value are neighbors. At \(R=e^{\sqrt j}\) recording
every block as in \eqref{eq:35} is too costly. A change of match
forces a return of the tangent up to sign. An interior return in
turn predicts a whole block from another part of the ray. We shall
recover at least \(1/16\) of the counted blocks simultaneously,
without an additive loss at the ends.

Use the graph of Section~\ref{sec:probe} for a smooth reference metric
\(g\). Measure tangent distances with a smooth bundle metric uniformly
equivalent to the Sasaki metric. For a ray \(A\) write \(W_A,B_A\)
for its weights at time \(\tau\).

By the variational equation the derivative of the unit flow over time
\(s\) is bounded by \(C e^{C|s|}\). We put \(b=\beta_0 S\), choosing
\(\beta_0>0\) so small that an error \(e^{-S/3}\) propagated for time
\(30b\) and multiplied by any fixed power of \(R\) is still
\(O(e^{-S/4})\). For example, \(30 C\beta_0\le 3/100\) suffices for
the flow exponent \(C\) since \(\log R=o(S)\).

We divide each unit-speed ray into full blocks of length \(b\) and a
final remainder. A time is \emph{interior} if it lies at distance at
least \(10b\) from both ends. We count a full block if, at some
interior time in the block, the tangent is within \(e^{-S/3}\) of
the tangent, up to sign, at another interior time on the same ray,
with the two times at least \(\iota>0\) apart. We fix \(\iota\) much
smaller than the uniform injectivity radius and small enough for the
local comparisons of directions below. We write \(n(A)\) for the
number of such blocks on \(A\). A shared endpoint may belong to both
blocks. A transverse crossing by itself need not give a count. On
the other hand, if the ray winds many times around a short closed
geodesic, almost every full block is counted and can be recovered
from another turn.
Write \(A\sim D\) for neighbors, allowing \(A\sim A\).
\begin{proposition}[Trace counts and polar mass]\label{prop:incidence}
Uniformly at the projected endpoints, for \(n,n'\ge0\) and each
\(A\) with \(n(A)=n\),
\begin{equation}\label{eq:58}
\begin{split}
 \#\{D\sim A:n(D)=n'\}&\le R^{C(1+n+n')},\\
 \sum_{A:n(A)=n}W_A^2&\le R^{C(1+n)}e^{-c b n}.
\end{split}
\end{equation}
\end{proposition}

The exponential gain per counted block will pay for the choices of matches.

\subsection{Counting traces near a given trace}\label{sec:count}
For \(D\sim A\) we prove the first bound in \eqref{eq:58}.
Lemma~\ref{chords} matches each tangent of \(D\) to within \(CRr_j\)
of a signed tangent of the bounded continuation of \(A\).
Starting from a match at the midpoint of a full block of \(D\), we
follow the complete comparison ray in the indicated direction. This
determines the block to within \(CRr_j e^{Cb}\). We fix one match
for each block and for the remainder if nonempty. We mark the first
and last 25 blocks, the remainder and the \(n'\) counted blocks of
\(D\).

Only boundedly many of the remaining midpoints can match a given time
interval of length \(b\) on the comparison ray. Indeed, given two such
matches we can shift one midpoint along \(D\) by at most \(b\) to match
the other up to sign. The error is \(CRr_j e^{Cb}< e^{-S/3}\) and the
shifted time is interior. If the shifted time differed from the other
midpoint by at least \(\iota\), the block containing that midpoint would
have been counted. Thus the original midpoints are at most \(b+\iota\)
apart. At most \(C(1+n)\) further marks therefore suffice to cover all
matches in the \(20b\) end regions of \(A\), including the bounded
extensions, and in the counted blocks of \(A\).

On each unmarked run the first match nearly determines the others.
We write \((t_i,\varepsilon_i)\) for the time and sign on \(A\)
matching the \(i\)th midpoint of \(D\). Continuation to the next
midpoint gives time \(t_i+\varepsilon_i b\) on \(A\). Both this time
and the new matching time are interior to \(A\), and the signed
states differ by \(O(Rr_j e^{Cb})\). Since the new match lies in an
uncounted block, the times differ by less than \(\iota\). At such
short time separations the signs agree by uniform continuity of the
flow and uniform separation of opposite velocities at a point. Local
minimization now gives
\[
    \varepsilon_{i+1}=\varepsilon_i,\qquad
     |t_{i+1}-t_i-\varepsilon_i b|\le CRr_j e^{Cb}.
\]
The error accumulated over the run is \(o(1)\) since \(\log R=o(S)\).

We therefore need the sign and matching time only at marked blocks and
at the start of each unmarked run. We record the full-block count,
whether there is a remainder, the marked positions, the rounded length
of \(D\), and these signs and rounded times on \(A\). Along a single
complete unit-speed ray the rounding error stays within the mesh size
throughout continuation. For a remainder we may use its start in place
of its midpoint. A sufficiently fine fixed mesh thus determines \(D\)
within the injectivity margin uniformly in time, extending shorter
paths constantly at the end. Short joining segments give a homotopy
relative to the endpoints between paths with the same record, so their
lifts from the pole have the same terminal label. At most \(R^C\)
choices for each of \(O(1+n+n')\) entries give the first bound in
\eqref{eq:58}.

\subsection{Weight of free and predicted pieces}\label{sec:pieces}

To estimate the polar mass we use pointwise decay on pieces
determined by the rest of the ray and sum over lifts on the free
pieces. We first show that each cut in the ray costs only a constant
factor.

For a segment with initial unit tangent \(v\) we denote its polar
determinant by \(J_v(s)\). We put \(\Pi(v,s)=J_v(s)^{-1}\) for \(s\ge1\)
and \(\Pi(v,s)=1\) for \(0\le s<1\). Given a subdivision into \(k\)
successive pieces, with \(v_i\) the initial tangent of piece \(i\), we
claim that
\begin{equation}\label{eq:59}
 \Pi(v,s)\le C e^{-cs},\qquad
 \Pi\Big(v_1,\sum_{i=1}^k s_i\Big)
        \le C^k\prod_{i=1}^k\Pi(v_i,s_i).
\end{equation}
The first bound follows from Lemma~\ref{radial} since \(d\ge2\).
For \(s\ge1\), Lemma~\ref{unstable} with \(u=1\) and the uniform
bounds on \(J_v(1)\) and \(\mathcal J_1\) give
\(\log\Pi(v,s)=-\mathcal J_s(v)+O(1)\). This holds also for \(s<1\)
by boundedness. Additivity proves the product bound. The numerator
in \eqref{eq:5} is bounded, so \(W_A^2\le C\Pi(v_A,\operatorname{length}(A))\).

\paragraph{Mass of free pieces.}
For a free piece of length \(\le4\tau\) we record its endpoints on a
mesh of precision \(\delta=R^{-D_0}\) on the base, with \(D_0\) fixed
and large. Joining each endpoint to its mesh point by a short arc, we
record the relative lift using fixed representatives upstairs. We claim
that the sum over these records of the supremum of \(\Pi\) for each
record is at most \(R^C\).

For lengths below two, the number of lifts per mesh pair and the weights
are both bounded. For longer pieces, Section~\ref{sec:rays} bounds the
change in \(\log J\) due to rounding by \(CR^C\delta\), which is bounded
for sufficiently large \(D_0\). The same distortion bound holds on the
disjoint balls of radius \(\delta\) about the terminal lifts. For two
mesh points \(z_0,p_0\) with fixed representatives upstairs, polar
integration gives
\[
 \sum_\gamma\int_{B(\gamma p_0,\delta)}
       J_{z_0}(x)^{-1}\,dv_g(x)
 \ \le\ \int_{\mathbb S_{z_0}}\int_{1/2}^{5\tau}ds\,d\omega_{z_0}
 \ \le\ CR ,
\]
where \(J_{z_0}(x)\) is the polar determinant at \(x\) from \(z_0\) and
\(\mathbb S_{z_0}\) is the unit tangent sphere. We sum over lifts with
lengths between \(2-O(\delta)\) and \(4\tau+O(\delta)\). Each ball has
volume at least \(c\delta^d\), and there are at most \(C\delta^{-2d}\)
mesh pairs, giving the asserted bound \(R^C\). Moreover, convexity of
distance on the cover shows that two pieces with the same record are
\(O(\delta)\) apart at equal fractions of their lengths. Their lengths
also differ by \(O(\delta)\).
\paragraph{Simultaneous recovery.}
At least \(n/16\) counted blocks can be determined to base error
\(e^{-S/5}\) by intervals avoiding the whole selection.
Each counted block can be recovered from a disjoint interval of length
\(b\) on the same ray with base error \(\le e^{-S/5}\). Indeed, if
\(t,t'\) witness the return and \(|t'-t|\ge3b\), we follow the signed
match across the block. For a shorter return the signs must agree,
since following a reversed match to the midpoint in time would bring a
velocity close to its own negative.

In the latter case we iterate the return with signed time difference
\(v=t'-t\) up to the first multiple for which \(3b\le |kv|\le6b\). Each
comparison propagates the original match for at most \(8b\), including
motion across the block, and there are at most \(1+3b/\iota\)
comparisons. Indeed, for an offset \(u\) from \(t\) in the block we
compare the states at \(t+u+iv\) and \(t+u+(i+1)v\), \(0\le i<k\), by
flowing the original pair for time \(u+iv\). The margins of length
\(10b\) keep all these points on the ray, and the accumulated error is
at most \(C(1+b/\iota)e^{-S/4}\le e^{-S/5}\).

To carry out these recoveries simultaneously we fix one predicting
interval for each counted block. It meets at most three other blocks,
even counting contacts at endpoints. We color the full blocks
independently red or blue, each color with probability \(1/2\). We
select a counted block if it is red and every full block meeting its
predicting interval is blue. Each counted block is thus selected with
probability at least \(1/16\). By averaging, some coloring selects at
least \(n/16\) blocks. The predicting interval of each selected block
avoids the whole selection, although different predicting intervals
may overlap or even coincide.

For this selection we record the block positions, the signs and, to
precision \(\delta\), the starting times of the predicting intervals on
the ray. We also record the free runs between selected blocks, including
any end runs, and specify which free run contains each predicting
interval. Since the cuts occur at fixed multiples of \(b\), unit speed
and the preceding comparison show that the free records determine the
selected pieces to within \(O(\delta)+O(e^{-S/5})\). We may clip the
rounded times at a run endpoint and record the total length to precision
\(\delta\). As before, a homotopy relative to the endpoints shows that
the data determine the terminal lift.

There are at most \(n+1\) free runs and at most \(R^{C(1+n)}\) choices
apart from their lift records. By \eqref{eq:59} each selected block
contributes at most a constant times \(e^{-cb}\), while the sum over a
free run is at most \(R^C\). With the other data fixed and \(k\ge n/16\)
blocks selected, we drop the compatibility conditions on the free runs
to obtain
\[
 C^{2k+2} e^{-cbk}
    \prod_{\text{free runs }I}
       \left(\sum_{\text{records for }I}\sup\Pi_I\right)
 \le R^{C(1+n)}e^{-cbn/16}.
\]
Each compatible combination determines at most one lift.
Including incompatible combinations can only increase the upper
bound. Summing over the remaining data and decreasing \(c\) gives
the second bound in \eqref{eq:58} and completes the proof of
Proposition~\ref{prop:incidence}.\hfill\(\square\)

\subsection{Summation with the exponential weight}\label{sec:fourth}

The levels are Borel. On a full block the return condition is closed
in the ray and the two times, which range over compact intervals.
Projection therefore gives a closed condition. At fixed \(j\) there
are finitely many blocks and the length determines the remainder.
Hausdorff distance is continuous on traces parametrized on \([0,1]\).
\paragraph{Weighted incidence.}
In the band \(|\rho-1|\le 3w/2\) we put \(d_A=W_A e^{B_A}\) and extend
it by zero outside the band. At level \(n\) we apply Cauchy--Schwarz
to the exponential factor with respect to \(W_A^2\,dv_g(x)\,dv_g(z)\).
By \eqref{eq:58} we obtain
\[
 E_n:=\int\sum_{n(A)=n} d_A^2
 \le \big(R^{C(1+n)}e^{-c b n}\big)^{1/2} I_{3/2}^{(4)}(g)^{1/2}.
\]
For a pair of levels \(n,n'\) we apply Cauchy--Schwarz a second time,
now over neighboring pairs and endpoints. The integrated sum of products
is at most \(R^{C(1+n+n')}\sqrt{E_n E_{n'}}\) since the first inequality
in \eqref{eq:58} bounds both degrees. The contribution of these levels
is therefore at most
\[
 R^{C(1+n+n')}e^{-cb(n+n')/4}\,I_{3/2}^{(4)}(g)^{1/2}.
\]
Since \(b/\log R\to\infty\), both geometric series converge and
we obtain
\begin{equation}\label{eq:60}
 \int_{M^2}\sum_{A\sim D}d_A d_D\,dv_g(x)\,dv_g(z)
                \le R^C I_{3/2}^{(4)}(g)^{1/2}.
\end{equation}
The exponent \(1/2\) on \(I_{3/2}^{(4)}\) is essential for centering.
Indeed, adding a constant \(a_0'\) to the observable on the band
multiplies both sides by \(e^{2\theta R a_0'}\). On taking the square
root to estimate the norm we are left with \(e^{\theta R a_0'}\).

\section{The smooth kernel and individual eigenstates}\label{sec:individual}
\subsection{The conditional second moment}\label{sec:second}

Use the smooth law \eqref{eq:27} with \(g=g_0+cF\), graph metric
\(g^\circ\), \(g^{\mathrm{mom}}=g^\circ\) and \(G_j\) certain.
On \(H_j\) the metrics \(g^\circ,g,g'=P_\epsilon g\) differ pairwise
in \(C^3\) by at most
\[
 C\big(\eta_j r_j^{-d-3}+H^{-3}\big).
\]
The straight interpolations remain in \(\mathcal G_\infty\) for large
\(j\). By Section~\ref{sec:rays}, with lifted endpoints fixed in the
reference length range, the displacements at equal fractions of the
ray, the speed differences and the changes in \(B,\log W\) are
\(o(r_j^k)\) for every fixed \(k\). Here we allow slightly enlarged
speed intervals. Length comparison places all contributing rays in
this range. In particular a ray in the wave band for \(g'\) satisfies
\(|\rho^\circ-1|\le3w/2\), and
\begin{equation}\label{eq:61}
                  I_{3/2}^{(4)}(g^\circ)\le C I_2^{(4)}(g)
\end{equation}
for \emph{every} choice of the row, by comparison of bands, weights
and volumes. Each scaled direction \(c\eta_j\psi_{ji}g_*\) is
uniformly bounded at every fixed order as required in \eqref{eq:10a}.
The list, graph and repetition levels at \(g^\circ\) thus suffice on
the entire cube.

\begin{proposition}[Conditional kernel estimate]\label{prop:kernel}
On the localized cubes above, uniformly on
\([H,eH]\times[-R,R]\), for each of the four operators
\(\mathscr P\) in Section~\ref{sec:amplitudes},
\begin{equation}\label{eq:62}
 \E_j \|\mathscr P K_m(\lambda,1+iy)\|_{\aux}^2
                 \le R^C I_{3/2}^{(4)}(g^\circ)^{1/2}.
\end{equation}
\end{proposition}

\begin{proof}
Since the neighbor relation was fixed before averaging, the two
estimates apply to the same decomposition of the square. For neighboring
rays, \eqref{eq:26} at \(s=0\) and the comparison preceding
\eqref{eq:61} bound the absolute value of the product of the amplitudes
by \(R^C d_A d_D\) at the reference metric \(g^\circ\). Summing by
\eqref{eq:60} and using uniform equivalence of the volume measures gives
the desired bound for these pairs. For separated pairs we integrate
\eqref{eq:30} with \eqref{eq:30a} over the compact product of endpoint
spaces. Lemma~\ref{separation} applies by the displacement estimate
above, and the lower bound of \eqref{eq:7a} absorbs \(e^{-cjR}\).
\end{proof}

In particular the right hand side of \eqref{eq:62} is independent of
the row. A normalization depending on the row would itself have to be
differentiated in the oscillatory integral.

\subsection{Stretched-exponential decay}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
By \eqref{eq:61} and \eqref{eq:62}, division by \(J_0\) and averaging
over the remaining rows give the hypotheses of Lemma~\ref{normalized},
since \(R^C=e^{o(j)}\). Take \(E_{\mathrm{sm}}=E_{\mathrm{ker}}\) and
\(\pi_{\mathrm{sm}}\) the compactly supported law just used. For
every fixed translate and positive scaling the exceptional probability
is zero. At each remaining metric Section~\ref{sec:strip} applies to all
unit eigenfunctions. Since \(h R^C+R H^{-3}/h\) is exponentially
small in \(j\) and \(j/(\theta R)=\sqrt{j/R}\), uniformly for the
tests of any fixed box we have
\begin{equation}\label{eq:63}
 |\langle A_h(a)u,u\rangle-m_g(a)|
                     \le C_g \sqrt{j/R}.
\end{equation}

For a smooth compactly supported symbol we use the Fourier expansion
of Section~\ref{sec:tests} with \(M_j=R\). By absolute summability,
\eqref{eq:63} controls the sum over \(|\ell|\le R\). The tail is
\(O_{a,n}(R^{-n})\) in operator norm and in the mean for each fixed
\(n\). The growing cutoff allows arbitrary growth of the derivatives
of the original symbol. The estimate holds simultaneously for all such
symbols, including complex ones.

Finally, if two fixed smooth extensions \(a_1,a_2\) agree on \(S_g^*M\),
we can write their difference near the shell as \((|\xi|_g^2-1)b\) with
\(b\) smooth by division in the radial variable. Away from the shell
elliptic division gives \(b\) of order \(-2\) at infinity for order-zero
extensions. Composing with \(-h^2\Delta_g-1\) on the original
eigenfunction therefore gives a difference of \(O_{g,a_1,a_2}(h)\), with
a constant controlled by seminorms of both extensions. A change of
standard quantization likewise costs \(O_{g,a}(h)\). The constant
\(C_{g,a}\) in \eqref{eq:smooth} may depend on the chosen extension.

For every fixed smooth observable the discrepancy is thus
\(O_{g,a}(\sqrt j\,e^{-\sqrt j/2})\). Since \(\log\lambda\le j+1\) and
\(\tfrac12\log j-\tfrac12\sqrt j+\tfrac13\sqrt{j+1}\to-\infty\), we
obtain \eqref{eq:smooth} after increasing the constant to cover a
bounded frequency interval.
\end{proof}

\section{Sampled observables as a consequence}\label{sec:sample}

The continuous evolution in both theorems gives exact unitarity
on the imaginary axis. The same coefficient calculus, using the fixed-box signed test class of~\eqref{eq:8a} as in~\eqref{eq:16}, also covers
observations at \(t_k=t_0+kD,\ 0\le k<N\), on the logarithmic grid.
Put \(b=\theta D a\), \(Q(\zeta)=I+A_h(e^{\zeta b}-1)\) and
\(V^D(\zeta)=U(D)Q(\zeta)\). Use \(B^D\) for the sum of the \(b\)'s
already met and \(C^D=W e^{\zeta B^D}\). Let \(K_m^D\) be
\eqref{eq:21} with \(C^D\) and coefficients \(f_\ell^D\) in place
of \(C_\zeta,f_\ell\). Use the same initial data. Between observations
use \eqref{eq:20} with \(C^D\) and only the Laplacian term. Across
each observation impose
\[
 (f_\ell^D)^+= (f_\ell^D)^-+
 \sum_{i=1}^\ell (C^{D,+})^{-1}\mathcal A_i^D
            \big(C^{D,-}(f_{\ell-i}^D)^-\big),
\]
where \(\mathcal A_i^D\) comes from \eqref{eq:23} for \(e^{\zeta b}-1\).
Indeed \(\mathcal D B^D=0\) between observations, and the zeroth
multiplier including the identity is exactly \(e^{\zeta b(x,d\phi)}\).
Its modulus on the right edge is \(e^b\). Thus \(C^{D,+}\) accounts
for the full leading multiplier at every observation.

\begin{proposition}[Weighted expansion for sampled tests]\label{wave}
Write \(F_\ell^D=e^{\zeta B^D}f_\ell^D\). For each fixed \(A\),
\(0\le\ell\le m\le A j^\nu+1,\ 0\le s\le A j^\nu+1\), and
\(\zeta=1+iy,\ |y|\le j^3\), uniformly in time and for \(e=0,1\),
\begin{equation}\label{eq:64}
 |\partial^s\partial_y^e F_\ell^D|
   \le R^{C(\ell+s+1)}L^{2\ell+s}e^{B^D}.
\end{equation}
Here \(\partial^s\) counts output and affine derivatives together. With
smoothed input volume and \(C_0\) independent of \(m\),
\begin{equation}\label{eq:65}
 \|V^D(\zeta)^N T_h-h^{-d/2}K_m^D\|
 \le h^{-d/2}e^{C_0(1+R)}R^{C(m+1)}(hL^2)^{m+1}.
\end{equation}
Both polynomial factors fit in the respective allowances
\(\mathcal C_{2\ell+s+e+C_d},\mathcal C_{C_1(m+1)+C_d}\)
of Proposition~\ref{jets}, for fixed extra orders \(C_d,C_1\).
\end{proposition}

\begin{proof}
On circles of radius \(1/R\) around this edge the symbol
\(e^{\zeta b}-1\) has Fourier moment bounds of Section~\ref{sec:local}. Indeed,
each differentiated factor contributes at most polynomial powers of
\(R\) per derivative since \(j^3\le R^3\), and the undifferentiated
exponential is bounded by \(e^{2\|b\|_\infty}\). The sum \(B^D\)
satisfies \eqref{eq:16} by the ray bounds and \(ND=R\).
At a positive-order insertion the ratio \(C^{D,-}/C^{D,+}\)
has modulus at most \(e^{2\|b\|_\infty}\). Hence logarithmic
differentiation as in \eqref{eq:24} costs at most
\(R^{C(i+s)} L^{i-|\sigma|+s}\) for the coefficient of
\(\partial^\sigma\) at a jump and \(R^{C(1+s)}L^{2-|\sigma|+s}\)
in the free part. Each iteration of the integral and jump equations
lowers \(\ell\) by at least one. Formula \eqref{eq:25} applies to
each ordered list of positive-order insertions, integrating the free
times and summing the strictly ordered jump indices. Their total
measure for \(k\) insertions is at most \((R+N)^k\le R^{Ck}\).
The same exponent sum gives \(2\ell+s\), including the empty list.
Restoring \(e^{\zeta B^D}\) and using Cauchy's formula on that circle
costs at most \(e^{B^D+C\theta}\) times polynomial powers of \(R\),
proving \eqref{eq:64}.

The short-chord remainder and tail inequality of Section~\ref{sec:residual}
give \(h^{m+1}L^{2\ell+m-\ell+1}\) at a jump and the free residual
has \(h^{m+1}L^{2m+2}\), with common factor
\(h^{-d/2}R^{C(m+1)}e^{CR}\) after summing lifts. For \(x=0,1\),
\[
 \|Q(x+iy)\|\le e^{x\|b\|_\infty}+Ch(1+j)^C .
\]
Indeed adjoint composition and sharp G{\aa}rding for the difference
of the squared constant bound and the squared symbol modulus involve
only finitely many seminorms polynomial in \(j\). Duhamel integration
and telescoping over the exact steps cost at most
\((R+N)e^{N\|b\|_\infty+o(1)}\), with \(N\|b\|_\infty=O(\theta R)\).
This proves \eqref{eq:65} and gives the same choice \eqref{eq:25a}.
\end{proof}

For completeness, \eqref{eq:64} gives \eqref{eq:26} for \(K_m^D\)
by the same geometric sum. The separation proof uses only the phase,
the support and this bound. The weight comparisons use only Lipschitz
continuity and \(ND=R\) for the tilt. Thus the two logarithmic
applications of Lemma~\ref{normalized} also hold with \(B^D\) and
\(|y|\le j^3\), since the area remains \(e^{j+o(j)}\). With the
sampled version of \eqref{eq:7}, \(\theta RD=O(j)\) gives
\eqref{eq:33} for the product on this wider edge.

For the centered scalar \(\mathcal F_D\) of Section~\ref{sec:strip}
formed with \(V^D(\zeta)^N\), the product rule and \(Q'(0)=\theta D A_h(a)\)
give
\begin{equation}\label{eq:66}
 \frac{\mathcal F_D'(0)}{\theta R}
 =\frac1N\sum_{k=0}^{N-1}\langle A_h(a)U(kD)v_h,U(kD)v_h\rangle-m_g(a).
\end{equation}
Here the imaginary-axis log bound is only \(O(e^{-c'j})\) by the
step estimate. Outside \(|y|\le j^3\) the strip log bound is
\(1-y^2+C\theta R+CN\log(2+j+|y|)<0\) by fixed-order symbol estimates.
For \(0\le x\le 1/R\), factoring \((\theta D)^i\) out of \(Q^{(i)}(x)\)
for \(i=1,2\) leaves bounded operators by the same composition argument.
Hence \(\|Q(x)\|\le1+Cx\theta D\), and the product rule gives
\(|\mathcal F_D''(x)|\le C(\theta R)^2\). Taylor's formula and three lines give
\[
 1+\mathcal F_D'(0)/R-C\theta^2
 \le|\mathcal F_D(1/R)|\le\exp(Ce^{-c'j}+C_g j/R).
\]
Since \(j/R\asymp\theta^2\), both signs give \(O_g(\theta)\) in
\eqref{eq:66}. The free comparison in Section~\ref{sec:strip} applies
unchanged at the sampled times.

\pdfbookmark[1]{Scope of the finite checks}{finitechecks}
\section*{Scope of the finite checks}
The program
\href{https://github.com/zxcipo753/prevalent-quantum-unique-ergodicity-sharp-c2-and-stretched-exponential}{\texttt{verify.py}}
contains two collections of finite checks. For Theorem~\ref{main} these
include rational inequalities between the scales, finite instances of the
differentiated recursions and a comparison of the reciprocal rule for
phase integration with formal series division. The program also tests the
polar identity in constant curvature, compares \eqref{eq:44} with
numerical Legendre inversion and checks the sampled identity \eqref{eq:66} on noncommuting
matrices. For two symmetric positive definite matrices \(S,T\) it
verifies \(ST\ne TS\) and, with \(Z=S-T\), checks both \(SZ+ZT=S^2-T^2\)
and \(SZ+TZ\ne S^2-T^2\).

The checks for Theorem~\ref{thm:main} use integer and rational
arithmetic. For example, with \(t=j^{1/6}\) we have \(\log R=t^3\),
\(S=t^4\) and \(-\log\eta_j=t^5\). If \(X\ge1\) bounds the fixed constants
in \eqref{eq:30a}, use \(R/q\le1\) and \((q+1)/q\le2\).
For the bound in \eqref{eq:30a} divided by \(q\) to be at most
\(-j/2\) it therefore suffices that
\[
       3t^6-16t^5-32t^4-16Xt^3-8X\ge0 .
\]
After the substitutions \(t=10^5 X^3+y\) and \(X=1+v\), the program
checks that all coefficients in \(y,v\) are nonnegative and that the
constant term is positive. This proves the polynomial inequality in
that range. The geometric constants remain undetermined.

The program retains auxiliary tests for differentiated eikonal
recursions and inverse powers of the distance to the ends of the
parameter interval. For instance, \(8qS\le e^S\) suffices for
\(\int_0^{e^{-S}}u^{-2q}e^{-1/(2u)}\,du\le e^{-e^S/4}\) when \(S\ge1\),
since \(u\log(1/u)\le Se^{-S}\) there. The stationary action proof and
the \(L^1\) estimate \eqref{eq:29a} dispense with these auxiliary bounds.

Further checks compare \eqref{eq:25} with nested differentiation for
\(P_a(x)=ax/(1+(1-a)x)\) and \eqref{eq:29} with power series
division. In particular, for \([x^i]\Phi'=(i+2)/(i+1)\), amplitude
\(e^{2x}\) and density model \(e^{3x}\), no jet through order twelve
vanishes.

The polar tests are formal rational specializations of the formulas
for curvature \(-1\). After differentiation, \(z\) represents
\(e^\rho\) and is assigned independently of \(\rho=9/8\). With
initial time one the program checks cancellation by the defining
ratio and the identity \((J+t\dot J)/(tJ)=\operatorname{div}Z\) along
the ray, where \(J=J(\rho t)\). These substitutions do not sample
rays at the dyadic \(t_0\).

In the graph tests several blocks may have the same predictor, but
every predicting interval must avoid all selected blocks. Other
tests concern weighted incidence, centering on finite Markov
chains and the derivative in \eqref{eq:34} for noncommuting
matrices.

The program reports \(45{,}621\) model and arithmetic checks for the
smooth case and \(35{,}676\) for the logarithmic estimates and the
endpoint. These include 18 nonlinear comparisons for \eqref{eq:25}. It
reports separately \(485{,}775\) instances of a single identity for the
power of \(L\) in that calculation. Ten local comparisons of source
expressions, up to whitespace, cover \eqref{eq:1}, \eqref{eq:2},
\eqref{eq:smooth}, \eqref{eq:37}, \eqref{eq:55}, \eqref{eq:34},
\eqref{eq:63}, the state correction and its residual, and the order of
the Riccati factors. Ten further checks concern tags, tokens and
delimiters. A separate pass inspects the source structure, equation
numbering, references and citations.

These counts refer to assertions and include repeated cases. The
uniform endpoint estimates, the reconstruction of geodesics, the
bound on the operator remainder and the passage to the infinite
product law all require the analytic arguments above, as do the
uniform short-arc estimates. The finite calculations do not certify
either theorem.

\pdfbookmark[1]{Author contributions and use of AI}{contributions}
\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\begingroup
\small
\pdfbookmark[1]{References}{references}

\endgroup
\end{document}